\documentclass[12pt,oneside,openany]{report}
\usepackage[paperwidth=6.3in,paperheight=9.3in,margin=.84in,headheight=15pt,headsep=12pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{xcolor,microtype,fancyhdr}
\renewcommand{\chaptermark}[1]{\markboth{Chapter \thechapter}{}}

\DeclareMathOperator{\Tr}{Tr}

\newcommand{\eps}{\varepsilon}

\newcommand{\one}{\mathbf{1}}
\makeatletter
\def\@makechapterhead#1{\vspace*{4pt}{\parindent\z@\raggedright\normalfont
  \ifnum\c@secnumdepth>\m@ne
  \large\sffamily\bfseries\color{deepteal}\@chapapp\space\thechapter\par\nobreak\vskip 6pt\fi
  \interlinepenalty\@M\huge\bfseries\color{deepteal}#1\par\nobreak\vskip 20pt}}
\def\@makeschapterhead#1{\vspace*{4pt}{\parindent\z@\raggedright\normalfont
  \interlinepenalty\@M\huge\bfseries\color{deepteal}#1\par\nobreak\vskip 20pt}}
\makeatother
\definecolor{deepteal}{HTML}{005957}
\usepackage[colorlinks=true,allcolors=deepteal,pdfauthor={David Ganz},
pdftitle={Spherical Hanner inequalities and stability of Jensen deficits}]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\J}{\mathcal J}
\newcommand{\g}{\gamma_{p,d}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\title{\color{deepteal}\bfseries Spherical Hanner inequalities and\\ stability of Jensen deficits}
\author{David Ganz \quad{\small contributor}}
\date{13 December 2026}
\begin{document}
\thispagestyle{empty}
{\small\sffamily\bfseries\color{deepteal}FUNCTIONAL ANALYSIS\hfill13 December 2026\par}
\vspace{1.1em}
{\raggedright\fontsize{23}{26}\selectfont\bfseries\color{deepteal}
 Spherical Hanner inequalities and stability of Jensen deficits\par}
\vspace{.6em}\noindent David Ganz \quad{\small contributor}\par
\vspace{.8em}\hrule\vspace{.8em}
\noindent{\small\sffamily\bfseries\color{deepteal} ABSTRACT}\par\smallskip
\noindent
We compare Jensen deficits of spherical moments with those of a Gaussian sum in power coordinates. A squared-area identity proves the planar reversal conjectured by Jenkins and Tkocz and extends the spherical comparison to positive powers below one. For independent signs we prove a two-sided comparison at every length for $p\ge 64/25$. For every real $p\ge6$ the sharp length-independent factors for signs are $p-1$ and the standard Gaussian absolute moment. We compute the sharp upper factors at $p=6$ and $p=8$ for each length and the first correction to the optimal Gaussian factor in a range of real powers. The correction distinguishes concentration of the coefficients from concentration of the perturbation direction. The proofs use spherical integration by parts, two uniform ball averages and a uniform Fourier expansion. We also treat negative powers, cancellation, real operator planes, and the distance of Clifford families from planar and tight-frame configurations.
\par\vfill
\noindent{\small David Ganz contributed the research materials and directed the project. OpenAI Codex prepared the text, developed mathematical arguments and performed internal checks. No independent peer review or formal certification of the full manuscript is claimed.}

\clearpage\markboth{Contents}{}\tableofcontents

\chapter{The comparison problem}
Let $U_1,\ldots,U_n$ be independent uniform unit vectors in $\R^d$. For $d=1$ these are independent symmetric signs. For $d=2$ they can be viewed as independent uniform complex phases. Given real functions $f_i\in L^p$, consider the two quantities
\begin{equation}\label{eq:function}
 \E\int\Big|\sum_i U_i f_i(t)\Big|^p\,d\mu(t),
 \qquad
 \E\Big|\sum_i U_i\|f_i\|_p\Big|^p .
\end{equation}
Hanner's inequality \cite{Hanner} compares them for two signs. Schechtman's comparison for arbitrarily many signs applies when $p\ge3$ \cite{Schechtman,JT}. Jenkins and Tkocz \cite[Theorem 1]{JT} prove that the first quantity is at most the second for $d\ge2$, $p\ge2$, with the reverse inequality for $d\ge3$, $1\le p\le2$. They conjecture the reversal also for $d=2$. In that dimension some of the mixed derivatives used in the proof in higher dimensions can have the wrong sign \cite[Section 3.2]{JT}.

The obstacle disappears if one keeps the entire matrix of inner products until after integration by parts. The surviving quadratic form measures the area traced by a random sum and its perturbation. This allows us to estimate the difference in \eqref{eq:function}, including for $0<p<1$, when $\|f\|_p=(\int |f|^p)^{1/p}$ is a quasi-norm. It also leads to a different comparison question. If a sphere is replaced by a Gaussian vector with the same covariance, how much does the \emph{difference} change?

For $p\ne0$ write
\[
 \Phi_{p,d}(x)=\E\Big|\sum_i x_i^{1/p}U_i\Big|^p,\qquad
 \Psi_p(x)=\Big(\sum_i x_i^{2/p}\Big)^{p/2}.
\]
We use positive coordinates, allowing zeros when $p>0$. Both functions are homogeneous of degree one. With $G$ a centered Gaussian of covariance $I_d/d$, write
\[
 \g=\E |G|^p=
 (2/d)^{p/2}\frac{\Gamma((d+p)/2)}{\Gamma(d/2)}
 \qquad(p>-d).
\]
Independent copies of $G$ in place of the $U_i$ give exactly $\g\Psi_p$. For $p\ne0,2$ put $\sigma=\sgn((2-p)/p)$ and define the signed Jensen deficit
\[
 \J_F(X)=\sigma\big(\E F(X)-F(\E X)\big).
\]
Here $X$ is a random vector of power coordinates. The expectation over the steps is already part of $F$. We state results for finite laws, and for $p>0$ extend them to all integrable $X\ge0$. Constants in $\lesssim$ and $\asymp$ are positive and may depend only on $p,d$ unless indicated otherwise.

\begin{theorem}[Uniform comparison]\label{thm:main}
Suppose $d\ge2$, $p>2-d$, $p\ne0,2$. Then
\[
 \J_{\Phi_{p,d}}(X)\ \ge\ c_{p,d}\,\J_{\Psi_p}(X)\ \ge\ 0,
\]
where for $p\le4$ one can take
\[
 c_{p,d}=\frac{p+d-2}{d}\left(1+\frac2d\right)^{(p-4)/2}.
\]
Either deficit vanishes exactly when $X$ lies almost surely in a fixed ray. A finite reverse bound $\J_{\Phi_{p,d}}\le C_{p,d}\J_{\Psi_p}$ holds uniformly in $n$ if and only if $p>3-d$. When it fails, already two steps and two values of $X$ suffice to make the ratio unbounded.
\end{theorem}

\begin{theorem}[Sharp Gaussian comparison]\label{thm:sharp}
Suppose $d\ge2$, $p>2$. At $p=4$ the deficits satisfy $\J_\Phi=\g\J_\Psi$. For $p\ne4$, assume
\begin{equation}\label{eq:D}
 (p-2)(p+d-6)\ \ge\ 4.
\end{equation}
Then
\[
 \begin{cases}
  \J_\Phi(X)\le\g\J_\Psi(X),&p>4,\\
  \J_\Phi(X)\ge\g\J_\Psi(X),&p<4.
 \end{cases}
\]
The inequalities are strict when $\J_\Psi(X)>0$. The constant is optimal uniformly in $n$. Theorem~\ref{thm:stability} gives a two-sided estimate of the gap and characterizes sequences approaching this constant.
\end{theorem}

For example, \eqref{eq:D} holds for all $p>4$ in dimensions at least four. In dimension six it also holds for $1+\sqrt5\le p<4$. This is a sufficient range. Its necessity is left open.

\begin{theorem}[Independent signs]\label{thm:sign}
For $d=1$ and $p\ge 64/25$,
\[
  \J_{\Phi_{p,1}}(X)\asymp\J_{\Psi_p}(X),
\]
with equality to zero precisely on rays.
\end{theorem}

Chapter~\ref{ch:collisions} also proves the optimal lower constant $1+(p-2)/d$ for $p\ge6$ in every dimension, including signs. At even powers the same chapter gives a finite sampling interpretation of the curvature ratio.

In Chapter~\ref{sec:sign} we treat independent signs by a different method. A sharp Khintchine inequality controls a diagonal term and a correction from eighth moments controls the remaining quadratic form. We include the rational calculation so that the decimal threshold can be checked without any external files.

The results at short lengths extend the range in several directions.
\begin{center}\small
\begin{tabular}{ll}
\toprule
Number of signs & Sufficient exponents\\
\midrule
At most four & $1\le p<\infty$\\
Five & $p\ge49/20$\\
Six & $p\ge5/2$\\
Arbitrary & $p\ge64/25$\\
\bottomrule
\end{tabular}
\end{center}
At every length $p=1,2$ are elementary. The table gives intervals for the comparison of the two quantities in \eqref{eq:function}. The direction is $\ge$ below two and $\le$ above two. Chapter~\ref{ch:signed} explains a sufficient test independent of $p$. Chapters~\ref{ch:four} and \ref{ch:merge} prove the short-list assertions by different methods. Chapters~\ref{ch:cones} and \ref{ch:diffuse} give conditions on the amplitudes that work at arbitrarily large lengths. Chapters~14--17 study transfers to function spaces and operator sums. Appendix~\ref{app:computations} includes executable code for both finite certificates.

\section{What the comparison measures}

The convexity of $L^p$ spaces goes back to Clarkson \cite{Clarkson}. Hanner \cite{Hanner} obtained a sharp two-input comparison. In the many-input problem of Schechtman and of Jenkins and Tkocz \cite{Schechtman,JT}, a single averaging distribution must handle the whole list. Passing to the $p$th powers of the coordinate magnitudes changes the desired comparison into Jensen's inequality for a homogeneous function. The comparison in this paper asks how much curvature survives this change of variables.

The difference from a scalar moment bound can already be seen with a random vector $X=Yx$ for a fixed positive $x$ and a nonnegative scalar $Y$. Each signed Jensen deficit vanishes by homogeneity, regardless of the difference between the spherical and Gaussian moments at $x$. At a second extreme take $X=x\pm t h$ with equal probabilities and a transverse $h$. Whenever both Hessians exist and the reference curvature is nonzero,
\[
 \lim_{t\downarrow0}\frac{\J_\Phi(X)}{\J_\Psi(X)}
   =\frac{\partial_h^2\Phi(x)}{\partial_h^2\Psi(x)} .
\]
The perturbation direction can concentrate on one small coordinate even when the original vector is nearly uniform. This observation will be important for the best constant in a fixed length.

\section{Related work}

The spherical Khintchine problem compares $\E|\sum a_iU_i|^p$ with $|a|^p$. K\"onig and Kwapie\'n \cite{KK} and Baernstein and Culverhouse \cite{BC} developed comparisons for rotationally invariant vectors. Jakimiuk, Tang and Tkocz \cite{JTT} quantify moment deficits, and Gao and Qian \cite{GQ} study the role of the fourth mass for signs. Haagerup's theorem \cite{Haagerup} enters twice here, through the lower scalar inequality below one and the upper scalar inequality above two. The stability of the first absolute moment and the effect of changing the underlying distribution are treated respectively in \cite{MR,ENT}. Our random law of power coordinates can vary while the step distribution is fixed.

For negative powers, sharp scalar comparisons and slicing are closely related. Chasapis, K\"onig and Tkocz \cite{CKT} treat sums of uniform interval variables. For the planar problem see Chasapis, Singh and Tkocz \cite{CST} and Rapaport, Tkocz and Wu \cite{RTW}. Squared-amplitude majorization does not by itself settle convexity in $p$th powers. We retain the Hessian in power coordinates. This leads to two different thresholds, one for the existence of the moment at every positive list and another for uniform upper comparison of its Jensen deficit. For the densities of short random walks entering such moment problems see also \cite{BSV}.

The operator comparison uses a real two-dimensional span. Related trace-norm convexity inequalities were proved by Ball, Carlen and Lieb \cite{BCL}. Hein\"avaara's tracial joint measure \cite{Hein} lets us compare two deficits using one and the same positive measure. We spell out the dependence on Chen's extension \cite{Chen} for general finite tracial algebras. The even-power arguments on larger spans use balanced words directly. They are independent of this preprint. The closing part of Chapter~\ref{ch:cliff} compares a third elementary symmetric polynomial with the frame potential, leading to estimates both near a plane and near the tight-frame maximum.

The sign comparison raises two distinct questions. The first asks for an interval of powers that works for every length. Section~\ref{sec:signthreshold} gives such an interval by exploiting orthogonality in an eighth-moment estimate. The second asks how far the comparison extends when the number of signs is fixed. At length four we verify positivity by expanding principal minors in three parameter regions.

\section{Further results and a reading guide}

The final three chapters develop a second way to compute curvature. In Chapter~\ref{ch:marked} two distinguished sphere variables are replaced by uniform points in solid balls. The replacement is exact for the mixed derivatives. It gives optimal two-step constants. In Chapter~\ref{ch:correction} the marked variables produce a direction-dependent term in the normal approximation. Chapter~\ref{ch:length} applies these estimates to Gaussian comparison at every real $p\ge6$ for signs and to optimal constants at fixed length.

Here is a summary of the quantitative conclusions. The sign in the asymptotic formula is chosen so that the gap is nonnegative. For a length bound $n\ge2$ take the supremum or infimum over all laws of length at most $n$ with positive reference deficit.
\begin{itemize}
\item For $p\ge6$ and $d=1$, the optimal length-independent factors are $p-1$ and $\gamma_{p,1}$. The relative upper gap is comparable to an average of $\Lambda/(AQ)$, defined in Chapter~\ref{sec:identity}. In particular, optimality of the Gaussian factor requires diffuseness under the curvature-weighted law.
\item At $p=8$, for $n\ge3$ and every $d\ge1$ the sharp upper factor is
\[
 \gamma_{8,d}\left[1-\frac{2}{d+2}
 \left(\frac3{n-1}-\frac{8}{(d+4)(n-1)^2}\right)\right].
\]
The two-coordinate value has a different form. The proof at length three uses a determinant on the space of perturbations modulo radial directions.
\item At $p=6$, for every $d\ge1$ the sharp upper factor is
\[
 \gamma_{6,d}\left(1-\frac{2}{(d+2)(n-1)}\right).
\]
\item Under the hypotheses of Theorem~\ref{th:leading}, the smallest signed relative gap is
\[
 \inf\ \sgn(p-4)\left(1-\frac{\J_\Phi}{\g\J_\Psi}\right)
 =\frac{|p-4|(p-2)}{4(d+2)n}+o(1/n).
\]
An asymptotically optimal test has nearly minimal fourth mass and places its perturbation on exceptionally small coordinates.
\end{itemize}

The main comparisons in Chapters~\ref{sec:identity}--\ref{sec:gauss} and the all-length sign proof in Chapter~\ref{sec:sign} can be read independently of the operator arguments. To read the sharp estimates for signs, the main prerequisites are the mixed differences of Chapter~\ref{sec:sign}, the occupation formula of Chapter~\ref{ch:collisions}, and the normalization of the curvature-weighted law in Chapter~\ref{sec:gauss}. The proof for continuous directions reuses the Fourier estimate of Chapter~\ref{sec:small}.

\chapter{A matrix identity on the sphere}\label{sec:identity}
For now $d\ge2$. Work at $x>0$ in direction $h\in\R^n$, and write
\[
 a_i=x_i^{1/p},\quad b_i=a_i^{1-p}h_i,\quad
 S=\sum_i a_iU_i,\quad B=\sum_i b_iU_i,\ s=|S|^2 .
\]
For vectors in any Euclidean space use $|v\wedge w|^2=|v|^2|w|^2-(v\cdot w)^2$. Put
\begin{align*}
 A&=|a|^2,\qquad Z=|S\wedge B|^2,\qquad \omega_{ij}=a_i b_j-a_j b_i,\\
 Q&=|a\wedge b|^2=\sum_{i<j}\omega_{ij}^2=A|b_\perp|^2,\qquad
 b_\perp=b-\frac{a\cdot b}{A}a,\\
 C_i&=\sum_j\omega_{ij}^2,\qquad
 \Lambda=\sum_i a_i^2 C_i=\sum_{i<j}(a_i^2+a_j^2)\omega_{ij}^2 .
\end{align*}
Replacing $b$ by $b_\perp$ leaves $Z,Q,\Lambda$ unchanged. The exceptional direction $Q=0$ is exactly $h\in\R x$.

\begin{lemma}\label{lem:sphere}
For $f\in C^2([0,\infty))$, $F(x)=\E f(s)$, the second directional derivative satisfies
\begin{align}
 p^2\partial_h^2 F
  &=\E\big[\big(2(2-p) f'(s)+4sf''(s)\big)|B|^2\big]\nonumber\\
  &\hspace{1em}-\frac{4(p+d-2)}{d-1}\E[f''(s)Z].\label{eq:radial}
\end{align}
\end{lemma}
\begin{proof}
Write $C_{ij}=U_i\cdot U_j$, $u_i=U_i\cdot S$, and $K=sC-uu^{\mathsf T}$, so $b^{\mathsf T}Kb=Z$. With all variables except $U_j$ fixed the field
\[
 Y_{ij}=C_{ij}S-u_j U_i
\]
is tangent to the $j$th sphere. If $S=R+a_jU_j$ and $i\ne j$, then $C_{ij}R-(U_j\cdot R)U_i$ is induced by a skew-symmetric linear map and has zero divergence. What remains is $-a_j$ times the spherical gradient of $C_{ij}$. Thus $\operatorname{div} Y_{ij}=a_j(d-1)C_{ij}$, since a linear function restricted to the sphere has Laplacian $-(d-1)$ times itself. For $i=j$, $Y_{jj}$ is the gradient of $U_j\cdot R$ and has divergence $-(d-1)(u_j-a_j)$. In both cases $\nabla s\cdot Y_{ij}=2a_jK_{ij}$. Integrating the divergence of $f'(s)Y_{ij}$ gives
\begin{align*}
 \E[f'C_{ij}]&=-\frac{2}{d-1}\E[f''K_{ij}]\quad (i\ne j),\\
 \E[f'u_i/a_i]&=\E f'+\frac{2}{d-1}\E[f''K_{ii}].
\end{align*}
The chain rule, using $\partial_h a_i=b_i/p$, gives
\[
 p^2\partial_h^2 F=\E\left[2f'|B|^2+4f''(S\cdot B)^2
       -2(p-1)f'\sum_i b_i^2 u_i/a_i\right].
\]
The two identities imply
\[
 \E\left[f'\sum_i b_i^2 u_i/a_i\right]
   =\E\big[f'|B|^2+2f''Z/(d-1)\big].
\]
Substitute this and $(S\cdot B)^2=s|B|^2-Z$.
\end{proof}

Set $\beta=(p-4)/2$, $T=s+\epsilon$ for $\epsilon>0$, and $\Phi_\epsilon=\E T^{p/2}$. The lemma and direct differentiation of $\Psi$ yield
\begin{align}
 \partial_h^2\Phi_\epsilon
 &=\frac{2-p}{p}\E\left[T^\beta
    \left(\frac{p+d-2}{d-1}Z+\epsilon |B|^2\right)\right],\label{eq:hess}\\
 \partial_h^2\Psi&=\frac{2-p}{p} A^\beta Q .\label{eq:psi}
\end{align}
For $p\ge2-d$ the two nonnegative terms in \eqref{eq:hess} play different roles. In the interior of the sign ranges the first yields strictness. At the Newtonian exponent it vanishes and the second term detects configurations where the steps close.

\chapter{Uniform estimates for mixed sums}\label{sec:small}
The estimates here will also be needed when replacing steps one at a time. Each $Y_i$ independently has either the spherical law or the Gaussian law above, in arbitrary prescribed order.

\begin{lemma}\label{lem:small}
For $W=\sum_i c_iY_i$ with $\sum_i c_i^2=1$, $d\ge2$, one has
\begin{align*}
 \E |W|^r&\lesssim_{r,d}1\quad (r>0),\\
 \sup_{z\in\R^d}\Prob(|W-z|\le t)&\lesssim_d t^{d-1}\quad(0<t\le1).
\end{align*}
In particular $\sup_z\E|W-z|^{-r}\lesssim_{r,d}1$ for $0<r<d-1$.
\end{lemma}
\begin{proof}
Each coordinate has moment generating function at most $\exp(\lambda^2/2)$ by symmetry, the bound $\cosh u\le e^{u^2/2}$ and independence. Integration of the resulting Gaussian tail suffices for positive moments.

We prove the second estimate also when no single step is long. For the characteristic function $\varphi$ of either step there exists $\kappa_d>0$ such that
\[
 |\varphi(\xi)|\le(1+\kappa_d|\xi|^2)^{-1/4}.
\]
Indeed the estimate near zero follows from the covariance and on compact annuli from the nonlattice one-dimensional projections. At infinity the Gaussian case is immediate. The first coordinate of a uniform direction has density proportional to $(1-v^2)^{(d-3)/2}$ on $(-1,1)$ by spherical slicing. At frequency $r\ge2$ discard intervals of width $1/r$ at both ends, costing $O_d(r^{-1/2})$. The supremum and total variation on the remaining interval are $O_d(\sqrt r)$ by monotonicity on the two halves. Integration by parts gives the same bound $O_d(r^{-1/2})$ there.

Take $m=2d+2$. If some $c_i^2\ge1/(2m)$, condition on the other steps. A Gaussian has bounded density at this scale. A sphere intersects the given ball in a subset of a cap of chordal radius at most $2t/|c_i|$ on the unit sphere, with normalized area $O_d(t^{d-1})$. Otherwise, successively form disjoint groups of squared mass at least $1/(2m)$ by stopping as soon as that value is reached. Each group has mass at most $1/m$, so at least $m$ groups can be made. Within a group use $\prod(1+x_i)\ge1+\sum x_i$ for $x_i\ge0$. Independence gives
\[
 |\varphi_W(\xi)|\le(1+\kappa_d|\xi|^2/(2m))^{-m/4}.
\]
Since $m/2>d$, Fourier inversion gives a uniformly bounded density, a stronger estimate than needed. Integration of the small-ball bound concludes the proof.
\end{proof}

To control negative powers of $s$ we use the following two moments under a change of probability.
\begin{lemma}\label{lem:weighted}
For spherical steps,
\[
 \E Z=\frac{d-1}{d}Q,\qquad
 \E [Zs]=\frac{d-1}{d}\left[AQ+\frac2d(AQ-\Lambda)\right].
\]
\end{lemma}
\begin{proof}
In $S\wedge B=\sum_{i<j}\omega_{ij}U_i\wedge U_j$, distinct terms are orthogonal in mean square by independent sign symmetries. The mean squared area of two independent directions is $1-1/d$. For the second formula expand $s-A=2\sum_{j<k}a_ja_kU_j\cdot U_k$. By the same symmetries, a surviving product must use wedges sharing one index $i$, with $j,k$ their remaining indices. Orient both wedges with $i$ first. Then
\[
 \E[((U_i\wedge U_j)\cdot(U_i\wedge U_k))(U_j\cdot U_k)]
 =1/d-1/d^2
\]
by conditioning on $U_j,U_k$. Thus the excess over $A\E Z$ equals $4(d-1)/d^2$ times $\sum_i\sum_{j<k}a_j a_k\omega_{ij}\omega_{ik}$. Twice this sum equals $AQ-\Lambda$ because $\sum_j a_j\omega_{ij}=-A(b_\perp)_i$.
\end{proof}

\chapter{Proof of the uniform comparison}\label{sec:uniform}
The moment $\Phi$ is finite and continuous at positive $x$ for $p>1-d$, $p\ne0$, by Lemma~\ref{lem:small} and uniform integrability. For positive $p$ continuity extends to the closed orthant. In the range of Theorem~\ref{thm:main}, $\sigma\Phi_\epsilon$ is convex and converges pointwise to $\sigma\Phi$. We compare its curvature to \eqref{eq:psi}.

\paragraph{Lower bound.}
When $\beta\le0$, apply Jensen to the convex nonincreasing function $t^\beta$ with density $Z/\E Z$. Lemma~\ref{lem:weighted} gives
\[
 \E ZT^\beta\ge\frac{d-1}{d}Q
  \left(\epsilon+(1+2/d)A\right)^\beta ,
\]
also valid if $Q=0$. For $\beta>0$, we may use $b_\perp$ in $Z$. Cauchy--Schwarz and Lemma~\ref{lem:small} give $\E Z^2\lesssim Q^2$, since $Z\le s|\sum_i(b_\perp)_i U_i|^2$. Consequently
\[
 \E[Z\,\mathbf 1_{\{|S|\le\delta\sqrt A\}}]\lesssim
 Q\delta^{(d-1)/2}.
\]
Fix $\delta$ small enough to retain half of $\E Z$ on the complementary event. Then $\E ZT^\beta\gtrsim Q A^\beta$.

On each compact segment of positive coordinates the lower bounds just obtained converge uniformly as $\epsilon\downarrow0$. Discard the nonnegative $\epsilon$ term in $\sigma\partial_h^2\Phi_\epsilon$ and integrate twice along the segment. Explicitly, the chord minus the value at fraction $u$ is the integral of the second derivative against
\[
 K_u(t)=\min(u,t)\big(1-\max(u,t)\big),\qquad 0\le t\le1.
\]
Taking limits shows $\sigma(\Phi-c_{p,d}\Psi)$ is convex with the claimed constant.

\paragraph{Upper bound and its threshold.}
Suppose $p>3-d$. Then
\begin{equation}\label{eq:unreg}
 \partial_h^2\Phi=\frac{2-p}{p}\frac{p+d-2}{d-1}\E[Zs^\beta].
\end{equation}
To justify this even for singular powers, note that $T^\beta (Z+\epsilon|B|^2)\le T^{(p-2)/2}|B|^2$. On a compact subinterval of the positive orthant and for bounded $h$, the right side is uniformly integrable for $0<\epsilon\le1$. Indeed for $p<2$ choose a slightly higher negative moment of $|S|$ than $2-p<d-1$, and use H\"older and Lemma~\ref{lem:small} for $B$. For $p\ge2$ use positive moments. The limit of the Hessian is therefore continuous by the same estimate along converging sequences, since $\Prob(S=0)=0$. The chord formula identifies this limit with the second derivative along each line. Replacing $b$ by $b_\perp$ on the right in \eqref{eq:unreg} gives
\[
 \E[Zs^\beta]\le \E\big[|S|^{p-2}|\textstyle\sum_i (b_\perp)_i U_i|^2\big]
 \lesssim A^{(p-2)/2}|b_\perp|^2=A^\beta Q
\]
by the same moment estimates after normalization. This proves the upper bound.

Conversely, take $x=(1,1)$ and $h=(1,-1)$. For $v=U_1\cdot U_2$,
\[
 s=2(1+v),\qquad Z=4(1-v^2).
\]
The density of $v$ shows that $\E[Zs^\beta]$ diverges at $-1$ if $p\le3-d$, since the local exponent is $(p+d-5)/2$. For clarity, no existence of a Hessian at this point is assumed. For each $\tau>0$ small take $X=x\pm\tau h$ equiprobably. The symmetric second difference of $\sigma\Phi_\epsilon$, divided by $\tau^2$, is the integral of its directional second derivative at $x+t\tau h$ against $(1-|t|)\,dt$ on $[-1,1]$. Discard the $\epsilon$ term and use Fatou first as $\epsilon\downarrow0$ and then as $\tau\downarrow0$ on the product with the step space. The lower limit is infinite. The corresponding difference for $\sigma\Psi$ tends to a positive finite number.

\paragraph{Boundary and equality.}
The convexity statements pass by continuity to the closed orthant for $p>0$. The functions there have at most linear growth by homogeneity and continuity on the simplex, so Jensen applies to all the laws under consideration. The function $\sigma\Psi$ is strictly convex along any segment between nonproportional points by \eqref{eq:psi}, after dropping coordinates identically zero on the segment. Equivalently, the supporting plane at $\E X$ in its minimal coordinate face touches only on its ray. Since $X$ belongs to that face almost surely, equality in Jensen forces this ray condition. Homogeneity gives the converse for both functions. This proves Theorem~\ref{thm:main}.

Two useful checks are the exact formulas
\begin{align*}
 \Phi_{4,d}&=(1+2/d)\Psi_4-\tfrac2d\sum_i x_i,\\
 \Phi_{6,d}&=\gamma_{6,d}\Psi_6
 -\left(\tfrac6d+\tfrac{24}{d^2}\right)A\sum_i a_i^4
 +\tfrac{16}{d^2}\sum_i a_i^6 .
\end{align*}
In the second line $a_i=x_i^{1/6}$. Indeed $\E(s-A)^2=(2/d)(A^2-\sum_i a_i^4)$, and in the cube only triangles of three dot products survive. Each triangle has expectation $1/d^2$, giving $\E(s-A)^3=(48/d^2)\sum_{i<j<k}a_i^2a_j^2a_k^2$. For $p=6$, Lemma~\ref{lem:weighted} also gives an exact gap at the level of second derivatives:
\begin{equation}\label{eq:six}
 \gamma_{6,d}-\frac{\partial_h^2\Phi_{6,d}}{\partial_h^2\Psi_6}
 =\frac{2(d+4)}{d^2}\frac{\Lambda}{AQ}\qquad(Q>0).
\end{equation}

\chapter{Gaussian replacement and sharp stability}\label{sec:gauss}
Let $q=p-4$, with $p>2$, $q\ne0$, and put
\[
 D=q^2+dq+2d-8 .
\]
Condition \eqref{eq:D} is $D\ge0$. This implies $q>3-d$ and $d+q>2$. Indeed for $d\ge5$ use $q>-2$, and for $d=2,3,4$ the positive or zero roots of $D=0$ are $\sqrt5-1$, $(\sqrt{17}-3)/2$, $0$, respectively, with the other roots below $-2$.

\begin{theorem}[Directional and global gap]\label{thm:stability}
Under these hypotheses, at every $x>0$, $Q>0$,
\begin{equation}\label{eq:stab}
 \sgn(q)\left(\g-\frac{\partial_h^2\Phi}{\partial_h^2\Psi}\right)
 \asymp \frac{\Lambda}{AQ}
 =\sum_i\frac{a_i^4}{A^2}+
 \sum_i\frac{a_i^2(b_\perp)_i^2}{A|b_\perp|^2}.
\end{equation}
For any integrable $X\ge0$ with $\J_\Psi(X)>0$, drop coordinates with zero mean. Evaluate $a,b,A,Q,\Lambda$ along
\[
 x=\E X+t(X-\E X),\qquad h=X-\E X,\qquad 0<t<1 .
\]
Let $\nu$ be the probability obtained by weighting the joint law of $X$ and independent uniform $t$ proportionally to $(1-t)A^{q/2}Q$. Then
\begin{equation}\label{eq:global}
 \sgn(q)\left(\g-\frac{\J_\Phi(X)}{\J_\Psi(X)}\right)
  \asymp \E_\nu\frac{\Lambda}{AQ}.
\end{equation}
Thus a sequence with fixed $p,d$ approaches the Gaussian ratio if and only if $\max_i a_i^2/A$ tends to zero in the corresponding $\nu$-probabilities.
\end{theorem}

\section{The replacement estimate}
For a list of vectors $Y=(Y_i)$ define
\[
 L(Y)=\Big|\sum_i a_iY_i\Big|^q
 \Big|\Big(\sum_i a_iY_i\Big)\wedge\Big(\sum_i b_iY_i\Big)\Big|^2,
\]
extended by zero where the first sum vanishes. This is continuous since $q+2>0$. Write $\mathcal G=(G_i)$ for independent copies of $G$.
We prove
\begin{equation}\label{eq:swap}
 \sgn(q)\big(\E L(\mathcal G)-\E L(U)\big)
   \asymp A^{(q-2)/2}\Lambda .
\end{equation}

Replace the $U_i$ by $G_i$ one at a time, in a uniformly random order independent of all steps. The sum of the expected increments equals the difference in \eqref{eq:swap}, in every order. At the replacement of step $i$ let $Y_j$ for $j\ne i$ denote the currently present steps. Given the order, they are independent. Put
\begin{align*}
 R&=\sum_{j\ne i}a_jY_j,\qquad
 V=\sum_{j\ne i}v_jY_j,\qquad v_j=b_j-b_i a_j/a_i,\\
 A_i&=A-a_i^2,\qquad D_i=\sum_{j\ne i}v_j^2=C_i/a_i^2.
\end{align*}
If $D_i=0$, the increment vanishes. Otherwise, conditional on these steps, the function to be averaged at the new sum is
\[
 f(w)=|w|^q|w\wedge V|^2,
\]
because subtracting $b_i/a_i$ times the first vector from the second does not change the wedge. With $\xi$ uniform on the sphere and $J$ independent with the law of $|G|^2$, put $H(x)=\E_\xi f(R+\sqrt{x}\,\xi)$. The conditional increment equals $\E_J H(a_i^2 J)-H(a_i^2)$, where $\E J=1$.

\begin{lemma}\label{lem:bih}
In the sense of distributions,
\begin{align}
 \Delta^2 f(w)&=q(q+d)|w|^{q-2}\Big[4(d-1)|V|^2\nonumber\\
 &\quad +
 (q+d+2)(q-2)\frac{|w\wedge V|^2}{|w|^2}\Big].\label{eq:bi}
\end{align}
In particular $\sgn(q)\Delta^2 f$ is nonnegative. When $q<2$, the bracket equals
\begin{equation}\label{eq:bracket}
 D |V|^2+(q+d+2)(2-q)\frac{(w\cdot V)^2}{|w|^2}.
\end{equation}
\end{lemma}
\begin{proof}
Use $f=|w|^{q+2}|V|^2-|w|^q(w\cdot V)^2$. For $r=|w|>0$,
\[
 \Delta(r^\alpha(w\cdot V)^2)
 =\alpha(\alpha+d+2)r^{\alpha-2}(w\cdot V)^2+2r^\alpha|V|^2.
\]
Twice applying this and $\Delta r^\alpha=\alpha(\alpha+d-2)r^{\alpha-2}$ gives \eqref{eq:bi}. A derivative of order $k\le3$ on $r=\rho$ is $O_{q,d}(|V|^2\rho^{q+2-k})$. Hence the boundary terms from integration by parts on the punctured domain vanish with $\rho$ since $d+q>2$. This also ensures local integrability of the right side.
\end{proof}

Let $f_\epsilon(w)=\E f(w+E_\epsilon)$, where $E_\epsilon$ has a smooth radial probability density supported on $|z|\le\epsilon$, independent of the steps and order. Use $0<\epsilon\le a_i$. For the corresponding $H_\epsilon$ the divergence theorem gives
\begin{align}
 H_\epsilon'(x)&=\frac12\int_0^1 t^{d-1}
   \E_\xi\Delta f_\epsilon(R+t\sqrt{x}\,\xi)\,dt,\nonumber\\
 H_\epsilon''(x)&=\frac14\int_0^1\!\!\int_0^1t^{d+1}u^{d-1}
 \E_{\xi,E_\epsilon}\Delta^2 f(w)\,du\,dt,\label{eq:mean}\\
 w&=R+tu\sqrt{x}\,\xi+E_\epsilon.\nonumber
\end{align}
Indeed, the derivative of the spherical mean in its radius is the flux of the gradient divided by sphere area. Dividing by twice the radius and using polar coordinates gives the first formula. Applying it again gives the second. Thus the regularized increment, multiplied by $\sgn(q)$, is nonnegative. We estimate it by Taylor's formula
\begin{equation}\label{eq:tay}
 a_i^4\,\E_J\left[(J-1)^2\int_0^1(1-v)
    \sgn(q)H_\epsilon''(a_i^2(1+v(J-1)))\,dv\right].
\end{equation}
The linear term cancels. After averaging over the other steps and order, these increments converge to the original signed increments by dominated convergence, using $|f(w)|\le |w|^{q+2}|V|^2$ and the moment bounds. Taylor's formula is used before taking this limit.

\section{Upper estimate}
If $a_i^2\le A/2$ then $A_i\ge A/2$. For $q<2$, choose $r>1$ with $(2-q)r<d-1$. Condition on $\xi,E_\epsilon$ and the order. Lemma~\ref{lem:small} for arbitrary translates of $R$ and H\"older give
\[
 \E\big[|w|^{q-2}|V|^2\big]\lesssim A^{(q-2)/2}D_i .
\]
For $q\ge2$, the same estimate holds with $A$ replaced by $A+x$ by positive moments, using $|E_\epsilon|\le a_i$. Insert these bounds into \eqref{eq:bi} and \eqref{eq:mean}, then \eqref{eq:tay}. Since $x\le A(1+J)$ in that formula and every positive moment of $J$ is finite, the signed increment is bounded above in expectation by
\[
 C_{p,d}\, a_i^4 A^{(q-2)/2} D_i.
\]
If $a_i^2>A/2$, bound both original expectations at this step by $C_{p,d} A^{q/2}Q$. This follows by replacing $b$ by $b_\perp$, using the power $q+2>0$ on the first sum and applying Cauchy--Schwarz. Since $C_i=a_i^2|b_\perp|^2+A(b_\perp)_i^2\ge Q/2$, this gives the same upper estimate up to a constant. Summation uses $\sum_i a_i^4 D_i=\Lambda$.

\section{Lower estimate at the boundary}
Restrict $t,u$ in \eqref{eq:mean} to $[1/2,1]$ and take $a_i^2/2\le x\le a_i^2$. We prove that in this region
\begin{equation}\label{eq:low}
 \sgn(q)\E \Delta^2 f(w)\gtrsim A^{(q-2)/2}D_i,
\end{equation}
where the expectation includes the replacement order. For $q\ge2$, retain the $4(d-1)$ term. Conditional on the order, $w-E_\epsilon$ is a mixed sum of squared coefficient mass between $A/32$ and $A$. Thus $\Prob(|w|\le\delta\sqrt A)\lesssim_d\delta^{d-1}$, uniformly in the smoothing. Since $\E|V|^2=D_i$ and $\E|V|^4\lesssim D_i^2$, at least half of the second moment is retained on the complement for sufficiently small $\delta$. This proves \eqref{eq:low}.

For $q<2$ the first term of \eqref{eq:bracket} may vanish identically. The random order gives a lower bound using only the second term. Let $c=(a_j)_{j\ne i}$, $v=(v_j)_{j\ne i}$, and $m=c\cdot v$. Conditional on the order,
\[
 R\cdot V=\sum_j c_jv_j|Y_j|^2+
   \sum_{j<k}(c_jv_k+c_kv_j)Y_j\cdot Y_k
\]
with indices different from $i$. In the second sum the terms are mutually orthogonal in mean square and orthogonal to the first sum. The variance of $|Y_j|^2$ is $2/d$ for a Gaussian step, zero for a spherical step. Each other index precedes $i$ with probability $1/2$ and the conditional mean is always $m$. Consequently
\begin{align*}
 \E(R\cdot V)^2
 &=m^2+\frac1d\left(\sum_j c_j^2v_j^2+
      \sum_{j<k}(c_jv_k+c_kv_j)^2\right)\\
 &=m^2+\frac1d\left(A_iD_i+m^2-\sum_j c_j^2v_j^2\right)
 \ \ge\ \frac{A_iD_i}{2d}.
\end{align*}
The last step uses $2\sum_j c_j^2v_j^2\le A_iD_i+m^2$, obtained by expanding the nonnegative sum of squares over pairs. The independent spherical term in $w$ contributes $t^2u^2xD_i/d$ and the centered smoothing adds a nonnegative term. Hence
\[
 \E(w\cdot V)^2\gtrsim_d AD_i,\qquad
 \E[|w|^2(w\cdot V)^2]\le\E |w|^4|V|^2\lesssim_d A^2D_i .
\]
Under the probability with density proportional to $(w\cdot V)^2$, the mean of $|w|^2$ is therefore at most a constant times $A$. Jensen for the decreasing convex power $(q-4)/2$ gives
\[
 \E\big[|w|^{q-4}(w\cdot V)^2\big]\gtrsim A^{(q-2)/2}D_i .
\]
This proves \eqref{eq:low} by \eqref{eq:bracket}, even when $D=0$.

Finally restrict $J$ to $[1/2,3/4]$ in \eqref{eq:tay}, a set of fixed positive probability. The whole Taylor segment is in the required interval for $x$, and $(J-1)^2\ge1/16$. All other contributions are nonnegative. This proves the matching lower estimate after integration, passage to the limit and summation over $i$. The proof of \eqref{eq:swap} is complete.

\section{Passage to Jensen deficits}
For Gaussian steps use $b_\perp$ in the second vector. It is then independent of the first vector and isotropic, so
\[
 \E L(\mathcal G)=\frac{d-1}{d}|b_\perp|^2 A^{(p-2)/2}\gamma_{p-2,d}
  =\frac{d-1}{p+d-2}\g A^{q/2}Q.
\]
Here $\gamma_{p,d}=(p+d-2)\gamma_{p-2,d}/d$. Together with \eqref{eq:unreg}, \eqref{eq:psi} and \eqref{eq:swap}, this proves \eqref{eq:stab}. The expression on its right follows by summing the identity for $C_i$.

For the global statement apply Taylor's formula at $\E X$ in each direction $h=X-\E X$ and integrate. For $F=\Psi,\Phi$ the result is
\[
 \J_F(X)=\E\int_0^1(1-t)\sigma\partial_h^2 F(\E X+th)\,dt.
\]
If an endpoint has zero coordinates, first stop at $t=r<1$ and let $r\uparrow1$. The kernels $(r-t)_+$ increase to $1-t$, the signed curvatures are nonnegative, and function values converge in mean by continuity and linear growth. The linear Taylor term averages to zero. This proves the normalization of $\nu$ and \eqref{eq:global}. For $M=\max_i a_i^2/A$ we have $M^2\le\Lambda/(AQ)\le2M$, proving the characterization. In particular $\Lambda/(AQ)\ge 1/n$ on the support of $\nu$, by Cauchy--Schwarz.

Take equal positive coordinates and any nonradial direction at that point. The right side in \eqref{eq:stab} is exactly $2/n$. The ratio of second derivatives is the limit of ratios of deficits of symmetric two-point laws converging along that line. Letting $n$ increase proves sharpness, and shows that the order $1/n$ of the minimal gap cannot be improved. This proves Theorems~\ref{thm:stability} and \ref{thm:sharp}, using the explicit identity for $p=4$.

\chapter{Negative powers, logarithms and entropy}\label{sec:riesz}
The comparison argument already gives strict concavity for $2-d<p<0$. We complete the curvature classification, including the case in which the squared-area term in \eqref{eq:hess} disappears.

\begin{theorem}\label{thm:end}
For $d\ge2$ and $p\ne0$, $\Phi_{p,d}$ is finite for every $n$ and every positive $x$ exactly when $p>1-d$. In the interval $1-d<p<2-d$ the function is neither convex nor concave already for $n=2$. At $p=2-d<0$ it is concave. Moreover
\[
 L_d(v)=\E\log\Big|\sum_i e^{v_i}U_i\Big|
  =\lim_{p\to0}\frac{\Phi_{p,d}((e^{pv_i})_i)-1}{p}
\]
is convex and, for $d\ge3$, strictly convex along lines not parallel to $\mathbf1$.

At the Newtonian exponent and for $L_2$, use amplitudes $a_i=x_i^{1/p}$ and $a_i=e^{v_i}$, respectively. If $a_i\ge\sum_{j\ne i}a_j$, the respective values are $x_i$ and $v_i$. On segments inside the region where $a_i<\sum_{j\ne i}a_j$ for every $i$, the curvature is strict except along rays for $\Phi$ or translations by $\mathbf1$ for $L_2$.
\end{theorem}

\begin{proof}
Finiteness follows from Lemma~\ref{lem:small}. For necessity, the norm of the sum of two unit steps is at most $r$ with probability comparable to $r^{d-1}$ near zero by the cap at the antipode. For the logarithmic limit the mean value theorem bounds $|(z^p-1)/p|$ for bounded $z>0$ and small $|p|$ by $C(1+z^{-\eta})$ for any fixed $0<\eta<d-1$. The same estimate gives local continuity by uniform integrability.

At $p=2-d<0$, concavity follows by passage to the limit in \eqref{eq:hess}. For the logarithm set $a_i=e^{v_i}$ and $b_i=a_i h_i$. Then
\[
 \partial_h^2\Big(\tfrac12\E\log T\Big)
   =2\E\left[T^{-2}\left(\frac{d-2}{d-1} Z+\epsilon|B|^2\right)\right].
\]
Indeed the chain rule gives $\E[T^{-1}(|B|^2+\sum_i b_i^2 u_i/a_i)-2T^{-2}(S\cdot B)^2]$. Use the integrated identity in Lemma~\ref{lem:sphere} with $f' =T^{-1}$. This proves convexity upon taking the limit. For $d\ge3$ strictness follows from the lower bound for $\E[ZT^{-2}]$ in Chapter~\ref{sec:uniform} whenever $h$ is nonconstant.

The spherical average of $|R+aU|^{2-d}$ in dimension $d\ge3$ equals $\max(|R|,a)^{2-d}$. The planar logarithmic average is $\log\max(|R|,a)$. Outside the sphere use the harmonic mean-value property. Inside, the average is harmonic and radial in $R$ and therefore constant, equal to its value at zero. The cap bound gives continuity across the sphere. Conditioning on the other steps proves the dominance statements.

For $1-d<p<2-d$, evaluate at two equal unit steps. In dimensions at least three, strict Jensen for the power $p/(2-d)>1$ applied to $|U_1+U_2|^{2-d}$ gives $\Phi(1,1)>1$ by the spherical average. In the plane apply strict Jensen for the exponential to $p\log|U_1+U_2|$. Yet $\Phi(1,y)$ tends to $0$ as $y\downarrow0$ and to $1$ as $y\uparrow\infty$, by factoring out the longer step. A convex function with a finite limit at infinity must be nonincreasing, and a concave one must be nondecreasing. Both are excluded.

For strictness at either endpoint, take a configuration of lengths satisfying the strict polygon inequalities and a direction for which $b$ is not proportional to $a$. Choose $i,j$ with $b_i/a_i\ne b_j/a_j$. The remaining steps can have a resultant of length $r$ strictly between $|a_i-a_j|$ and $a_i+a_j$. Indeed for lengths of total $l$ and maximum $m$ their attainable resultant lengths in a plane form $[\max(0,2m-l),l]$, by induction using the triangle interval on adding one step. Here $l>|a_i-a_j|$ and $2m-l<a_i+a_j$, which also covers a single remaining step.

Choose the two missing steps to close the polygon in that plane, and then reflect those two in the line of the resultant. The two configurations have $S=0$ but different $B$, since the transverse components cancel with weights $a_i,a_j$ and fail to cancel with $b_i,b_j$. Thus one such point has $B\ne0$. There the derivative of $S$ in the two sphere variables is onto $\R^d$, since two nonparallel directions have tangent hyperplanes spanning $\R^d$. By the submersion theorem with parameters, locally $S$ and complementary coordinates form a chart with positive continuous density bounded below on a smaller box, uniformly for nearby amplitudes. Shrink the box so that $|B|$ is bounded below. Restricting to $|S|\le\sqrt\epsilon$ there gives
\[
 \E[\epsilon T^{-(d+2)/2}|B|^2]\gtrsim_{\!a,b,d}1,
\]
because the volume in the $S$ coordinates is of order $\epsilon^{d/2}$. This is exactly the surviving term up to its prefactor in each endpoint Hessian. The bound persists on a short segment in the given direction. Integrating along it and passing to the limit proves strictness.
\end{proof}

\begin{corollary}[Entropy at the quadratic exponent]\label{cor:entropy}
On the probability simplex let $s_x=|\sum_i\sqrt{x_i}U_i|^2$ and $H(x)=-\sum_i x_i\log x_i$, with $0\log0=0$. For $d\ge2$,
\[
 x\ \longmapsto\ \E[s_x\log s_x]+\frac2{d+2}H(x)
\]
is concave.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:main}, for $p$ near $2$, $p\ne2$,
\[
 \frac{\Phi_{p,d}-1-c_{p,d}(\Psi_p-1)}{p-2}
\]
is concave on the simplex. At $p=2$ the derivatives of $\Phi$ and $\Psi$ are respectively $(\E[s_x\log s_x]+H(x))/2$ and $H(x)/2$. To see the first, differentiate the power and the amplitudes separately, using $\E U_i\cdot U_j=\delta_{ij}$. Zero coordinates stay zero and all other amplitudes have bounded derivatives near two. The differentiated integrand is bounded even at cancellation since $p>1$. Now $c_{2,d}=d/(d+2)$, giving the claim.
\end{proof}

\section{The exact cost of two-step cancellation}

The threshold in Theorem~\ref{thm:main} admits a more precise description than the divergence argument alone. Assume $d\ge2$, $2-d<p\le3-d$ and $p\ne0$. Put $\alpha=p+d-1$, so $1<\alpha\le2$. Let $X_\tau$ take $(1+\tau,1-\tau)$ and $(1-\tau,1+\tau)$ with equal probabilities for $0<\tau<1$. Define
\[
 C_d=\frac{\Gamma(d/2)}{\sqrt\pi\,\Gamma((d-1)/2)},\qquad
 u=\frac{|(1+\tau)^{1/p}-(1-\tau)^{1/p}|}
          {(1-\tau^2)^{1/(2p)}}.
\]
Then $u\sim2\tau/|p|$. In the open range $\alpha<2$,
\begin{align}
 \J_{\Phi_{p,d}}(X_\tau)
 &\sim C_d u^\alpha\int_0^\infty
       |(1+v^2)^{p/2}-v^p|\,v^{d-2}\,dv .\label{eq:asymp}
\end{align}
At $\alpha=2$ this is replaced by
\[
 \J_{\Phi_{p,d}}(X_\tau)
  \sim \tfrac{|p|}{2} C_d u^2\log(1/u).
\]
In particular the planar first absolute moment has a logarithmic loss.

To prove these formulas let $R=|U_1+U_2|$. The density of $U_1\cdot U_2$ from spherical slicing, normalized by the beta integral, gives the density
\[
 C_d r^{d-2}(1-r^2/4)^{(d-3)/2},\qquad 0<r<2,
\]
for $R$ by the change $r^2=2+2U_1\cdot U_2$. Writing $a,b$ for the perturbed amplitudes, the squared sum is $(a-b)^2+ab R^2$. Its moment is therefore $\sqrt{1-\tau^2}\E (R^2+u^2)^{p/2}$. The prefactor contributes $O(\tau^2)$ to the difference since the moments stay bounded. For this range $\sigma=\sgn p$, so the remaining signed difference is
\[
 \E\left|(R^2+u^2)^{p/2}-R^p\right|.
\]
The part $R\ge1$ is $O(u^2)$ by the mean value theorem. For $R<1$ substitute $r=uv$. The nonconstant density factor $(1-u^2v^2/4)^{(d-3)/2}$ is uniformly bounded for $uv\le1$ and tends to one at every fixed $v$. The integrand in \eqref{eq:asymp} is integrable at zero since $p>1-d$, and at infinity is asymptotic to $(|p|/2)v^{\alpha-3}$ by Taylor expansion. This proves \eqref{eq:asymp} for $\alpha<2$ by dominated convergence.

At $\alpha=2$, on $1\le v\le1/u$ the integrand equals $(|p|/2)v^{-1}+O(v^{-3})$. Replacing the density factor by one costs at most a constant times $\int_1^{1/u}u^2v\,dv=O(1)$ in the scaled integral. This proves the logarithmic formula. By contrast \eqref{eq:psi} gives a reference deficit asymptotic to $2^{p/2-1}|(2-p)/p|\tau^2$. Thus the exact blow-up of the ratio is a power of $1/\tau$ in the open range and logarithmic at the endpoint.

\chapter{A quantitative comparison for signs}\label{sec:sign}
Write $\varepsilon_i$ for independent signs. In this section only, let $q=p-2>0$. Use the same $a,b,A,Q$ as in Chapter~\ref{sec:identity} and set
\[
 S=\sum_i a_i\varepsilon_i,\qquad B=\sum_i b_i\varepsilon_i,
 \qquad R_i=S-a_i\varepsilon_i .
\]
As $|s|^p$ is $C^2$, direct differentiation gives
\begin{align}
 -\partial_h^2\Phi_{p,1}&=\frac{p-1}{p}\mathcal Q_q(a,b),\nonumber\\
 \mathcal Q_q(a,b)&=\sum_i b_i^2 d_i-\E B^2|S|^q,\qquad
 d_i=\frac1{a_i}\E\varepsilon_i S|S|^q .\label{eq:signQ}
\end{align}
Condition on $R_i$ and integrate the derivative of $s|s|^q$ between $R_i-a_i$ and $R_i+a_i$. For $U$ independent uniform on $[-1,1]$ this yields
\[
 d_i=(1+q)\E|R_i+a_i U|^q.
\]
The matrix of the quadratic form in $b$ kills $a$ by \eqref{eq:signQ}. Remove the parallel component of $b$, then normalize $|a|=|b|=1$, $a\cdot b=0$. We will prove
\begin{equation}\label{eq:normalize}
 0<c_q\le\mathcal Q_q(a,b)\le C_q<\infty
 \qquad(q\ge14/25)
\end{equation}
with no dependence on $n$. The upper bound follows from the moment generating function argument of Lemma~\ref{lem:small} for the diagonal terms, since $U$ is symmetric and bounded by one. The form scales by $|a|^q|b_\perp|^2$ on undoing normalization. This equals $A^{(p-4)/2}Q$, so \eqref{eq:normalize} gives Theorem~\ref{thm:sign} by \eqref{eq:psi}, the chord formula and the same boundary argument as before.

\section{Mixed differences above the first power}
Expand \eqref{eq:signQ} to obtain
\[
 \mathcal Q_q=\sum_{i<j}\frac{\omega_{ij}^2}{a_i a_j}
 \E[\varepsilon_i\varepsilon_j |S|^q].
\]
Conditioning off $i,j$ expresses the last expectation as a mixed difference. With independent $U,V$ uniform on $[-1,1]$, let
\[
 W_{ij}=\sum_{k\ne i,j}a_k\varepsilon_k+a_i U+a_j V .
\]
Twice using the fundamental theorem of calculus gives
\[
 \E[\varepsilon_i\varepsilon_j |S|^q]
 =q(q-1)a_i a_j\E |W_{ij}|^{q-2}.
\]
For $1<q<2$ the second derivative of $|s|^q$ is locally integrable and the first derivative locally absolutely continuous, so this argument includes intervals crossing zero. Since $1/3\le\E W_{ij}^2\le1$, Jensen gives $\E |W_{ij}|^{q-2}\ge1$ for $1<q\le2$. For $q>2$, the fourth moment is bounded by an absolute constant by the same exponential estimate. Thus $\Prob(W_{ij}^2\ge1/6)$ is bounded below by a positive absolute constant by Cauchy--Schwarz. Since $\sum_{i<j}\omega_{ij}^2=1$, this proves \eqref{eq:normalize} for $q>1$.

\section{Diagonal and Jensen terms}
Let $0<q\le1$ and $K_q=2^{q/2-1}$. We use Haagerup's sharp Khintchine inequality \cite{Haagerup} in the form
\[
 \E|\textstyle\sum_i c_i\varepsilon_i|^q\ \ge\ K_q|c|^q.
\]
Condition on $|U|$ and apply it to $R_i+a_iU$ with the sign of $U$ independent. Concavity of $t^{q/2}$ gives
\[
 d_i\ge(1+q)K_q\E(1-a_i^2+a_i^2 U^2)^{q/2}
       \ge K_q(1+q-q a_i^2).
\]
Set $Y=\sum_i a_i^2 b_i^2$. Since $\E B^2=1$, the weight $B^2$ defines a probability. The mean of $S^2$ under that probability is $1-2Y$ by the fourth moment expansion and $a\cdot b=0$. Thus $\E B^2|S|^q\le1-qY$ by tangency at $1$. It follows that
\begin{equation}\label{eq:basic}
 \mathcal Q_q\ge K_q(1+q)-1+q(1-K_q)Y.
\end{equation}
This alone suffices when $(1+q)K_q>1$. To go below that threshold we quantify the loss from using the tangent.

\begin{lemma}\label{lem:tangent}
For $x\ge0$ and $7/25\le r\le1/2$,
\[
 1+r(x-1)-x^r\ \ge\ \tfrac{47}{50}r(1-r)\frac{(x-1)^2}{1+x}.
\]
\end{lemma}
\begin{proof}
After division by $r(1-r)$ the Taylor remainder is an integral of $s^{r-2}$ with a nonnegative triangular weight between $1$ and $x$. For $0<x<1$ it is bounded below by its value at $r=1/2$, namely $2(1-\sqrt{x})^2$. This is at least $(1-x)^2/(1+x)$ by $(1+\sqrt{x})^2\le2(1+x)$.

For $s\ge1$ use $s^r\ge1+r\log s\ge1+\tfrac7{25}(1-1/s)$. Integrating $(x-s)s^{-2}$ times this last expression from $1$ to $x$ gives
\[
 \frac{32}{25}(x-1-\log x)-\frac7{50}\frac{(x-1)^2}{x}.
\]
Subtract $\tfrac{47}{50}(x-1)^2/(1+x)$. The derivative of the difference is
\[
 \frac{(x-1)(10x^3-34x^2+43x-7)}{50 x^2(x+1)^2}.
\]
The cubic is positive at one and increasing, since its derivative has negative discriminant and positive leading coefficient. The difference vanishes at one. Continuity covers zero as well.
\end{proof}

Define
\[
 M_2=\E[B^2(S^2-1)^2],\qquad
 M_3=\E[B^2(S^2-1)^2(1+S^2)] .
\]
For $14/25\le q\le1$, applying the lemma with $r=q/2$ and then Cauchy--Schwarz gives, for $M_3>0$,
\begin{equation}\label{eq:jens}
 \E B^2|S|^q\le1-qY-\tfrac{47}{50}(q/2)(1-q/2)M_2^2/M_3 .
\end{equation}
To make this effective use the abbreviations
\begin{align*}
 T&=\sum_i a_i^4,\quad L=\sum_i a_i^6,\quad H=\sum_i a_i^3 b_i,\\
 Z&=\sum_i a_i^4 b_i^2,\qquad W=\sum_i a_i^6 b_i^2 .
\end{align*}
Here $Z$ is a scalar moment of the coefficients, independent of the signs. The required identities are
\begin{align}
 M_2&=2-2T-8Y+16Z,\nonumber\\
 M_3&=12-28T+16L-76Y+224Z+60TY+80H^2-272W.\label{eq:moments}
\end{align}
Indeed, with $s_j=\sum_i c_i^j$, the fourth, sixth and eighth moments of $\sum_i c_i\varepsilon_i$ are respectively
\begin{align*}
 &3s_2^2-2s_4,\qquad 15s_2^3-30s_2s_4+16s_6,\\
 &105s_2^4-420s_2^2s_4+448s_2s_6+140s_4^2-272s_8,
\end{align*}
by expansion of $\prod_i\cosh(tc_i)$. Substitute $c=a+\lambda b$ and divide the coefficient of $\lambda^2$ in degree $k$ by $\binom k2$. This gives $\E B^2S^2=1-2Y$ and
\begin{align*}
 \E B^2 S^4 &=3-2T-12Y+16Z,\\
 \E B^2 S^6 &=15-30T-90Y+16L+240Z\\
 &\qquad+60TY+80H^2-272W,
\end{align*}
which imply \eqref{eq:moments}.

\section{The diagonal remainder and the exponent 2.56}\label{sec:signthreshold}

We keep a positive remainder in the diagonal estimate and use orthogonality to bound a mixed term in the eighth moment. A linear minorant of the quadratic-over-linear correction then reduces the proof to three rational evaluations.

\begin{proposition}\label{pr:signthreshold}
For all normalized vectors of this chapter,
\begin{equation}\label{eq:rational}
 \mathcal Q_q(a,b)>\frac1{50000}
 \qquad\left(\frac{14}{25}\le q\le1\right).
\end{equation}
\end{proposition}
\begin{proof}
Keep the notation of \eqref{eq:moments}. Here and only here put
\[
 q_0=\frac{14}{25},\quad k=\frac{607097}{10^6},\quad
 a_*=\frac{39}{50},\quad G_*=\frac{10001}{10000},\quad s=a_*^2.
\]
Two integer-power checks are
\[
 2^{18}k^{25}<1,\qquad
 2^{11}(G_* /(1+q_0))^{25}<a_*^{14}.
\]
They give $k<K_{q_0}$ and $G_*<(1+q_0)2^{q_0-1}a_*^{q_0}$.

\paragraph{A large amplitude.}
If $a_j\ge a_*$, each $d_i$ with $i\ne j$ is at least $G_*$. Indeed, condition on the other variables in the representation of $d_i$ involving one uniform variable. For $0<q\le1$,
\[
 \tfrac12(|x+a_j|^q+|x-a_j|^q)\ge2^{q-1}a_j^q.
\]
The minimum occurs at $|x|=a_j$ by concavity on $[0,a_j]$ and monotonicity beyond it. The lower bound after multiplication by $1+q$ increases with $q$ at $a_*$ since $2a_*>1$.

At the exceptional index use $d_j\ge k(1+q_0-q_0a_j^2)$. By tangency, $\E B^2|S|^q\le1-qY$. Since $Y\ge a_j^2 b_j^2$,
\[
 \mathcal Q_q\ge G_*-1+
 b_j^2\big[q_0(1-k)a_j^2-(G_*-k(1+q_0))\big].
\]
The bracket is positive even with $a_j^2=s$, by rational substitution. Thus the lower bound is at least $1/10000$.

\paragraph{The diagonal when all amplitudes are smaller.}
Assume $a_i^2\le s$ throughout. For $u,w\in[0,1]$ and $r=q/2$, write
$(1-t)^r=1-rt-\sum_{\ell\ge2}c_\ell t^\ell$ with $c_\ell\ge0$. This follows by the binomial theorem and monotone convergence at $t=1$. Since $u-u^\ell\ge u(1-u)$ for $\ell\ge2$,
\begin{align*}
 (1-uw)^r
 &\ge 1-u+u(1-w)^r\\
 &\quad +u(1-u)\big[1-rw-(1-w)^r\big].
\end{align*}
Take $w=1-U^2$ for $U$ uniform on $[-1,1]$. We have $\E w=2/3$ and $\E(1-w)^r=1/(1+q)$. The conditional sharp Khintchine bound before \eqref{eq:basic} now gives
\[
 d_i\ge K_q\left[1+q-q u+
            \frac{q(2-q)}3u(1-u)\right],\qquad u=a_i^2 .
\]
All terms inside the bracket, grouped as $1+q(1-u)$ and the final correction, are nonnegative and nondecreasing in $q$ up to one. Therefore, with $j_*=kq_0(2-q_0)/3$,
\begin{equation}\label{eq:newdiagonal}
 \sum_i b_i^2d_i\ge k(1+q_0-q_0Y)+j_*(Y-Z).
\end{equation}

\paragraph{Two uses of the direction.}
Because $a\cdot b=0$ and both have norm one,
\[
 H^2=\left(\sum_i a_i(a_i^2-Y)b_i\right)^2
 \le \sum_i(a_i^2-Y)^2 b_i^2=Z-Y^2 .
\]
Also $WY\ge Z^2$ by Cauchy--Schwarz. Write $z=Z/Y$ if $Y>0$ and $z=0$ otherwise. Then $W\ge Yz^2$, including at $Y=0$. In particular
\begin{align*}
 M_2&=2-2T+(16z-8)Y,\\
 M_3&\le12-28T+16L\\
 &\qquad+(-76+60T+304z-272z^2)Y-80Y^2.
\end{align*}
For the remaining coefficient moments let
\[
 T_* =s^2+(1-s)^2,\qquad L_*=s^3+(1-s)^3.
\]
We have $0\le T\le T_*$ and $L\le\min(sT,L_*)$. For the bounds by $T_*,L_*$ the sorted probability list $(a_i^2)$ is majorized by $(s,1-s,0,\ldots)$, since $s>1/2$. Equivalently, transferring mass to the larger of two entries until it reaches $s$ or the other becomes zero increases the sums of squares and cubes. The bound $L\le sT$ holds term by term.

\paragraph{Removing the denominator.}
Put $v=21/100$ and $c=(47/50)(q_0/2)(1-q_0/2)$. The expectation of the tangent correction from Lemma~\ref{lem:tangent} is at least $c(2vM_2-v^2 M_3)$. Indeed the coefficient $r(1-r)$ increases up to $1/2$, the rational remainder is nonnegative and $1/u\ge2v-v^2u$ for $u>0$. Apply this last inequality with $u=1+S^2$ before integration. This proof also handles $M_3=0$ without any division.

Subtract the tangent bound from \eqref{eq:newdiagonal} and insert these moment estimates. With $t=T$, $\ell=\min(st,L_*)$, the result is
\begin{equation}\label{eq:squarebound}
 \mathcal Q_q\ge b_0+(b_1+b_2z+b_3z^2)Y+b_4Y^2 ,
\end{equation}
where the five scalars in this display are unrelated to the direction vector:
\begin{align*}
 b_0&=k(1+q_0)-1+c\{4v(1-t)-v^2(12-28t+16\ell)\},\\
 b_1&=q_0(1-k)+j_*+c\{-16v+v^2(76-60t)\},\\
 b_2&=-j_*+c(32v-304v^2),\\
 b_3&=272cv^2,\qquad b_4=80cv^2 .
\end{align*}
For fixed $Y,z$ this expression is affine separately on each side of $L_*/s$ in $[0,T_*]$. It is enough to test the three endpoints. At each, complete the square first in $z$ and then in $Y\ge0$. Since $b_3,b_4>0$, a lower bound is
\[
 b_0-\frac{\min(0,b_1-b_2^2/(4b_3))^2}{4b_4}.
\]
The floors after multiplication by $10^6$ are as follows.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
$t$ & $0$ & $L_*/s$ & $T_*$\\
\midrule
Scaled lower bound & 5969 & 602 & 2802\\
\bottomrule
\end{tabular}
\end{center}
All exceed $500$, which proves the desired strict bound in this case. The integer-power comparisons and the table use rational arithmetic only. The complete calculation is in Appendix~\ref{app:computations}.
\end{proof}

Combining Proposition~\ref{pr:signthreshold} with the mixed-difference argument for $q>1$ proves Theorem~\ref{thm:sign}. This gives a sufficient interval at every length. We have no counterexample immediately below its left endpoint.

\chapter{Sharp lower constants and collisions}\label{ch:collisions}

The exact sixth-power calculation in Chapter~\ref{sec:uniform} suggests looking at both ends of the curvature ratio. Concentration on one step and dispersion over many steps play different roles. We first obtain the best lower bound for every real exponent at least six. At even exponents we can read the entire ratio from a finite occupation experiment, including in dimension one.

\section{The lower constant for real powers}

\begin{theorem}\label{thm:bestlow}
For $p\ge6$ and every $d\ge1$ the best constant independent of the number of steps in
\[
 \J_{\Phi_{p,d}}(X)\ge c\,\J_{\Psi_p}(X)
\]
is
\[
 c=1+\frac{p-2}{d}.
\]
Two-step laws suffice to approach this constant. Thus for $d\ge2$ the lower and upper sharp constants in this range are $1+(p-2)/d$ and $\g$.
\end{theorem}

\begin{proof}
For $d\ge2$ use $\beta=(p-4)/2\ge1$. By Lemma~\ref{lem:weighted}, when $Q>0$,
\[
 \frac{\E Zs}{\E Z}
 = A+\frac2d\left(A-\frac{\Lambda}{Q}\right)\ge A ,
\]
since $a_i^2+a_j^2\le A$. Jensen for the increasing convex power gives $\E Zs^\beta\ge\frac{d-1}{d}Q A^\beta$. Substitution in \eqref{eq:unreg} yields the claimed lower constant.

For signs put $q=p-2\ge4$ and normalize as in Chapter~\ref{sec:sign}. We claim that for the mixed difference there,
\begin{equation}\label{eq:uniformreplacement}
 \E |W_{ij}|^{q-2}\ge\frac1{q-1}.
\end{equation}
Set $r=q-2\ge2$. Replace each remaining sign by an independent uniform variable on $[-1,1]$. This can only decrease the moment. Indeed a convex function of one coordinate is bounded by the chord between its endpoints. Averaging the chord against a centered variable in this interval gives the average of the two endpoint values. The resulting sum of uniforms has the law of the first coordinate of a spherical sum in dimension three by the slice density in Lemma~\ref{lem:small}. Its $r$th moment is
\[
 \frac1{r+1}\E\Big|\sum_k a_k U_k\Big|^r
 \ge\frac1{r+1}\left(\E\Big|\sum_k a_k U_k\Big|^2\right)^{r/2}
 =\frac1{r+1}
\]
by rotation invariance and normalization. This proves \eqref{eq:uniformreplacement}. Now $\mathcal Q_q\ge q(q-1)/(q-1)=q$ by summing the mixed differences against $\omega_{ij}^2$. Equations~\eqref{eq:signQ} and \eqref{eq:psi} give the lower factor $p-1$, as asserted.

For sharpness take two amplitudes $1,\epsilon$ and choose any nonradial direction, so $Z=Q|U_1\wedge U_2|^2$ for $d\ge2$. Then $s\to1$ uniformly and $A\to1$. Thus the curvature ratio tends to $(p+d-2)/d$. In dimension one, after normalizing, the only $W_{ij}$ tends in law to a single uniform variable with all moments converging, so \eqref{eq:uniformreplacement} becomes exact in the limit. At each positive point take symmetric two-point laws along the chosen line, first letting their separation tend to zero and then $\epsilon\downarrow0$. The deficit ratios tend to the same constants. The upper bound for $d\ge2$ follows from Theorem~\ref{thm:sharp} since \eqref{eq:D} holds for $p\ge6$.
\end{proof}

The variance estimate alone in dimension one would have given a lower bound involving $(1/3)^{(q-2)/2}$. The three-dimensional projection in \eqref{eq:uniformreplacement} is what makes the dimension-one calculation sharp at large powers.

\section{Even powers as averages of geometric means}

Let $p=2m$ for an integer $m\ge2$. For a weak composition $r=(r_1,\ldots,r_n)$ of $m$, write
\[
 H_r(x)=\prod_{i:r_i>0}x_i^{r_i/m},\qquad
 \binom mr=\frac{m!}{\prod_i r_i!}.
\]
Each $H_r$ is a homogeneous geometric mean. It is concave on the nonnegative orthant, as is clear from the following differential identity. At $x_i>0$ put $z_i=h_i/x_i$ and $\alpha_i=r_i/m$. Twice differentiating gives
\begin{equation}\label{eq:geommeander}
 -\partial_h^2 H_r=H_r\left[\sum_i\alpha_i z_i^2-
             \Big(\sum_i\alpha_i z_i\Big)^2\right].
\end{equation}
The bracket is a variance. Continuity gives concavity also on the boundary. When the composition has just one active entry $H_r$ is linear.

\begin{proposition}\label{prop:occupation}
For every dimension $d\ge1$, with $\gamma_{0,d}=1$,
\begin{align}
 \Psi_{2m}(x)&=\sum_{|r|=m}\binom mr H_r(x),\nonumber\\
 \Phi_{2m,d}(x)&=\sum_{|r|=m}\binom mr
   \frac{\gamma_{2m,d}}{\prod_i\gamma_{2r_i,d}} H_r(x).
 \label{eq:occ}
\end{align}
\end{proposition}
\begin{proof}
The first identity is the multinomial theorem. For the second, a rotationally invariant vector has first-coordinate moment at order $2l$ equal to its radial moment times
\[
 \kappa_{2l,d}=\E|e_1\cdot U|^{2l}
      =\frac{(2l-1)!!}{d^l\gamma_{2l,d}} .
\]
Indeed apply the radial decomposition to a Gaussian of covariance $I_d/d$, using the ordinary one-dimensional even moments from integration by parts. For $d=1$ this factor is one. Expand the $2m$th moment of the first coordinate of the spherical sum with $a_i=x_i^{1/(2m)}$. By symmetry only even multiplicities survive. Dividing its coefficient
\[
 \frac{(2m)!}{\prod_i(2r_i)!}\prod_i\kappa_{2r_i,d}
\]
by $\kappa_{2m,d}$ gives \eqref{eq:occ}, since $(2l)!/(2l-1)!!=2^l l!$, with the usual value one at $l=0$.
\end{proof}

It follows that a Jensen deficit for $\Phi$ is a positive weighted sum of deficits for the $H_r$. The analogous sum for $\Psi$ differs only by the factors involving Gaussian moments. Since
\[
 \gamma_{2l,d}=\prod_{j=0}^{l-1}(1+2j/d),
\]
each factor in \eqref{eq:occ} is at most $\gamma_{2m,d}$. Among compositions with at least two active entries the denominator is maximized at the shape $(m-1,1)$. To see this, move one unit from a smaller positive entry $s$ to a larger one $r$ whenever this leaves at least two active entries. The product is multiplied by $(1+2r/d)/(1+2(s-1)/d)>1$. Continuing gives the asserted shape. Hence the lower coefficient among the contributing terms is $1+2(m-1)/d$, giving another proof of the lower bound and also the exact identity at $m=2$. In particular the fourth-power identity of Chapter~\ref{sec:uniform} holds for signs as well.

\section{Collision probabilities and stability}

The preceding proof loses information by bounding all coefficients separately. To retain the directions, take $a_i=x_i^{1/(2m)}$, $A=|a|^2$ and $\pi_i=a_i^2/A$. Independently sample indices $I_1,\ldots,I_m$ from the distribution $\pi$. Let $N_i$ be the number of occurrences of $i$. A collision means equality between two sampled indices, counting positions as distinct.

\begin{theorem}\label{thm:collision}
Let $m\ge3$, $d\ge1$, $x>0$ and $h$ be nonradial. For $z_i=h_i/x_i$ the exact relative curvature gap is
\begin{align}
 1-\frac{\partial_h^2\Phi_{2m,d}}{\gamma_{2m,d}\partial_h^2\Psi_{2m}}
 &=\frac{\E\left[(z_{I_1}-z_{I_2})^2
      (1-\prod_i\gamma_{2N_i,d}^{-1})\right]}
          {\E(z_{I_1}-z_{I_2})^2} .\label{eq:collision}
\end{align}
Writing $D$ for this gap, one has
\begin{equation}\label{eq:explicitgap}
 \frac{2}{d+2}\frac{\Lambda}{AQ}
 \le D\le
 \binom{m-1}{2}\frac{\Lambda}{AQ} .
\end{equation}
For $m=3$ equality holds in the lower bound.
\end{theorem}
\begin{proof}
The coefficients $\binom mr H_r(x)/A^m$ are precisely $\Prob(N=r)$. The variance on the right of \eqref{eq:geommeander} equals
\[
 \frac1{m^2}\sum_{1\le j<k\le m}(z_{I_j}-z_{I_k})^2 .
\]
When taking the ratio of the two curvatures every pair has the same expectation by exchangeability, even after multiplication by the occupation factor. This proves \eqref{eq:collision}.

The factor $1-\prod_i\gamma_{2N_i,d}^{-1}$ is zero without collisions and lies in $[2/(d+2),1]$ in the presence of a collision. Condition on distinct first indices $i,j$. The chance of a collision is at least $\pi_i+\pi_j$ by considering the third position alone. A union bound gives the upper estimate
\[
 (m-2)(\pi_i+\pi_j)+\binom{m-2}{2}\sum_k\pi_k^2.
\]
With pair weights $\pi_i\pi_j(z_i-z_j)^2$ the normalized average of $\pi_i+\pi_j$ is exactly $\Lambda/(AQ)$ by $b_i=a_i z_i$ and the definition of $\omega_{ij}$. Also $\sum_k\pi_k^2\le\Lambda/(AQ)$ by the identity on the right of \eqref{eq:stab}, which is purely algebraic. These observations prove \eqref{eq:explicitgap}. For $m=3$ a collision after two distinct first indices gives the shape $(2,1)$ and the occupation factor is exactly $2/(d+2)$.
\end{proof}

Integrating along the segments of Theorem~\ref{thm:stability} transfers \eqref{eq:explicitgap} to global deficits, with $\Lambda/(AQ)$ averaged against the same measure $\nu$ there. In particular this proves the Gaussian upper bound, uniform sharpness and the near-equality criterion also for \emph{signs} at every even power at least six. With equal amplitudes the directional gap is of order $1/n$, while in a fixed dimension of the coefficient space it cannot be arbitrarily small. The calculation explains the two contributions in \eqref{eq:stab}. Repeating a distinguished position depends on the direction through the pair weights, whereas repetitions between two later positions depend only on the coefficient distribution.

\chapter{Signed sums and reciprocal kernels}\label{ch:signed}

The diagonal estimate in Chapter~\ref{sec:sign} gives a result uniform in the length above a numerical threshold. For short sums we can move through both sides of the quadratic exponent. A single family of real rational functions will control all the powers in question. The reduction is useful even for long lists because it separates the dependence on the exponent from the geometry of cancellation.

Throughout Chapters~\ref{ch:signed}--\ref{ch:diffuse} let $p>1$, $p\ne2$, and put $q=p-2$. We write
\[
 F_p(x)=\Phi_{p,1}(x),\qquad a_i=x_i^{1/p},\qquad
 S=\sum_i\eps_i a_i .
\]
For $a_i>0$ take a direction $h$ in $x$ coordinates and set
\[
 z_i=h_i/x_i,\quad
 B=\sum_i\eps_i a_i z_i,\qquad C=\sum_i\eps_i a_i z_i^2.
\]
In particular $B$ is as in Chapter~\ref{sec:sign}. The form of interest for a real function $g$ of the absolute sum is
\begin{align}
 \mathcal L_a(g;z)&=\E\big[g(|S|)(SC-B^2)\big]\label{eq:lap}\\
 &=\sum_{i<j}a_i a_j(z_i-z_j)^2
       \E[\eps_i\eps_j g(|S|)].\nonumber
\end{align}
The second line follows by expanding $SC-B^2$ for each choice of signs. The form kills constant directions, and $\mathcal L_a(1;z)=0$ for every direction. The notation extends to nonnegative amplitudes by the second line. Zero coordinates can be removed.

\section{Power coordinates and line segments}

Say that an amplitude vector is regular if none of its signed sums is zero. At a regular positive vector,
\begin{equation}\label{eq:lapdirect}
 \partial_h^2 F_p(x)=-\frac{p-1}{p}\mathcal L_a(s^q;z).
\end{equation}
Here $s^q$ in a function slot denotes the map $s\mapsto s^q$. Indeed on a straight line in $x$ the derivatives of $a_i$ are $a_i z_i/p$ and $-(p-1)a_i z_i^2/p^2$. Thus the two terms from the chain rule are multiples of $B^2$ and $SC$. For $q>0$ the formula extends even across cancellations. The potentially singular range is $-1<q<0$.

\begin{proposition}[A test on a convex region]\label{prop:kernel}
Let $\mathcal D$ be a convex subset of the nonnegative orthant. Suppose that for every $x\in\mathcal D$, on its positive support,
\begin{equation}\label{eq:shift}
 \mathcal L_a(g_t;z)\ge0\quad
 (z\in\R^n,\ t>0),\qquad g_t(s)=-\frac1{s+t}.
\end{equation}
Then $F_p$ is convex on $\mathcal D$ for $1<p<2$ and concave there for $p>2$. Its restriction to any segment with nonproportional endpoints in $\mathcal D$ has the corresponding strict curvature in the sense of Jensen's inequality.
\end{proposition}

The dependence of $\mathcal D$ on $p$ is allowed. For example a single set of inequalities on amplitudes $a_i\le c_{ij}a_j$ gives the convex region $x_i\le c_{ij}^p x_j$ for each $p$. The proof must handle regions contained in zero sets of signed sums.

\begin{proof}
First take $-1<q<1$, $q\ne0$. For $-1<q<0$ substitution $t=su$ gives
\[
 -s^q=\frac{1}{c_q}\int_0^\infty t^q g_t(s)\,dt,\qquad
 c_q=\int_0^\infty\frac{u^q}{1+u}\,du\quad(s>0).
\]
For $0<q<1$ the corresponding identity is
\[
 s^q=\frac{1}{c_q}\int_0^\infty t^{q-1}\frac{s}{s+t}\,dt,\qquad
 c_q=\int_0^\infty\frac{u^{q-1}}{1+u}\,du .
\]
Since $s/(s+t)=1+t g_t(s)$, subtraction of the constant gives in both ranges
\begin{equation}\label{eq:mellin}
 \mathcal L_a(\sgn(q)s^q;z)
 =\frac1{c_q}\int_0^\infty t^q\mathcal L_a(g_t;z)\,dt
\end{equation}
at regular points. Each scalar integral used here is absolutely convergent. For $q>0$ the subtracted constant must be canceled inside the expectation before integrating.

For strictness at large $t$, observe
\[
 t^2\mathcal L_a(g_t;z)\longrightarrow \mathcal L_a(s;z)
\]
by adding $1/t$ to $g_t$. The limit has nonnegative edge coefficients, as can be seen by conditioning away from a pair $i,j$. For the remaining signed sum $R$, its conditional edge average without the factor $a_i a_j$ is
\begin{equation}\label{eq:maxedge}
 \frac{\max(|R|,a_i+a_j)-\max(|R|,|a_i-a_j|)}{2}.
\end{equation}
Choose a largest amplitude $a_i$. For each $j$ of positive amplitude distinct from $i$, choose signs on the remaining steps greedily, adding a term opposite to the partial sum. The absolute partial sum stays at most $a_i$. Hence \eqref{eq:maxedge} is strictly positive on an event of positive probability for every such $j$. The star of positive edges implies strict positivity on every nonconstant direction on the support. This proves strictness in \eqref{eq:mellin} under \eqref{eq:shift}. It also covers $q=1$. For $q>1$ the mixed differences of $|s|^q$ are strictly positive by strict convexity.

To pass to segments, let $x(r)=x_0+r h$ for $0<r<1$ and drop coordinates identically zero. The remaining coordinates are positive there. Each signed sum is real analytic in $r$. If one vanishes identically then $B=pS'=0$ for that sign choice and $SC-B^2=0$. Such a choice contributes zero to the second derivative and to the entire shifted form. In \eqref{eq:mellin} for $q<0$ omit it before integrating. The other signed sums have finitely many zeros on every compact subinterval. On the intervening open intervals the derivative has the desired monotonicity by \eqref{eq:lapdirect}, strictly so when the endpoints are nonproportional since $z$ is then nonconstant. Because $p>1$ the first derivative is continuous across each isolated zero. This proves the curvature throughout the interior. Continuity gives the inequality up to the endpoints. Affinity on an entire nonradial segment is impossible by strict monotonicity on its regular pieces.
\end{proof}

\section{A star bound at arbitrary length}

\begin{lemma}[Dominance]\label{lem:star}
If $a_1\ge\sum_{i>1}a_i$, then \eqref{eq:shift} holds, strictly for nonconstant directions on the positive support. The same is true with $g_t$ replaced by any strictly increasing function on the finite set of attainable absolute sums.
\end{lemma}
\begin{proof}
Assume all amplitudes positive by dropping zero steps. With independent signs $\eta_i=\eps_1\eps_i$ for $i>1$,
\[
 |S|=a_1+\sum_{i>1}a_i\eta_i .
\]
Set $b_i=\E[\eta_i g(|S|)]$. Conditional on all signs except $\eta_i$, this average is half the positive difference between two values of $g$. Hence $b_i>0$. Inserting a multiplier $\eta_j$, $j\ne i$, makes a signed average of the same strictly positive quantities with both signs occurring. Thus
\[
 |\E[\eta_i\eta_j g(|S|)]|<\min(b_i,b_j)\qquad(i,j>1,\ i\ne j).
\]
Write $v_i=z_i-z_1$, $I_s=\{i>1:b_i>s\}$. For any index set $I$ the weighted variance identity is
\begin{align}
 \sum_{i<j\ \mathrm{in}\ I}a_i a_j(v_i-v_j)^2
 &=\Big(\sum_{i\in I}a_i\Big)\sum_{i\in I}a_i v_i^2
       -\Big(\sum_{i\in I}a_iv_i\Big)^2 .\label{eq:var}
\end{align}
Use $I=I_s$ and integrate over $s>0$. The left side acquires the multiplier $\min(b_i,b_j)$ on each pair of leaves. Dropping the square on the right bounds the total possible negative contribution among leaves by
\[
 \Big(\sum_{i>1}a_i\Big)\sum_{i>1}a_i b_i v_i^2.
\]
Edges to the center give $a_1\sum_{i>1}a_i b_i v_i^2$. This proves nonnegativity. If any negative edge contributes then the strict bound for its absolute value gives strictness. Otherwise the star alone proves it.
\end{proof}

For fixed $r_i\ge0$ with $\sum_{i>1}r_i\le1$ the inequalities $x_i\le r_i^p x_1$ define a convex cone to which Proposition~\ref{prop:kernel} applies. Pointwise dominance without fixed quotas is a different hypothesis. For example the amplitude lists $(1,1,0)$ and $(1,0,1)$ each have the first coordinate dominant. The midpoint in power coordinates has amplitude list $(1,2^{-1/p},2^{-1/p})$, violating that dominance when $p>1$. This distinguishes a test at an individual amplitude from one along all averages.

\section{The triangle calculation}

For three signs no restriction on amplitudes is needed. We give the argument in detail both as an independent route and to explain why a single negative edge need not spoil curvature.

\begin{proposition}\label{prop:three}
The shifted test \eqref{eq:shift} holds for $n\le3$. For $n=3$ the test also holds whenever $g$ is differentiable with $g'(u)>0$ and $u^2g'(u)$ nondecreasing for $u>0$, at regular amplitudes.
\end{proposition}
\begin{proof}
By the star bound assume $a\ge b\ge c>0$ and $a<b+c$. Put
\[
 d=b+c-a,\quad A=2(b+c)-d,\quad B=2b-d,\quad C=2c-d.
\]
Then $0<d\le c$ and $A>B\ge C\ge d$. The four possible absolute sums after identifying opposite patterns are $A,B,C,d$. Write $w_{ij}=\E[\eps_i\eps_jg(|S|)]$ and put
\begin{align*}
 U&=g(A)-g(C),& V&=g(A)-g(B),\\
 X&=g(B)-g(d),& W&=g(C)-g(d).
\end{align*}
The averages are
\[
 4w_{12}=U+X,\quad4w_{13}=V+W,\quad
 4w_{23}=V-W=U-X .
\]
Only the third edge could be negative. If it is, put $h=-w_{23}>0$. Then $W>V>0$, $X>U>0$ and $d<c$. With $z_1=0$, the positive part of the form is $Pz_2^2+Qz_3^2$ with $P=ab w_{12}$, $Q=ac w_{13}$. Its minimum for fixed $z_2-z_3$ is $PQ(z_2-z_3)^2/(P+Q)$. The necessary and sufficient test $bc h/P+bc h/Q\le1$ thus reads
\begin{equation}\label{eq:tri}
 b\frac{2V}{V+W}+c\frac{2U}{U+X}\ge d.
\end{equation}

The ratios $V/W,U/X$ are at least those for $g_*(s)=-1/s$. Indeed each increment of $g$ divided by the corresponding increment of $g_*$ is the average of the nondecreasing function $s^2g'(s)$ against $s^{-2}\,ds$ on the interval. In each ratio both endpoints of the numerator interval are at least the corresponding endpoints of the denominator interval. Moving either endpoint to the right increases the average of a nondecreasing function, by deleting lower or adding higher values. This argument applies to overlapping intervals as well.
The two benchmark ratios are
\[
 R_V=\frac{cCd}{(c-d)AB},\qquad
 R_U=\frac{bBd}{(b-d)AC}.
\]
Now $2bR_V/(1+R_V)\ge dc/(b+c)$ is equivalent to
$2bC(b+c)\ge(c-d)AB+cCd$. The difference is
\[
 d\big(2b^2+4b(c-d)+2c(b-d)+d^2\big)>0.
\]
Interchange $b,c$ to get the other term bounded below by $db/(b+c)$. Summing proves \eqref{eq:tri}. Finally $s^2g_t'(s)=s^2/(s+t)^2$ is increasing, as required.
\end{proof}

For an explicit negative edge take $a=2$, $b=c=1$, $t=1$. The four absolute sums are $4,2,2,0$, so $4w_{23}=-1/5+2/3-1=-8/15$. The other two edges each have $4w_{1j}=4/5$. Even though one edge has the opposite sign, their weighted form is strictly positive off constants. Small changes of the amplitudes give regular examples by continuity.

\section{A quantitative consequence of the test}

There is a useful gain from the large-shift argument. Strictness after integration can be made uniform in the proportions of a fixed number of amplitudes, even when some tend to zero. This avoids a separate analysis of every boundary face in a polynomial certificate.

\begin{theorem}\label{thm:fixed}
Fix $n\ge2$ and $1<p<\infty$, $p\ne2$. In any convex region satisfying Proposition~\ref{prop:kernel}, every finite probability law supported there satisfies
\[
 \J_{F_p}(X)\ge c_{p,n}\J_{\Psi_p}(X),\qquad c_{p,n}>0 .
\]
For $p>2$ there is also an upper bound with finite constant $C_{p,n}$. The lower estimate extends to integrable laws on closed convex cones satisfying the test. On the entire orthant the upper estimate fails for $1<p<2$ already with two signs.
\end{theorem}
\begin{proof}
For the derivative comparison write $b_i=a_i z_i$. Remove the component along $a$ by adding a constant to $z$, and first assume $|a|=|b|=1$, $a\cdot b=0$. For the function $f(u)=u g(|u|)$ with continuous derivative, conditioning on the $i$th sign gives
\begin{align}
 \mathcal L_a(g;z)
 &=\sum_i b_i^2\E f'(R_i+a_i U)-\E B^2g(|S|),\label{eq:contlap}\\
 R_i&=\sum_{j\ne i}\eps_j a_j,\qquad U\ \text{uniform on }[-1,1].\nonumber
\end{align}
The expression on the right is meaningful even when $a_i=0$, as long as $g$ is continuous there. It extends the quadratic form to the compact set of normalized orthogonal pairs with $a_i\ge0$, allowing $b_i\ne0$ when $a_i=0$.

For $g(s)=s$ the form is strictly positive throughout that compact set. On the positive support the star from \eqref{eq:maxedge} proves the assertion if the corresponding $b$ is nonzero, by orthogonality. On the zero coordinates the diagonal term adds $2\E|S|$ times their squared $b$-mass. The term subtracted adds $\E|S|$ times that mass by independence, since those signs are absent from $S$. The net contribution is strictly positive whenever that mass is positive. Hence the minimum is some $\eta_n>0$.

Put $g^{(t)}(s)=t^2(g_t(s)+1/t)=ts/(s+t)$. Uniformly on $[0,\sqrt n]$ this tends to $s$, and the derivative of $u g^{(t)}(|u|)$ tends uniformly to $2|u|$ on the symmetric interval. The latter follows by differentiating $tu|u|/(|u|+t)$. By \eqref{eq:contlap} there is $T_n$ such that for every positive amplitude list under the normalization
\[
 t^2\mathcal L_a(g_t;z)\ge \eta_n/2\qquad(t\ge T_n).
\]
Thus for $-1<q<1$, $q\ne0$, use \eqref{eq:shift} below $T_n$ and integrate just the tail in \eqref{eq:mellin}. The lower bound is
\[
 \frac{\eta_n T_n^{q-1}}{2c_q(1-q)}>0 .
\]
For $q=1$ the minimum itself suffices and for $q>1$ Chapter~\ref{sec:sign} supplies the bound. At every $q>0$ the upper estimate for the normalized form follows from the diagonal bound in \eqref{eq:signQ}.

Restoring the norms multiplies the form for the signed power by $|a|^{p-2}|b_\perp|^2$. This is the scale of \eqref{eq:psi}. The prefactors in \eqref{eq:lapdirect} and \eqref{eq:psi} are fixed. If there are fewer active coordinates use the least lower constant and greatest upper constant among lengths $2,\ldots,n$. The line-segment proof of Proposition~\ref{prop:kernel} now applies to the differences from the corresponding multiples of $\Psi_p$, including the case of identically zero signed sums. Jensen and continuity give the assertions for probability laws.

For failure of the upper bound take $x=(1,1)$ and $h=(1,-1)$. The two-sign formula is
\[
 F_p(x)=\tfrac12\left[(x_1^{1/p}+x_2^{1/p})^p+
                      |x_1^{1/p}-x_2^{1/p}|^p\right].
\]
On the equiprobable points $x\pm\tau h$ the second term contributes $\tfrac12(2/p)^p|\tau|^p(1+o(1))$ to the Jensen difference, and the smooth first term contributes $O(\tau^2)$. The reference deficit is of order $\tau^2$. Their ratio tends to infinity.
\end{proof}

\chapter{Four signs and a finite polynomial proof}\label{ch:four}

\begin{theorem}\label{thm:four}
For $n\le4$ the shifted test holds at all nonnegative amplitudes. Consequently $F_p$ is convex for $1\le p\le2$ and concave for $p\ge2$. For $1<p<\infty$, $p\ne2$, the lower deficit estimate of Theorem~\ref{thm:fixed} holds on the entire orthant, with the upper estimate also valid for $p>2$.
\end{theorem}

The proof is a finite integer calculation using the following sector decomposition. We provide the complete inputs, the recursion for the certificate and exact checks on the output. No sampling in the amplitudes or exponents is involved.

\section{Removing absolute values}

Write $a\ge b\ge c\ge d\ge0$ for the four amplitudes and $a_i$ for their entries in that order. By Lemma~\ref{lem:star} we need only the region $a<b+c+d$. Pair each sign pattern with its negative and keep the one with positive first sign. Order the remaining signs lexicographically with $+$ first. The eight sums, indexed from zero, are
\[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
 0&a+b+c+d&4&a-b+c+d\\
 1&a+b+c-d&5&a-b+c-d\\
 2&a+b-c+d&6&a-b-c+d\\
 3&a+b-c-d&7&a-b-c-d .
\end{array}
\]
The first six are nonnegative. The last is negative. Row six may have either sign, so set $G=a-b-c+d$.

In the region $G\le0$, put $r=a-b$, $f=-G$, $u=b-c$. The amplitudes are the linear forms
\begin{equation}\label{eq:case1}
 (2r+f+d+u,\ r+f+d+u,\ r+f+d,\ d).
\end{equation}
All four parameters are nonnegative. In the region $G\ge0$, set
\[
 g=G/2,\quad h=(b+c+d-a)/2,\quad v=c-d,\quad u=b-c.
\]
The amplitudes now read
\begin{equation}\label{eq:case2}
 (3g+h+2v+u,\ g+h+v+u,\ g+h+v,\ g+h).
\end{equation}
Subdivide this region at $g=h$. For $g\le h$ substitute $g=m,h=m+n$. For $g\ge h$ substitute $g=m+n,h=n$. Here the temporary letter $n$ is a nonnegative real parameter. These three lists of forms cover the required amplitudes. Conversely, substituting any positive parameters in a list gives a point in its stated region. For example in \eqref{eq:case2}, $G=2g$ and the excess of the last three steps over the first is $2h$.

\section{The grounded matrix}

Let $\sigma^k$ be the $k$th representative and let $\eta_k$ be the sign used to turn its sum nonnegative. In \eqref{eq:case1} flip rows six and seven and in \eqref{eq:case2} flip only row seven. Form
\[
 D_k=t+\eta_k\sum_i\sigma_i^k a_i,\qquad D=\prod_{k=0}^7 D_k .
\]
Every $D_k$ is positive when $t>0$. Polynomial edge weights are
\[
 W_{ij}=-a_i a_j
       \sum_{k=0}^7\sigma_i^k\sigma_j^k\prod_{\ell\ne k}D_\ell .
\]
Multiplication by $8D$ thus converts \eqref{eq:shift} into the inequality
\[
 \sum_{i<j}W_{ij}(z_i-z_j)^2\ge0 .
\]
Since $z_1$ can be subtracted from all entries, this is positive semidefiniteness of the symmetric $3$ by $3$ matrix $N$ indexed by $2,3,4$ with entries
\[
 N_{ii}=\sum_{j\ne i}W_{ij},\qquad N_{ij}=-W_{ij}\quad(i\ne j).
\]
In the diagonal sum the edge to the removed vertex must still be included. The entries are homogeneous of degree nine in the four parameters and the shift $t$.

\begin{lemma}[Integer certificate]\label{lem:cert4}
On each of the three parameter lists the leading principal determinants of $N$ have nonnegative integer coefficients, and none is the zero polynomial. The counts of strictly positive coefficients are as follows.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Region & Order one & Two & Three\\
\midrule
$G\le0$ & 668&6495&21111\\
$G\ge0$, $g\le h$ & 668&6558&26509\\
$G\ge0$, $h\le g$ & 678&6599&26731\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}[Exact calculation]
Use arrays on nonnegative five-tuples. The coordinate order is $(r,f,d,u,t)$ or $(m,n,v,u,t)$. For $j=1,\ldots,5$ let $X_j$ be one at the $j$th unit vector and zero elsewhere. Let $\mathbf e$ be one at the zero tuple and zero elsewhere. In addition to entrywise addition and integer scaling the only required operation is
\[
 (A*B)_\alpha=\sum_{\beta+\gamma=\alpha} A_\beta B_\gamma .
\]
One can iterate over nonzero pairs, accumulating by their coordinatewise sum. A product of no arrays is $\mathbf e$. For each of the three rows of the following table, set $A_i$ equal to the linear combination of $X_1,\ldots,X_4$ with coefficients given by the four digits in column $i$.
\begin{center}
\begin{tabular}{cccccc}
\toprule
 & $A_1$ & $A_2$ & $A_3$ & $A_4$ & Flips\\
\midrule
I &2111&1111&1110&0010&$6,7$\\
II &4121&2111&2110&2100&$7$\\
III &3421&1211&1210&1200&$7$\\
\bottomrule
\end{tabular}
\end{center}
For instance row II is \eqref{eq:case2} at $g=m,h=m+n$. The calculation giving the preceding counts uses the following loop, with array products interpreted as $*$.
\begin{enumerate}
\item For each $k=0,\ldots,7$ form $D_k=X_5+\eta_k\sum_i\sigma_i^k A_i$. For each $k$ set $P_k=\prod_{\ell\ne k} D_\ell$.
\item For $1\le i<j\le4$ set $W_{ij}=-A_i A_j\sum_k\sigma_i^k\sigma_j^k P_k$. Set $W_{ji}=W_{ij}$. Calculate $N$ from the displayed diagonal and off-diagonal formulas.
\item Write $x=N_{22}, y=N_{33}, z=N_{44}$ and $r'=N_{23},s'=N_{24},t'=N_{34}$. Compute
\begin{align*}
 L_1&=x,\qquad L_2=xy-(r')^2,\\
 L_3&=z L_2+2r's't'-x(t')^2-y(s')^2 .
\end{align*}
\item For $j=1,2,3$, start two counters at zero. For every nonnegative five-tuple $\alpha$ with $|\alpha|=9j$, increment the first if $(L_j)_\alpha>0$, the second if $(L_j)_\alpha<0$. The first counters are those tabulated above. All nine second counters are zero.
\end{enumerate}
These instructions give the complete bounded calculation. The degree check limits the last loop to $\binom{9j+4}{4}$ tuples at order $j$. The computation can also be replayed using the short program in Appendix~\ref{app:computations}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:four}]
When the parameters and the shift are positive each leading determinant is strictly positive. Successive elimination gives pivots $L_1$, $L_2/L_1$, $L_3/L_2$, all positive. This proves positive definiteness. On boundary faces take limits of positive parameters keeping the shift fixed. The matrix is still positive semidefinite. Merely checking nonnegative leading minors at an individual boundary matrix would be insufficient for that conclusion. The star bound treats the omitted dominance region. Now apply Proposition~\ref{prop:kernel} and Theorem~\ref{thm:fixed}. For $p=1$ let $p\downarrow1$ at fixed power coordinates, using continuity of the finite sum. At $p=2$ independence makes the function linear.
\end{proof}

\section{A direct check and a limitation}

At $a=b=c=d=1$ all unweighted edge averages are equal. Let $g_j=g_t(j)$. The possible absolute sums $4,2,0$ have probabilities $1/8,1/2,3/8$. Since $S^2=4+2\sum_{i<j}\eps_i\eps_j$,
\[
 \E[\eps_i\eps_jg_t(|S|)]
    =\frac{\E[(S^2-4)g_t(|S|)]}{12}
    =\frac{g_4-g_0}{8}>0 .
\]
Thus the special point where several denominators equal $t$ causes no difficulty for positive shifts. As $t\downarrow0$ the form diverges on nonconstant directions. This illustrates why the certificate retains the variable $t$ throughout.

Formula~\eqref{eq:mellin} uses positivity of the shifted form as a sufficient condition. Positivity of all such integrals alone need not imply pointwise positivity. For example put
\[
 H(t)=\one_{[1,2]}(t)+\one_{[4,8]}(t)
                  -\one_{(2,4)}(t).
\]
Its integral against $t^q\,dt$ equals the integral on $[1,2]$ times $1-2^{q+1}+4^{q+1}>0$ for every real $q$. Yet it is negative throughout $(2,4)$.

\chapter{Cancellation and neighborhoods of coefficients}\label{ch:cones}

Here we ask when a shifted comparison at one reference vector can be enlarged to a full neighborhood of coefficient ratios. A fixed shift is easy to perturb. The issue is uniformity as the shift tends to zero near a signed cancellation. We isolate an exact finite test for a uniform positive margin there and use it to construct families with arbitrarily large ratios.

\section{The limiting margin at a singular vector}

Let $A$ be a strictly positive reference vector of length $n\ge2$, and let $a$ be a nearby positive vector. Use a new notation for a direction, $b_i=a_i z_i$. In this chapter put
\[
 S_a=\eps\cdot a,\qquad B_b=\eps\cdot b,\qquad
 C_{a,b}=\sum_i\eps_i b_i^2/a_i .
\]
By \eqref{eq:lap} the shifted form equals
\begin{equation}\label{eq:loc}
 L_t(a,b)=\E\frac{B_b^2-S_a C_{a,b}}{|S_a|+t}.
\end{equation}
The form is unchanged by replacing $b$ by $b+c a$. We can therefore impose $b\perp A$ for all nearby $a$, since $a\cdot A>0$. Let $\mathcal B$ be the unit sphere in $A^\perp$. Define
\[
 Z=\{\eps:S_A=0\},\quad
 K=\{b\in A^\perp:\eps\cdot b=0\text{ for every }\eps\in Z\}.
\]
On $K$ set
\begin{align}
 R_A(b)&=\E\left[\one_{Z^c}
 \left(\frac{B_b^2}{|S_A|}-\sgn(S_A)C_{A,b}\right)\right]
           -\E[\one_Z|C_{A,b}|].\label{eq:worst}
\end{align}
In the first expectation the summand is defined only on $Z^c$ and is set to zero elsewhere. Use $+\infty$ for the minimum over an empty set.

\begin{theorem}[Exact small-shift test]\label{thm:worst}
One has
\begin{align}
 \lim_{\rho\downarrow0}\ \inf_{\substack{|a-A|\le\rho,\ a>0\\
                              0<t\le\rho,\ b\in\mathcal B}}
             L_t(a,b)
      =\min_{b\in K\cap\mathcal B} R_A(b).\label{eq:locmin}
\end{align}
In particular if $L_t(A,b)>0$ on $\mathcal B$ for every $t>0$, the following are equivalent.
\begin{enumerate}
\item There exist $c,\rho>0$ such that $(1+t)^2L_t(a,b)\ge c$ for all positive $a$ with $|a-A|\le\rho$, all $t>0$ and all $b\in\mathcal B$.
\item The minimum in \eqref{eq:locmin} is strictly positive, with $+\infty$ allowed.
\end{enumerate}
\end{theorem}
\begin{proof}
The infima are nondecreasing as the neighborhoods shrink. The negative contribution in \eqref{eq:loc} is uniformly bounded in magnitude since the amplitudes stay away from zero. For any sequence approaching the limit with bounded values above, take a subsequence with $b\to b_0\in\mathcal B$. If a row in $Z$ has $\eps\cdot b_0\ne0$, its positive contribution tends to infinity. Hence $b_0\in K$. The part on $Z^c$ converges by continuity. On $Z$ drop the nonnegative square and use $|S_a|/(|S_a|+t)\le1$ to get the lower limit $R_A(b_0)$.

Conversely fix $b\in K\cap\mathcal B$ and choose
\[
 a_i=A_i+\lambda b_i^2/A_i,\qquad t=\lambda^2,\qquad \lambda\downarrow0 .
\]
For every row in $Z$ this gives $B_b=0$ and $S_a=\lambda C_{A,b}$. Hence the contribution of that row converges to $-|C_{A,b}|$, also when this number is zero. This single perturbation attains all the adverse signs simultaneously. The remaining rows converge to the regular sum, proving \eqref{eq:locmin}.

For the equivalence only shifts bounded away from zero remain. By adding the constant $1/t$ to $g_t$ in \eqref{eq:lap}, the forms $(1+t)^2L_t(a,b)$ extend continuously to $t=\infty$ with value $\mathcal L_a(s;z)$, $z_i=b_i/a_i$. This is positive on $\mathcal B$ at $a=A$ by \eqref{eq:maxedge}. Compactness of the direction sphere and of $[\delta,\infty]$ for each $\delta>0$ now gives a common positive margin on a sufficiently small amplitude neighborhood. Near zero the result follows from \eqref{eq:locmin}. Necessity is immediate from the same identity.
\end{proof}

The absolute value in the last term of \eqref{eq:worst} is essential. For example take $A=(2,1,1)$ and $b=(0,1,-1)$, temporarily unnormalized. Among representatives with positive first sign the sums are $4,2,2,0$. The first three rows in \eqref{eq:worst} contribute $(-2+2+2)/4=1/2$. The last row costs $2/4$ and $R_A(b)=0$. Here $K$ is the line spanned by $b$. Lemma~\ref{lem:star} gives strict positivity at every positive shift at the reference vector, but no uniform positive margin persists under joint perturbation of amplitudes and shift. This leaves the power comparison intact by Proposition~\ref{prop:three}.

The test \eqref{eq:locmin} is finite even with the absolute values. For each of the finitely many assignments of signs $\eta_\eps\in\{\pm1\}$ on $Z$, replace $-|C_{A,b}|$ by $\eta_\eps C_{A,b}$ in its row. The minimum over the assignments gives \eqref{eq:worst} pointwise. Consequently the limiting value is the least among the smallest eigenvalues of these forms restricted to $K$. This procedure is intended for small lists, with no polynomial-time assertion.

\section{Cones from cancellation rank}

If the cancelling rows span $A^\perp$, then $K=0$. The limiting infimum is infinite. For an explicit bound take
\[
 \lambda=\min_{b\in\mathcal B}\E[\one_Z B_b^2]>0 .
\]
For $\|a-A\|_1\le\rho\le\min_i A_i/2$,
\begin{equation}\label{eq:bigZ}
 L_t(a,b)\ge\frac{\lambda}{t+\rho}-\frac{2}{\min_i A_i}
 \qquad(b\in\mathcal B).
\end{equation}
Indeed $|S_a|\le\rho$ on $Z$ and $|C_{a,b}|\le 2/\min_i A_i$ everywhere. This explains the apparent reversal in the role of singularities. A small denominator attached to a nonzero directional sum creates a large positive contribution. Danger arises from directions for which that sum vanishes on the entire cancelling event.

If $A$ is regular, the minimum in Theorem~\ref{thm:worst} is just the minimum of the shifted form at $t=0$. In either the regular or singular case a neighborhood giving the shifted test yields a convex cone in power coordinates. For instance, for sufficiently small $\rho>0$ require
\begin{equation}\label{eq:quota}
 \frac{A_i-\rho/n}{A_1}a_1\le a_i
   \le\frac{A_i+\rho/n}{A_1}a_1\qquad(i>1).
\end{equation}
Scale a nonzero list to make its first entry $A_1$. Its distance from $A$ is then at most $\rho$ even in $\ell_1$. Scaling the amplitudes by $c>0$ in \eqref{eq:lap} with $g_t$ multiplies the form by $c$ and replaces $t$ by $t/c$. The quota inequalities become linear after taking $p$th powers, so Proposition~\ref{prop:kernel} and Theorem~\ref{thm:fixed} apply.

\section{Repeated amplitudes}

For two equal entries of size $a$ with directions $u,v$, let $T$ be the signed sum of the remaining amplitudes. Define $L^+$ by replacing the pair by a single amplitude $2a$ of direction $(u+v)/2$, and $L^-$ by deleting the pair. Here each $L$ denotes the shifted form in $z$ coordinates at the same shift $t>0$. Then
\begin{align}
 L&=\tfrac12(L^++L^-)+\tfrac12 a^2(u-v)^2 H,\label{eq:equalmerge}\\
 H&=\E\frac1{|T|+t}-\frac{\E\psi(2a+T)}{2a},\qquad
 \psi(s)=\frac{s}{|s|+t} .\nonumber
\end{align}
Indeed on agreement the first two linear sums in \eqref{eq:loc} are represented exactly. In $C$ the discarded term is the common sign times $a(u-v)^2/2$. On disagreement the extra term in $C$ averages to zero, while the extra term in $B$ gives its square $a^2(u-v)^2$.

\begin{lemma}\label{lem:equal}
The coefficient $H$ is strictly positive. It stays strictly positive at $t=0$ if the original array is regular.
\end{lemma}
\begin{proof}
Condition on $w=|T|$ and put $s=2a$. The required comparison is
\[
 \frac{\psi(s+w)+\psi(s-w)}{2s}<\frac1{w+t}.
\]
If $0<s\le w$, the left side is the average of $\psi'$ on $[w-s,w+s]$. That interval has both endpoints at least those of $[0,w]$, one strictly larger. Since $\psi'(u)=t/(u+t)^2$ for $u\ge0$, coupling uniform points by the same affine parameter bounds the average strictly by $\psi(w)/w$. For $s\ge w>0$ strict concavity on the positive half-line bounds the left side by $\psi(s)/s\le1/(w+t)$ with strictness from the two different arguments. At $w=0$ use $1/(s+t)<1/t$. If the list is regular then $w\ne0,s$. At zero shift the left side is either zero or $1/s$ in the case $w<s$, in either case strictly below $1/w$.
\end{proof}

A useful consequence for a block of $k$ equal amplitudes is that the form is strictly positive on directions supported on the block with coordinate sum zero. The matrix on the block has constant diagonal and constant off-diagonal entries by permutation symmetry, and is therefore a scalar on the sum-zero subspace. Test the difference of the first two coordinate vectors. Both reduced forms vanish and \eqref{eq:equalmerge} is positive. Moreover that subspace is orthogonal for the form to directions constant on the block, even when the latter have arbitrary entries outside the block. This follows by averaging over permutations of the block.

\begin{theorem}[Binary and ternary scales]\label{thm:scales}
Let $u_0>0$, $u_{j+1}=r_j u_j$ with each $r_j\in\{2,3\}$. Every finite list of these amplitudes, allowing repetitions, satisfies the shifted test strictly on nonconstant directions. A ratio neighborhood \eqref{eq:quota} works for all $p>1$ if the list is regular or its cancelling rows span its perpendicular space.
\end{theorem}
\begin{proof}
At a binary level with at least two copies use \eqref{eq:equalmerge}. At a ternary level with at least three copies split off the sum-zero direction on a block of three as above. On the block mean the three signs can be replaced by a single symmetric step with absolute amplitude $u_j$ or $3u_j$, since $S,B,C$ all use the same sign sum on the block. Those possibilities have probabilities $3/4,1/4$, respectively. Each branch shortens the list and remains on the given scales. Strictness follows either from the internal direction or from the branch retaining the block mean and all outside directions.

If each occupied level has multiplicity below its radix, let $h$ be the highest occupied level. The total below it is at most
\[
 \sum_{j<h}(r_j-1)u_j=u_h-u_0.
\]
A single copy at level $h$ therefore dominates. With two copies use \eqref{eq:equalmerge} once more. The doubled amplitude dominates in the agreement branch and deletion leaves a shorter list. The empty list and singleton have no nonconstant test. This proves the assertion by induction. If the original list is regular then every merged list in the argument is regular, as each signed sum lifts to one of the original rows. The proof then works at $t=0$ too. Theorem~\ref{thm:worst} proves the neighborhood assertion.
\end{proof}

For an example with both cancellation and large spread take six copies at each of $m$ successive levels. Rows balanced separately at every level span the internal sum-zero spaces by swapping two opposite signs within one level and subtracting. To link consecutive levels use sign totals $-2r_j$ and $2$ there, balanced elsewhere. These give cancelling rows whose totals, after multiplying components by their amplitudes, are nonzero multiples of adjacent differences. Hence the weighted rows span $\one^\perp$, equivalently the original rows span $A^\perp$. The length is $6m$ while the largest ratio is at least $2^{m-1}$. Four copies per level suffice if all ratios are two.

\section{Integer lists with many unit entries}

Let $A$ be a positive integer list, $T=\sum_i A_i$, and let $L$ be the number of entries equal to one. Assume
\begin{equation}\label{eq:manyones}
 L\ \ge\ 2+4\sum_{i:\ A_i>1}(A_i+2)^2 .
\end{equation}

\begin{theorem}\label{thm:integer}
Under \eqref{eq:manyones} the shifted test holds whenever $\|a-A\|_1\le\rho$, with the following explicit choices. For odd $T$ take $\rho=1/(8T^3)$. For even $T$ take
\begin{align*}
 \lambda_0&=2^{-L}\min(1,4/L),\qquad \delta=\lambda_0/8,\\
 D&=(1+1/\delta)^2,\quad \rho=\min\{\delta,1/2,1/(2DT^3)\}.
\end{align*}
Consequently the ratio cone \eqref{eq:quota} at this radius works for all $p>1$.
\end{theorem}

\begin{proof}
We first show that after deleting any two entries, the remaining signed sum has a symmetric unimodal distribution on its parity lattice. Here unimodal means that masses do not increase with distance from zero among sites of the same parity.

Consider a step of size $k>1$ and $r\ge4(k+2)^2$ unit steps. Their distribution, after translating and dividing the lattice step by two, is given by the coefficients of $(1+x)^r(1+x^k)$ up to a constant. Write $u_j=\binom rj$, extended by zero, and $d_j=u_{j+1}-u_j$. The increment at index $j$ is $d_j+d_{j-k}$. By symmetry we check only $0\le j\le(r+k-1)/2$. For $j\le(r-1)/2$ both terms are nonnegative. Otherwise $d_j=-d_{r-1-j}$ and $j-k\le r-1-j$. On this central range the differences decrease, by
\[
 \frac{u_{\ell+1}+u_{\ell-1}-2u_\ell}{u_\ell}
 =\frac{(r-2\ell)^2-r-2}{(\ell+1)(r-\ell+1)} .
\]
Indeed the indices needed between $j-k$ and $r-1-j$ lie inside the support and have $|r-2\ell|\le2k+1$. Hence $d_{j-k}\ge d_{r-1-j}$. This proves unimodality.

Every symmetric unimodal law of finite support on a parity lattice is a mixture of uniforms on centered intervals of that lattice. Subtract successive masses from the outside inward to get the mixture coefficients, multiplying each difference by the number of sites in its interval. Convolution preserves this property. For two interval uniforms with $m,n$ sites the unnormalized counts at successive sites $j=0,\ldots,m+n-2$ are
\[
 \min(m,n,j+1,m+n-1-j).
\]
After deleting two entries, \eqref{eq:manyones} leaves enough units to give each remaining step of size $k>1$ its own group of $4(k+2)^2$ units. Convolution of these groups and the remaining binomial law proves the assertion.

For a pair $i,j$, call the residual sum $R$ and let $s_+=A_i+A_j$, $s_-=|A_i-A_j|$. The two shifts have the same parity. For any $s\ge0$ of that parity, the change in $\Prob(|R+s|\le h)$ upon increasing $s$ by two is
\[
 \Prob(R=-h-s-2)-\Prob(R=h-s)\le0
\]
when $h$ has the parity of $R+s$. Thresholds between adjacent lattice values give the same events as the lower attainable thresholds. Thus $|R+s_+|$ stochastically dominates $|R+s_-|$ in the sense of expectations of increasing functions. Their second moments differ by $4A_iA_j$.

Write $k_t(s)=(1+t)^2(g_t(s)-g_t(1))$. Its derivative is at least $1/T^2$ on $[0,T]$, so $k_t(s)-s^2/(2T^3)$ is nondecreasing there. Conditioning away from the pair gives
\begin{align*}
 \E[\eps_i\eps_j k_t(|S_A|)]
 &=\tfrac12\E[k_t(|R+s_+|)-k_t(|R+s_-|)]\\
 &\ge A_i A_j/T^3\ge1/T^3 .
\end{align*}
If $T$ is odd every anchor magnitude is at least one. On the intervals joining these values to the perturbed magnitudes we have $k_t'\le4$. Thus each unweighted edge loses at most $4\rho\le1/(2T^3)$. If $T$ is even and $t\ge\delta$, then $k_t'\le D$ globally and the same conclusion holds.

It remains to prove a lower bound for the cancellation mass when $T$ is even. Condition on the signs $\sigma_i$ at entries larger than one and let $s$ be their sum weighted by $A_i$. By \eqref{eq:manyones}, $|s|\le L-2$ and $s\equiv L\pmod2$. The unit signs can sum to $-s$, with conditional probability at least $2^{-L}$. For a direction $b$ let $\beta$ be the mean of the $b_i$ over the unit entries and set $v_i=b_i-\beta$ on those entries. Conditional on the sum $-s$, the signs there are exchangeable with off-diagonal correlation $(s^2-L)/(L(L-1))$, by squaring their sum. Thus the mean of $\sum v_i\eps_i$ is zero and its variance is
\[
 \frac{L^2-s^2}{L(L-1)}\sum_{A_i=1} v_i^2
 \ \ge\ \frac4L\sum_{A_i=1}v_i^2 .
\]
The remaining contribution to $B_b$ on this event is $\sum_{A_i>1}\sigma_i(b_i-\beta A_i)$. Squaring and averaging over those independent signs after taking the lower bound on slice probability yields
\[
 \E[\one_Z B_b^2]\ge\lambda_0\|b-\beta A\|_2^2 .
\]
This is at least $\lambda_0$ for $b\in\mathcal B$. Now \eqref{eq:bigZ} is positive for $0<t<\delta$, because $t+\rho\le\lambda_0/4$. This completes the proof.
\end{proof}

One copy of each size $2,\ldots,K$ together with the units in \eqref{eq:manyones} realizes spread $K$ in length $O(K^3)$.

\chapter{Merging the two largest signs}\label{ch:merge}

The four-sign result controls the base of a second argument. Here we restrict attention to exponents above two and retain the power in the calculation. The resulting estimates improve on the general bound when five or six signs are present. We estimate the residual sum first and then obtain the quantitative conclusion by compactness.

\begin{theorem}\label{thm:fivesix}
For $n\le5$ and $p\ge49/20$, or $n\le6$ and $p\ge5/2$, one has
\[
 \J_{F_p}(X)\asymp_{p,n}\J_{\Psi_p}(X)
\]
for all integrable nonnegative power-coordinate vectors $X$. In particular $F_p$ is concave and equality in Jensen holds precisely on rays.
\end{theorem}

Only $0<q=p-2<1$ needs proof. We assume strictly positive amplitudes until considering the boundary.

\section{A one-dimensional correction}

Take two largest amplitudes $a\ge b$, temporarily with $a>b$, and write
\[
 A=a+b,\quad t=\frac{a-b}{a+b},\quad v=\frac bA=\frac{1-t}{2}.
\]
Let $R$ be the signed sum of the remaining steps. For $s>0$ and $r\ge0$ put
\begin{align*}
 H_s(r)&=(1+q)\E|r+sU|^q\\
 &=\frac{(r+s)|r+s|^q-(r-s)|r-s|^q}{2s},\\
 H_0(r)&=(1+q)r^q,\qquad D_t(r)=H_1(r)-H_t(r),
\end{align*}
where $U$ is uniform on $[-1,1]$. We write $L=\mathcal L_a(s^q;z)$ using the entire list as subscript when unambiguous.

Condition on agreement or disagreement of the first two signs. Replace the pair in these branches by one amplitude $a\pm b$ with direction $(az_a\pm bz_b)/(a\pm b)$. Call the reduced forms $L^+$ and $L^-$. Then
\begin{equation}\label{eq:pairgeneral}
 L=\frac{L^++L^-}{2}
    +\frac{ab}{2}(z_a-z_b)^2 A^q\,\E D_t(|R|/A).
\end{equation}
To verify the formula note that $S,B$ in \eqref{eq:lap} are represented exactly after merging. In the coefficient of the common sign in $C$ the difference is
\[
 a z_a^2\pm b z_b^2-\frac{(a z_a\pm b z_b)^2}{a\pm b}
 =\pm\frac{ab}{a\pm b}(z_a-z_b)^2 .
\]
Averaging $S|S|^q$ multiplied by the common sign yields the divided difference defining $H_s$ after dividing by the merged amplitude and rescaling. This proves \eqref{eq:pairgeneral}.

If $a$ dominates all remaining amplitudes, Lemma~\ref{lem:star} suffices. Otherwise $a-b<(n-2)b$ so $t<(n-2)/n$. In the normalization by $A$, each residual amplitude is at most $v$. We show that the expectation of $D_t$ is strictly positive in the two stated ranges. Individual values of $D_t$ can be negative. For instance $D_0(1)=2^q-(1+q)<0$.

\section{A bound in terms of the mean}

Set
\begin{align*}
 \delta&=1-q,\quad k=q(q+1)/2,\quad
 \ell=k\delta(1+\delta)/12,\\
 P(r)&=1+kr^2-(1+q)r^q .
\end{align*}
For $0\le r\le1$ the expansion of $H_1$ is the even part of $(1+r)^{1+q}$, hence
\[
 H_1(r)\ge1+kr^2+\ell r^4 .
\]
All even coefficients beyond the constant are positive since the negative factors in each occur in pairs. Continuity permits the endpoint. For $r\ge t$ Jensen applied to $r+tU\ge0$ gives $H_t(r)\le(1+q)r^q$. Thus $D_t$ dominates either $W=P$ or $W=P+\ell r^4$ on $[t,1]$. For $t>0$ and $0\le r\le t$, use $H_t(r)=t^q H_1(r/t)$. Every nonconstant even term in $D_t$ has a factor $1-t^{q-2j}<0$ when $0<t<1$, so $D_t$ is concave there by convergence on the open interval and continuity at its endpoints.

\begin{lemma}\label{lem:mean}
Take $9/20\le q<1$ and $0\le t<1$. For either choice of $W$ write $m=W(1/2)$, $\beta=-W'(1/2)$. Then $\beta>0$, $\beta/(2q)\le29/40$. If a finite collection of numbers in $[0,1]$ has mean $\bar r\le v$, the arithmetic mean of their $D_t$ values is at least
\begin{equation}\label{eq:meanlow}
 \min\{m+\beta(1/2-\bar r),\ (q-\beta/2)(1-t)\}.
\end{equation}
For $W=P$ one has $\beta\ge5/9$.
\end{lemma}
\begin{proof}
For $P$ the slope magnitude is $q(q+1)(2^{1-q}-1/2)$. After division by $2q$ this is decreasing since $(q+1)\log 2>1$. The inequality $\log 2>0.692$ follows by retaining three terms of the expansion $2\sum_{j\ge0}(1/3)^{2j+1}/(2j+1)$, obtained by integrating the geometric series. At $q=9/20$ use $2^{11/20}<3/2$ to get $29/40$. For the lower bound split the interval at $1/2,2/3$. On the successive pieces $2^{1-q}$ is at least $7/5,5/4,1$, respectively. Multiplying by the endpoint lower bounds for $q(q+1)$ gives the claim. The quartic decreases the slope magnitude by $\ell/2<1/12$ and leaves it positive.

Both choices of $W$ are convex on $[0,1]$, so their tangent $m+\beta/2-\beta r$ is a lower bound for $D_t(r)$ on $[t,1]$. On $[0,t]$ use concavity and $D_t(0)=1-t^q$. The line with slope $-\beta$ and intercept $\min(m+\beta/2,1-t^q)$ is below $D_t$ on the whole interval. Average it and use $1-t^q\ge q(1-t)$ and $\bar r\le(1-t)/2$ in the second term.
\end{proof}

We will also use a pointwise nonnegativity bound for $0\le r\le t$. It holds if $t\le3/5$, $q\ge9/20$, or if $t\le2/3$, $q\ge1/2$. By concavity it suffices to check $t$ and zero. At $t$,
\[
 D_t(t)\ge1+kt^2-(2t)^q .
\]
This is nonnegative for $t\le1/2$. For $t>1/2$ bound $(2t)^q$ by $1+q(2t-1)$. The increasing ratio $(2t-1)/t^2$ is at most $5/9$ and $3/4$ in the respective ranges, each bounded by $(1+q)/2$.

\section{Large residuals}

For $r\ge1$ put $G(r)=(q+1)r^q-H_1(r)$. Its series in descending powers, from the odd part of $(1+1/r)^{1+q}$, has positive coefficients:
\[
 G(r)=\sum_{j\ge1}c_j r^{q-2j},
 \qquad c_1=(q-q^3)/6\le1/15.
\]
The bound follows by maximizing the cubic. At $1$ the sum, by monotone convergence as $r\downarrow1$, equals $q+1-2^q<9/100$. Here is a rational check of the last numerical bound. The concave function $q+1-2^q$ has tangent at $1/2$ with positive slope, since $\log 2<7/10$ from the exponential series and $\sqrt2<10/7$. Its value at $1/2$ is below $43/500$ and the slope is bounded by $1-(707/500)(173/250)$, using $\sqrt2>707/500$ and the preceding estimate of $\log 2$. Through $2/3$ the tangent is bounded by
\[
 \frac{43}{500}+\frac{1-(707/500)(173/250)}{6}<\frac9{100}.
\]
Past $2/3$ the function decreases, since $2^{2/3}>3/2$. Therefore $D_t(r)\ge-G(r)>-9/100$. For $r\ge11/8$ we have the improvement
\begin{align*}
 G(r)&\le r^{q-2}\big[c_1(1-r^{-2})+G(1)r^{-2}\big]\\
 &\le\frac8{11}\left[\frac1{15}
      +\left(\frac9{100}-\frac1{15}\right)\frac8{15}\right]<\frac3{50}.
\end{align*}

\section{Three remaining amplitudes}

For five signs $t<3/5$ outside dominance. Use $W=P$ and $q\ge9/20$. The following two values are needed:
\[
 P(1/2)>1/50,\qquad P(5/8)>-3/50 .
\]
At the lower endpoint these follow from $2^{-9/20}<7321/10000$ and $(5/8)^{9/20}<81/100$, by raising to twentieth powers. Both values increase with $q$. At $1/2$ this follows from $(1+q)\log2>1$. At $5/8$ the derivative divided by $(5/8)^q$ equals
\[
 (q+1/2)(5/8)^{2-q}-1+(1+q)\log(8/5)>0 .
\]
For instance lower bound the power by $(5/8)^2$ and use $\log(8/5)\ge6/13$, from integrating $1/u$ or its midpoint bound.

Let the three residual amplitudes be $v\ge x\ge y\ge z\ge0$, where $v$ denotes the cap. The four equally weighted magnitudes are
\[
 r_0=x+y+z,\quad x+y-z,\quad x-y+z,\quad |x-y-z| .
\]
The latter three belong to $[0,1]$. Their sum is $r_0$ or $4x-r_0$, so their mean is at most $v$. If $5/8\le r_0\le11/8$, their mean is at most $11/24$, using $4x\le2$. The second entry in \eqref{eq:meanlow} is at least $99/2000$ since $1-\beta/(2q)\ge11/40$ and $1-t\ge2/5$. Thus the three contributions total more than $3/50$ and in the middle interval more than $1/8$, since $1/50+5/(9\cdot24)>1/24$.

On $[t,1]$ use $D_t\ge P\ge P(1)=-q(1-q)/2\ge-1/8$ since $P$ decreases there. On $[0,t]$ we proved nonnegativity, and above one the bound $-9/100$ suffices. Outside the middle interval the loss of the $r_0$ term is at most $3/50$ by $P(5/8)$ and the estimate at $11/8$. In both cases the total is positive.

\section{Four remaining amplitudes}

For six signs use $t<2/3$, $q\ge1/2$. We improve the uniform loss estimate to
\begin{equation}\label{eq:sixloss}
 D_t(r)\ge-211/2048\qquad(r\ge0).
\end{equation}
Only $[t,1]$ requires work. Retain the next even coefficient $\ell h$ at degree six in $H_1$, where $h=(2+\delta)(3+\delta)/30$. Since $P'(1)=0$ and $P''(r)\ge2k(1+\delta)$ on $(0,1]$, with $u=1-r$ we have
\begin{align*}
 D_t(r)&\ge -q\delta/2+k(1+\delta)u^2\\
 &\hspace{2em}+\ell(1+h)-\ell(4+6h)u\\
 &\ge -q\delta/2+\ell\big[1+h-\delta(4+6h)^2/48\big].
\end{align*}
Here we used $r^j\ge1-ju$ and completed the square. As $1/5+\delta/6\le h\le7/24$, the bracket is at least
\[
 6/5+\delta(1/6-529/768)\ge6/5+1/12-529/1536>15/16 .
\]
With $s=q\delta\le1/4$ one has $\ell=s(2+s)/24$. The increasing function $s/2-(15/16)s(2+s)/24$ takes the value $211/2048$ at $1/4$. This proves \eqref{eq:sixloss}.

Let the residual amplitudes be $v\ge w\ge x\ge y\ge z\ge0$. Fix the sign of $w$ positive. Remove the patterns $++++$ and $+++-$ from the eight choices. Each of the other six magnitudes is at most $2v$ and their mean is at most $v$. To see both assertions simultaneously, divide by $v$ and consider the ordered simplex $1\ge w'\ge x'\ge y'\ge z'\ge0$. It is the convex hull of the five vectors having successively zero through four initial ones and remaining entries zero, by taking successive differences. Each magnitude and their sum are convex. At these vertices the maximal magnitudes are $0,1,2,1,2$ and the sums are $0,6,4,6,6$.

Use \eqref{eq:meanlow} with $W=P+\ell r^4$. Its value at $1/2$ increases in $q$, since $\partial_q P(1/2)\ge1/4$ and $\partial_q\ell\ge-5/48$ by the formula using $s$. At $q=1/2$ it is
\[
 \frac{2243}{2048}-\frac{3\sqrt2}{4}>\frac{211}{6144},
\]
as $3259^2>2\cdot2304^2$. The second entry in the minimum is at least $11/240>211/6144$. The six contributions therefore more than compensate the two losses in \eqref{eq:sixloss}. This proves strict positivity of the correction average.

\section{Strictness and zero amplitudes}

\begin{proof}[Proof of Theorem~\ref{thm:fivesix}]
The case $q\ge1$ follows from Chapter~\ref{sec:sign}. For smaller $q$ use Theorem~\ref{thm:four} as the base and proceed by induction. Under dominance use Lemma~\ref{lem:star}. Outside it, both shortened forms in \eqref{eq:pairgeneral} are nonnegative by induction, since reducing six signs to five only enlarges the admissible range. If the two selected directions differ, the correction is strictly positive. Otherwise the agreement branch retains every distinct direction present and is strictly positive for a nonconstant direction.

At $a=b$ the disagreement direction as written may be undefined. Approach by $a>b$ keeping all $z_i$ fixed, and discard the nonnegative disagreement form before taking limits. The agreement expression and the correction are continuous because $H_t(r)\to H_0(r)$ even when $r=0$. The proved lower bounds apply at $t=0$. If the list is exactly on the dominance boundary the star proof already gives strictness.

Normalize $|a|=|b'|=1$, $b'\perp a$, where $b'_i=a_i z_i$. Formula~\eqref{eq:contlap} extends the form continuously to the compact set allowing zero amplitudes, since $(u|u|^q)'=(1+q)|u|^q$. The contribution from $b'$ on the zero indices is $q\E|S|^q$ times its squared norm there. It is positive if that part is nonzero. On the active part use strictness at the shorter length. Hence the normalized form is bounded above and below by finite positive constants. The comparison now follows exactly as in Theorem~\ref{thm:fixed}.
\end{proof}

The numerical thresholds result from balancing a group of controlled residuals against one or two losses. The proof does not predict a transition at either number. For seven signs, replacing the residual distribution by an arbitrary list with the same upper bound on its entries would discard the information about how many residuals are large.

\chapter{Many small steps}\label{ch:diffuse}

The sign comparison admits a second large-length argument in which the important parameter is the largest normalized amplitude. A normal approximation for $S$ alone does not control the Hessian. We need the approximation under the directional weight $B^2$, where the coefficients in $B$ need not be small. This chapter uses $M$ for the largest amplitude. Starting in Chapter~\ref{ch:marked} it will denote the largest squared mass.

Normalize the amplitudes and direction by
\[
 |a|=|b|=1,\qquad a\cdot b=0,\qquad M=\max_i a_i
\]
with $a_i\ge0$. Write $S=\sum_i a_i\eps_i$, $B=\sum_i b_i\eps_i$. Let $G$ denote a standard real Gaussian.

\section{A weighted normal approximation}

\begin{lemma}\label{lem:weightednormal}
For any real Lipschitz function $f$ with constant $L$,
\begin{align*}
 |\E f(S)-\E f(G)|&\le4LM^{1/3},\\
 |\E[B^2f(S)]-\E f(G)|&\le15LM^{1/3}.
\end{align*}
\end{lemma}
\begin{proof}
Put $\eta=M^{1/3}$ and smooth by $f_\eta(x)=\E f(x+\eta G)$. The error is bounded everywhere by $L\eta$. Convolving the almost-everywhere derivative of the Lipschitz function with the Gaussian density and differentiating that density gives
\[
 \|f_\eta''\|_\infty\le L/\eta,\qquad
 \|f_\eta'''\|_\infty\le2L/\eta^2 .
\]
Indeed the Gaussian derivative factors after scaling are $-G$ and $G^2-1$ and their absolute moments are at most one and two.

Replace the terms of $S$ one at a time by independent Gaussians of the same variances. A second-order Taylor expansion around the sum of the other terms cancels the constant, linear and quadratic terms after expectation. The total absolute remainder is at most
\[
 \tfrac16\|f_\eta'''\|_\infty
      (1+\E|G|^3)\sum_i a_i^3\le\frac{4LM}{3\eta^2},
\]
using $\E|G|^3\le\sqrt{\E G^2\,\E G^4}=\sqrt3$. The Gaussian sum is standard. Add the two smoothing errors to prove the first estimate.

For the weight, expand $B^2-1$ as a sum over ordered pairs $i\ne j$. The mixed difference gives
\[
 \E[\eps_i\eps_j f_\eta(S)]
   =a_i a_j\,\E f_\eta''(R_{ij}+a_i U_i+a_j U_j),
\]
where $R_{ij}$ omits both signs and $U_i,U_j$ are independent uniforms on $[-1,1]$, independent of the residual. Moving back to signs costs at most $4M$ in the argument of the derivative. Since $(\sum_i a_i |b_i|)^2\le1$, summing all errors costs at most $8LM/\eta^2$. The shared second derivative term has coefficient
\[
 \sum_{i\ne j}a_i b_i a_j b_j=-\sum_i a_i^2 b_i^2 ,
\]
of absolute value at most $M^2$. Therefore
\[
 |\E[(B^2-1)f(S)]|
  \le 2L\eta+8LM/\eta^2+LM^2/\eta\le11L M^{1/3},
\]
where we used $\E B^2=1$ to remove smoothing. The first estimate now gives the second.
\end{proof}

\begin{corollary}[Directional limit for signs]\label{cor:diffuse}
For $2<p\le3$, $q=p-2$, at positive coordinates $x_i=a_i^p$ and $h_i=a_i^{p-1}b_i$ one has
\[
 \left|\frac{\partial_h^2\Phi_{p,1}}{\partial_h^2\Psi_p}
 -\gamma_{p,1}\right|\le\frac{62}{q}M^{q/3}.
\]
For any $0<q_0\le1$ set $\alpha=(q_0/124)^{3/q_0}$. Whenever $p\ge2+q_0$, $F_p$ is strictly concave off rays on the cone
\[
 \max_i x_i^{1/p}\le\alpha\left(\sum_i x_i^{2/p}\right)^{1/2},\qquad x_i\ge0 .
\]
\end{corollary}
\begin{proof}
Let $\eta=M^{1/3}$. The function $f(s)=(|s|+\eta)^q$ differs from $|s|^q$ by at most $\eta^q$ and has Lipschitz constant at most $\eta^{q-1}$. Thus the two errors for $|s|^q$ in Lemma~\ref{lem:weightednormal} are at most $6\eta^q$ and $17\eta^q$. For a diagonal variable $R_i+a_iU$ in \eqref{eq:signQ}, couple $U$ to the removed sign by multiplying it by an independent uniform on $[0,1]$, meaning $U=\eps_i V$ with $V$ uniform there. The argument changes by at most $M$, costing at most $M^q$ for the power. It follows that
\[
 |\mathcal Q_q-q\E|G|^q|
 \le(2\cdot7+17)\eta^q=31\eta^q .
\]
Use \eqref{eq:signQ}, \eqref{eq:psi}, and $(q+1)\E|G|^q=\gamma_{p,1}$. This proves the displayed estimate. Since $\gamma_{p,1}\ge1$ by Jensen, the prescribed $\alpha$ makes the error at most $1/2$ throughout $q_0\le q\le1$. Larger exponents are covered by Theorem~\ref{thm:sign}.

It remains to justify the cone. For $0<r\le1$ the function $T_r(x)=(\sum_i x_i^r)^{1/r}$ is concave on $x\ge0$. Indeed apply concavity of the scalar power to the convex combination of $x/T_r(x)$ and $y/T_r(y)$ with weights proportional to $T_r(x),T_r(y)$. This gives $T_r(x+y)\ge T_r(x)+T_r(y)$, with zero vectors handled directly. Homogeneity gives concavity. Each inequality $x_i\le\alpha^p T_{2/p}(x)$ defines a convex set. The local bound extends along segments on their active supports and then to the boundary as before.
\end{proof}

The estimate on the curvature ratio holds after undoing normalization and removing the radial direction, with $M=\max_i a_i/|a|$ and every nonradial $h$. Thus on lists for which $M$ is uniformly small along the Jensen segments, the Gaussian deficit ratio is accurate even if the perturbation is concentrated on a single coordinate. The estimate gives an absolute error and asserts no one-sided Gaussian bound at these non-even powers.

\section{A density bound from chains}

For powers below two we return to the shifted kernels. Formula~\eqref{eq:contlap} gives
\begin{equation}\label{eq:recipdiag}
 L_t(a,b)=\E\frac{B^2}{|S|+t}
       -\sum_i b_i^2 \E\frac{t}{(|R_i+a_iU|+t)^2}.
\end{equation}
At small $t$ it is the density after inserting the uniform variable that controls the second term.

\begin{lemma}\label{lem:chain}
Suppose $a_i>0$, $\max_i a_i/\min_i a_i\le R$ and $|a|=1$. Each variable $R_i+a_iU$ has a density bounded by $R$.
\end{lemma}
\begin{proof}
Put $m=\min_i a_i$ and $c_k=2^{-k}\binom{k}{\lfloor k/2\rfloor}$. Regard a sign pattern on $n-1$ indices as the set of its positive entries. A maximal nested chain is obtained by adding indices in the order of a uniform random permutation. Along such a chain the signed sum increases by at least $2m$ in each step. An interval of length $2a_i$ therefore contains at most $\lfloor a_i/m\rfloor+1$ chain values. Each fixed set of size $j$ lies in the chain with probability $1/\binom{n-1}{j}$. Summing these probabilities over the sets whose values lie in the interval bounds the fraction of all sets there by $(a_i/m+1)c_{n-1}$.

The estimate $c_k\le1/\sqrt{k+1}$ follows for even $k=2j$ by induction from
\[
 \frac{c_{2j+2}}{c_{2j}}=\frac{2j+1}{2j+2},
 \qquad (2j+1)(2j+3)<(2j+2)^2.
\]
For odd $k$ use $c_k=c_{k+1}$. Convolution with the uniform density now bounds the desired density by
\[
 \frac{(a_i/m+1)c_{n-1}}{2a_i}\le\frac{c_{n-1}}m\le R ,
\]
using $m\ge1/(R\sqrt n)$.
\end{proof}

\section{Long comparable lists}

\begin{theorem}\label{thm:comparable}
Fix $R\ge1$. With
\[
 \kappa=\frac{e^{-1/2}}{\sqrt{2\pi}},\quad
 \delta=e^{-(R+1)/\kappa},\qquad L=(1+1/\delta)^2,
\]
put
\[
 m_R=\min\{(\delta^2/15)^3,(\kappa/(48L))^3\},
 \qquad N(R)=\lceil R^2/m_R^2\rceil .
\]
If $n\ge N(R)$, the shifted test holds for all lists with $\max a_i\le R\min a_i$. Consequently the sign comparison holds for real functions of these lengths whose pointwise magnitudes satisfy this condition, for every $p\ge1$.
\end{theorem}
\begin{proof}
Normalize as above, dropping the trivial all-zero case. We have $M\le R/\sqrt n\le m_R$. For $0<t\le\delta$ the diagonal sum subtracted in \eqref{eq:recipdiag} is at most $2R$ by Lemma~\ref{lem:chain} and
\[
 \int_\R \frac{t}{(|s|+t)^2}\,ds=2 .
\]
The first term is at least $\E[B^2/(|S|+\delta)]$. The weighted normal approximation with Lipschitz constant $\delta^{-2}$ bounds this below by
\[
 2\kappa\log\left(\frac{1+\delta}{\delta}\right)
   -15\delta^{-2} M^{1/3}\ge 2R+1 ,
\]
by integrating the Gaussian density on $[-1,1]$, where it is at least $\kappa$.

For $t\ge\delta$ multiply \eqref{eq:recipdiag} by $(1+t)^2$. The functions
\begin{align*}
 A_t(s)&=\frac{(1+t)^2}{s+t}-(1+t),\\
 D_t(s)&=\frac{(1+t)^2t}{(s+t)^2}-(1+t)
\end{align*}
have Lipschitz constants at most $L,2L$ on the nonnegative half-line. The constants subtracted cancel because the total mass on each side is one. Apply Lemma~\ref{lem:weightednormal} to their compositions with absolute value. Use also the coupling $\eps_i V$ above with expected displacement at most $a_i/2$. Thus the scaled difference departs from its Gaussian counterpart by at most
\[
 15L M^{1/3}+8L M^{1/3}+L M\le24L M^{1/3}.
\]
The corresponding Gaussian quantity is
\[
 \E\frac{(1+t)^2|G|}{(|G|+t)^2}
 \ge \E[|G|\one_{\{|G|\le1\}}]\ge\kappa .
\]
The choice of $m_R$ leaves a margin at least $\kappa/2$. This proves the shifted test for all $t$. The cone in power coordinates is the intersection of the half-spaces $x_i\le R^p x_j$. The function comparison follows by the normalization of Chapter~\ref{sec:transfer} and Proposition~\ref{prop:kernel}, with $p=1$ by convexity of the first absolute moment.
\end{proof}

The threshold is large even for moderate $R$. The result is useful as a uniform statement over a growing number of steps and over both power ranges. It is possible to give a much wider explicit neighborhood of the equal vector than this threshold would suggest at moderate lengths.

\section{An explicit neighborhood at every length}

\begin{proposition}\label{prop:near}
For $n\ge2$ the shifted test holds if
\[
 \max_i a_i\le\left(1+\frac{c_n}{20\sqrt n}\right)\min_i a_i .
\]
Here $c_n=2^{-n}\binom n{\lfloor n/2\rfloor}$. This is a sufficient ratio condition in the function comparison for every $p\ge1$.
\end{proposition}
\begin{proof}
Normalize $\min_i a_i=1$ for a nonzero list and put $e=|a-\one|\le c_n/20$. Then $\|a-\one\|_1\le1/20$ by the central binomial bound. Translate the direction in $z$ to make $b_i=a_i z_i$ have sum zero and normalize $|b|=1$. This permits direct comparison to the list $\one$ using the same $b$.

At the equal list let $Z=\sum_i\eps_i$. Each unweighted edge equals $\E[(Z^2-n)g_t(|Z|)]/[n(n-1)]$ by exchangeability. The total variance factor $\sum_{i<j}(b_i-b_j)^2$ equals $n$. Write the increasing function $g_t$ on the attainable magnitudes as a constant plus nonnegative increments of indicators of upper intervals. Each indicator gives a nonnegative covariance with $Z^2$, by comparing two independent copies. Keeping only the first increment gives
\[
 L_t(\one,b)\ge
 \begin{cases}
 2c_n/[t(t+2)] & n\ \text{even},\\
 4c_n/[(t+1)(t+3)] & n\ \text{odd}.
 \end{cases}
\]
Indeed the lowest magnitude is zero with mass $c_n$ for even $n$ and one with mass $2c_n$ for odd $n$. Its negative contribution to $Z^2-n$ determines the positive contribution of the complement by zero mean.

In \eqref{eq:recipdiag} the first expectation changes by at most $\sqrt3 e/t^2$ by Cauchy--Schwarz, $\E B^4\le3$ and $\E|S-Z|^2=e^2$. Coupling the diagonal arguments with the same signs and uniform gives squared distance in mean at most $e^2$ and the diagonal function has Lipschitz constant $2/t^2$. The total cost is below $c_n/(5t^2)$. For even $n$ and $t\ge1/3$ the displayed margin is at least $2c_n/(7t^2)$. For odd $n$ and $t\ge1$ it is at least $c_n/(2t^2)$.

If $n$ is odd and $0<t\le1$, both $S$ and $Z$ stay at least $1/2$ from zero with the same sign. The first expectation changes by at most $4\sqrt3 e$. Write the diagonal expectation as $a_i^{-1}\E[\eps_i\psi(S)]$ with $\psi(s)=s/(|s|+t)$. On the relevant intervals $|\psi'|\le1/2$ since $t/(u+t)^2\le1/(4u)$ for $u>0$. The argument change costs at most $e/2$ and replacing $a_i^{-1}$ by one costs at most $e$. The total change is below $c_n/2$, the minimum equal-list margin on this range.

For even $n$ and $t\le1/3$ use the balanced rows $Z=0$. Their conditional off-diagonal sign correlation is $-1/(n-1)$ by squaring the sum, so
\[
 \E[B^2\one_{\{Z=0\}}]=c_n n/(n-1).
\]
As $|S|\le1/20$ there, the first term in \eqref{eq:recipdiag} exceeds $2c_n$. For the diagonal use the half increment of $\psi$ over $[R_i-a_i,R_i+a_i]$ after conditioning. This interval is contained in the interval of radius $1+1/20$ around the corresponding equal-list residual. Those centers are odd integers and each has mass at most $c_{n-1}=c_n$. The enlarged intervals overlap with multiplicity at most two. Since $\int_\R\psi'=2$, the expected half increment is at most $2c_n$. Division by $a_i\ge1$ and averaging with weights $b_i^2$ preserves the bound. This settles the last shift range.
\end{proof}

The parity split is essential to this proof. At odd length a perturbation by less than one in $\ell_1$ cannot create a new cancellation. At even length many signed sums can leave zero at once, but on their original rows the weighted square remains large for every direction perpendicular to $\one$.

\chapter{Functions, Hilbert spaces and operator planes}\label{sec:transfer}
In this chapter we use the following ranges, always excluding $p=2$ unless explicitly included.
\begin{itemize}
 \item For $d\ge2$, take any $p>0$.
 \item For signs take $p>1$ at lengths up to four, $p\ge49/20$ at length five, $p\ge5/2$ at length six, and $p\ge64/25$ at arbitrary length.
\end{itemize}
These are the global strictness ranges from Theorems~\ref{thm:main}, \ref{thm:sign}, \ref{thm:four} and \ref{thm:fivesix}. The scalar normalization below also works for restricted cones whenever the pointwise power coordinates lie in a common closed convex cone on which the Jensen comparison holds.

\section{Scalar and Hilbert-valued functions}
Take any measure space and set $x_i(t)=|f_i(t)|^p$, $m_i=\int x_i$, $w=\sum_i x_i$ and $M=\int w$. For $M>0$ use the probability $w\,d\mu/M$ on $\{w>0\}$ and set $X=x/w$. By homogeneity and symmetry of the steps, the first quantity of \eqref{eq:function} minus the second, multiplied by $\sigma$, equals $M\J_\Phi(X)$. The integrals can be restricted to $\{w>0\}$, a countable union of sets of finite measure. In this representation
\[
 M\J_\Psi(X)=\sigma\left(\int\Big(\sum_i |f_i|^2\Big)^{p/2}\,d\mu
                       -\Big(\sum_i\|f_i\|_p^2\Big)^{p/2}\right).
\]
Thus all the stated deficit comparisons apply. If $M=0$ the functions vanish almost everywhere. Otherwise equality between the quantities in \eqref{eq:function} means exactly that $|f_i|/\|f_i\|_p$ agree almost everywhere for all inputs of positive norm. For $d=2$ the same holds for complex functions, since their phases can be absorbed in the $U_i$. In particular this proves the reversal asked for in \cite{JT}. At $p=2$ equality always follows from independence and centering.

\begin{corollary}\label{cor:hilbert}
For $d=1$ use real Hilbert-valued functions and signs. For $d=2$ use complex Hilbert-valued functions and phases. With strongly measurable inputs of finite $p$-moment, \eqref{eq:function} holds in the indicated direction with the Hilbert norm on the left. Equality holds precisely when for almost every $t$ the vectors
\[
 f_i(t)/\|f_i\|_p\qquad(\|f_i\|_p>0)
\]
agree up to scalar factors of modulus one that may depend on $t$ and $i$.
\end{corollary}
\begin{proof}
Restrict to a common separable subspace containing all essential ranges. Choose an orthonormal basis and map a vector $v$ to the scalar Gaussian series $Z(v)=\sum_j v_j g_j$, with independent standard real or circular complex Gaussians in the appropriate field. The series converges in mean square and almost surely for each $v$, and $\E|Z(v)|^p=c_p\|v\|^p$ for a fixed positive constant. Pointwise limits of partial sums, set to zero on the exceptional set, give jointly measurable representatives. Apply the scalar comparison to $Z(f_i(t))$ on the product space. Linearity almost surely for these finitely many vectors and Gaussian scaling cancel $c_p$ from both sides.

Equality forces the Gaussian images of every pair of normalized vectors to have equal absolute values almost surely for almost every $t$. On the span of a fixed pair the Gaussian functional has full support in the dual space. Continuity gives the same equality for all linear functionals there, which forces the claimed scalar relation, including simultaneous vanishing. Conversely that relation implies the scalar equality condition.
\end{proof}

\section{Tracial two-planes and a Gaussian test}
Here a planar representation gives a comparison with an observable Gaussian deficit. Let $(\mathcal M,\tau)$ be a finite von Neumann algebra with faithful normal tracial state. For bounded $A_i$ whose \emph{real} span has dimension at most two put $m_i=\tau|A_i|^p$. Let $\xi_i=e_1\cdot U_i$, $\kappa_{p,d}=\E|\xi_i|^p$ and let $g_i$ be independent standard real Gaussians. Define
\begin{align*}
 D_S&=\sigma\left(\frac{\E\tau|\sum_i \xi_i A_i|^p}{\kappa_{p,d}}
                   -\Phi_{p,d}(m)\right),\\
 D_G&=\sigma\left(\frac{\E\tau|\sum_i g_i A_i|^p}{\gamma_{p,1}}
                   -\Psi_p(m)\right).
\end{align*}

\begin{theorem}\label{thm:trace}
Use the exponent ranges at the beginning of this chapter. For general finite tracial algebras the following conclusion is conditional on Chen's Theorem~1.1 \cite{Chen}. The matrix case uses the published theorem in \cite{Hein}.
We have $D_S\gtrsim D_G\ge0$, with the matching upper bound when $d\ge2$ and $p>3-d$, or when $d=1$ and $p>2$ in the stated ranges. The comparison of Theorem~\ref{thm:sharp} and, for signs at $p\ge6$, the upper comparison of Theorem~\ref{th:realsharp} hold with $(D_S,D_G)$ in place of $(\J_\Phi,\J_\Psi)$, including strictness for $p\ne4$ when $D_G>0$.

For self-adjoint operators, either deficit vanishes precisely when the normalized nonzero $B_i=A_i/m_i^{1/p}$ commute pairwise and have identical squares. For general operators apply the same test to their self-adjoint dilations $\left(\begin{smallmatrix}0&B_i\\ B_i^*&0\end{smallmatrix}\right)$.
\end{theorem}
\begin{proof}
For self-adjoint inputs choose a spanning pair $X,Y$, adding zero if needed. Write $A_i=\alpha_i X+\beta_i Y$, $\ell_i(a,b)=\alpha_i a+\beta_i b$. We invoke the planar spectral measure theorem of Hein\"avaara \cite{Hein} for matrices and Chen \cite[Theorem 1.1]{Chen} for the general finite tracial case. The assertion for general finite tracial algebras is conditional on the indicated preprint result. For recent work on the density and support of the planar measure for nearly commuting matrices see \cite{Xu}. We need no approximation of that measure. There is a common positive measure $\mu$ such that for every real list $t_i$ and every $r>0$,
\[
 \tau\Big|\sum_i t_i A_i\Big|^r
   =r(r+1)\int\Big|\sum_i t_i\ell_i\Big|^r\,d\mu .
\]
Indeed $|s|^r$ satisfies the theorem's local integrability condition against $ds/|s|$ and its radial transform multiplies it by $\int_0^1 (1-u)u^{r-1}\,du=1/(r(r+1))$.

Use the scalar construction above on $\ell_i$ with measure $p(p+1)\mu$. By rotational invariance the $p$th moment of the first coordinate of $\sum_i U_i\ell_i$ is $\kappa_{p,d}$ times the moment of its length. Gaussian averaging similarly gives $\gamma_{p,1}(\sum_i\ell_i^2)^{p/2}$. Thus the two deficits are exactly $M\J_\Phi(X')$ and $M\J_\Psi(X')$ for the same normalized random vector $X'$ of scalar power coordinates. This proves the comparisons.

For normalized self-adjoint $B,C$ with linear forms $b,c$, the ray condition is $b^2=c^2$ almost everywhere for every pair. At exponent four the same measure gives
\[
 20\int (b^2-c^2)^2\,d\mu
 =\tau((B^2-C^2)^2)+\tfrac13\tau([B,C]^*[B,C]).
\]
Indeed comparing coefficients of $s^2t^2$ in $\tau(sB+tC)^4$ gives $20\int b^2c^2\,d\mu=(2\tau(B^2C^2)+\tau(BCBC))/3$ by cyclicity. Faithfulness now gives the asserted equivalence. Finally, the dilation is real linear and preserves all absolute moments with the normalized matrix trace since $\tau|A^*|^p=\tau|A|^p$. This proves the general assertion.
\end{proof}

\paragraph{Scope.}
The common measure is used at two exponents for the equality test. A separate isometric embedding at each exponent would not by itself justify the fourth-moment calculation. Neither the argument nor Theorem~\ref{thm:trace} asserts such a common representation on arbitrary operator spans. In the scalar problem, determining the optimal exponent range for the sign comparison and deciding what happens to the Gaussian factor outside \eqref{eq:D} remain separate questions.

\chapter{Random radii, symmetry and majorization}\label{ch:radial}

We consider several ways to enlarge the class of random coefficients or the number of functions. Their hypotheses concern different kinds of independence. In particular, invariance of each marginal cannot replace invariance under separate rotations of the whole list.

\section{Independent directions and dependent lengths}

Let $R=(R_i)$ be any nonnegative random vector with $\E R_i^p<\infty$, and let the directions $U_i$ be independent of it and of each other as in Chapter~1. For $p>0$ put
\[
 \Phi_R(x)=\E\Big|\sum_i R_i x_i^{1/p}U_i\Big|^p,\qquad
 \Psi_R(x)=\E\Big(\sum_i R_i^2 x_i^{2/p}\Big)^{p/2}.
\]
Take a law $X$ of power coordinates independent of all coefficient randomization. If $T_R$ is the diagonal map with entries $R_i^p$, conditioning gives
\[
 \J_{\Phi_R}(X)=\E_R\J_{\Phi_{p,d}}(T_R X),\qquad
 \J_{\Psi_R}(X)=\E_R\J_{\Psi_p}(T_R X).
\]
The expectation on the right inside each outer average is taken for a fixed $R$. Thus every uniform deficit comparison on the entire orthant passes to this setting with its constants unchanged. This includes the sharp global constants since constant radii are allowed. For comparisons restricted to cones one must check that $T_R X$ stays in the relevant cone for almost every fixed choice of radii.

For $d=2$ any list of independent rotation-invariant complex variables admits this representation in law. Indeed multiply each coefficient by a new independent uniform phase. The joint law is unchanged by independence and rotation invariance. Conditioning on the old coefficients gives exactly the representation with their absolute values as radii. The same argument applies to lists with a joint law invariant under every separate rotation, even when their magnitudes are dependent. Individual invariance alone can fail drastically. If the two coefficients are the same random phase and the scalar functions are $1,-1$ on a probability space, the randomized sum is zero while the sum with the norms in place of the functions has modulus two. The lower comparison below power two fails.

\begin{proposition}\label{prop:graph}
Assume a signed Jensen comparison with strictness off rays for the fixed-direction moment $\Phi_{p,d}$ on the entire orthant. For a nonnegative integrable vector $X$, discard zero-mean coordinates and form a graph on the remaining indices. Join $i,j$ when $\Prob(R_iR_j>0)>0$. Then $\J_{\Phi_R}(X)=0$ precisely when the random variables $X_i/\E X_i$ agree almost surely within each connected component.
\end{proposition}
\begin{proof}
The conditional deficits are nonnegative. Equality requires their vanishing for almost every list of radii, which means that $T_R X$ is almost surely on the ray of $T_R\E X$. On the event that both radii are positive this forces $X_i/\E X_i=X_j/\E X_j$. Since the law of $X$ is unchanged by conditioning on the radii, a positive probability of simultaneous survival suffices. There are finitely many pairs. Conversely, outside a null event all indices with positive radii form a clique in the graph and thus belong to a single connected component. Their common normalized coordinate gives the required ray.
\end{proof}

For independent radii every pair of active indices with positive survival probabilities is connected. At the other extreme if exactly one radius is positive at each outcome, $\Phi_R$ is linear and equality requires no relation between profiles. These are two consequences of the same criterion.

\section{Unconditional systems in complex function spaces}

Suppose $u_1,\ldots,u_n\in L^p(\mu;\C)$ are normalized and satisfy
\[
 \Big\|\sum_i\omega_i c_i u_i\Big\|_p=\Big\|\sum_i c_i u_i\Big\|_p
 \qquad (c_i\in\C,\ |\omega_i|=1).
\]
This equality of quasi-norms is also meaningful at $0<p<1$. For independent uniform phases $\zeta_i$ we have
\begin{equation}\label{eq:uncond}
 \Big\|\sum_i c_i u_i\Big\|_p^p
 \ \ge\ \E\Big|\sum_i c_i\zeta_i\Big|^p
 \qquad (0<p<2),
\end{equation}
and the reverse inequality above two. Indeed average the assumed invariance over phases and apply the scalar phase comparison to $c_i u_i$. Phase invariance absorbs the arguments of the coefficients on the right. Equality for a given nonzero $c$ occurs precisely when the magnitudes $|u_i|$ agree almost everywhere over the support of $c$. The independent coordinate phases on the product torus with probability Haar measure give equality for every $c$.

In fact the signed difference in \eqref{eq:uncond} is at least $c_{p,2}$ from Theorem~\ref{thm:main} times
\[
 \sigma\left(\int\Big(\sum_i |c_i|^2 |u_i|^2\Big)^{p/2}\,d\mu
                        -\Big(\sum_i |c_i|^2\Big)^{p/2}\right).
\]
For $p>1$, $p\ne2$, a reverse bound also follows in the plane. The equality criterion uses the same pointwise normalization as the scalar comparison. They apply to every finite subsequence of an unconditional sequence satisfying the displayed invariance.

\section{Four profiles and three-coordinate slices}

There is a useful consequence of Theorem~\ref{thm:four} for arbitrarily many signs. Let $f_i$ be real Hilbert-valued functions of the form
\[
 f_i(t)=s_i(t)c_i v_{j(i)}(t),\quad
  s_i(t)\in\{\pm1\},\ c_i\ge0,\ j(i)\in\{1,2,3,4\}.
\]
Then the sign comparison holds for all $p\ge1$. Indeed the measurable signs can be removed pointwise. Group the coefficients into independent symmetric random sums $Y_j=\sum_{i:j(i)=j}c_i\eps_i$. Conditional on their magnitudes they are products of these magnitudes and fresh independent signs in distribution, also when some magnitude is zero. Apply the four-function comparison of Chapter~\ref{sec:transfer} to $|Y_j|v_j$ and average. For $p=1$, apply the same Gaussian projection proof to convexity of $F_1$, retaining just the inequality. For $p>1$, $p\ne2$ equality means exactly that all nonzero normalized functions agree pointwise up to signs. Every active group has positive probability of survival and the groups are independent, so this follows by conditioning on simultaneous survival. For real scalar inputs this hypothesis permits four distinct magnitude profiles.

The same conditioning yields a curvature result for independent symmetric real variables $Y_i$ with finite $p$th absolute moments. Let
\[
 G_p(x)=\E\Big|\sum_i Y_i x_i^{1/p}\Big|^p .
\]
When any three coordinates vary and the others stay fixed, $G_p$ is jointly convex for $1\le p<2$ and jointly concave for $p>2$. Combine the fixed coordinates into one independent symmetric variable and condition on all four magnitudes. The slice is an average of $F_p$ after diagonal scalings and insertion of a fixed fourth power coordinate. Each of these operations preserves the claimed curvature.

\begin{corollary}[Fixed coefficient mass]\label{cor:maj}
If in addition the $Y_i$ have a common law and $\sum_i a_i^p=1$ with $a_i\ge0$, then for $1\le p<2$,
\[
 \frac1n\E\Big|\sum_i Y_i\Big|^p
 \ \le\ \E\Big|\sum_i a_iY_i\Big|^p\ \le\ \E|Y_1|^p .
\]
Both comparisons reverse for $p>2$. If $p>1$, $p\ne2$, and the common law is nonzero, the extremizers are unique up to permutation.
\end{corollary}
\begin{proof}
On the simplex of powers, averaging any two unequal coordinates toward each other decreases the value for $p<2$, by symmetry of the slice and convexity. The inequality is strict for $p>1$ whenever the averaging is nontrivial and is not a permutation. To see this, condition on both corresponding magnitudes being positive, an event of positive probability. The two endpoints obtained by interchanging unequal coordinates then have nonproportional images under the diagonal scaling. Strictness follows from Theorem~\ref{thm:four}. The comparison with the equal vector follows by iterating averages of a largest and a smallest coordinate. At each step the sum of squared deviations from the mean decreases by half the squared range. The range therefore tends to zero. For the vertex comparison, repeatedly concentrate any two positive coordinates into one by the reverse operation. The argument for $p>2$ reverses both inequalities.
\end{proof}

This pairwise smoothing proves monotonicity under finite sequences of pairwise averages and permutations, the usual generating operations for majorization. It is important that the mass here is $\sum a_i^p$. Replacing that constraint by $\sum a_i^2=1$ changes the slice. It is also important that comparing points on a fixed-sum two-coordinate line is weaker than controlling the whole Hessian.

\section{Why a planar test suffices for signs}

Fix $n$ and $1<p<\infty$, $p\ne2$. The full sign comparison for real functions at this length is equivalent to
\[
 \sigma\left(\E\Big|\sum_i\eps_i v_i\Big|^p-
              \E\Big|\sum_i\eps_i |v_i|\Big|^p\right)\ge0
 \qquad(v_i\in\R^2).
\]
The forward implication is Gaussian projection as in Corollary~\ref{cor:hilbert}. For the converse choose regular positive amplitudes and set $v_i=(a_i,\sqrt{\delta}\,a_i z_i)$ for $\delta\ge0$. The two moments coincide at zero. The right derivative there of the first minus the second is
\[
 \frac p2 \E[|S|^{p-2}(B^2-SC)]
   =\frac{p^2}{2(p-1)}\partial_h^2 F_p(x),
\]
where $x_i=a_i^p$ and $h_i=x_i z_i$. Indeed the squared length of the sum is $S^2+\delta B^2$ and the perturbed scalar amplitudes have derivatives $a_i z_i^2/2$. The planar inequality forces the Hessian sign at every regular point. Along segments starting at a regular positive point only isolated signed zeros occur, so the monotonicity argument of Proposition~\ref{prop:kernel} applies. Such starting points are dense since each cancellation is a proper hyperplane in the amplitudes. Approximation gives global convexity of $\sigma F_p$, and the scalar function comparison follows by Jensen. Thus infinitesimal planar perturbations at collinear configurations already test the full assertion.

At $p=1$ the real scalar comparison instead follows directly from the integral triangle inequality for each sign row applied to the nonnegative functions $|f_i|$. Equality holds precisely when for every row $\eps$ the function $\sum_i\eps_i|f_i(t)|$ has constant weak sign almost everywhere, with the choice of sign allowed to depend on the row. This follows from the equality case of $|\int h|\le\int |h|$ for real $h$. At $0<p<1$ a global sign reversal of the kind proved for phases is impossible. At two distinct positive amplitudes the two-sign formula in Theorem~\ref{thm:fixed} is smooth. In \eqref{eq:lapdirect}, still valid by direct differentiation at such points, $p-1<0$ and the edge average of $s^{p-2}$ is strictly negative. The Hessian is therefore negative in nonradial directions. Yet at equal amplitudes the term $|x_1^{1/p}-x_2^{1/p}|^p/2$ produces a positive centered difference of order $|\tau|^p$ dominating the smooth part. Neither global sign is possible.

\chapter{Even moments of operator sums}\label{ch:trace}

This chapter drops the real two-plane restriction of Theorem~\ref{thm:trace} at even exponents. It also distinguishes two forms of randomization. A real random coefficient tests commutation of the normalized self-adjoint operators. A complex phase tests relative polar factors, and the first nonzero obstruction of that kind occurs at order six. We then estimate the full even-moment loss in terms of the sixth-order obstruction.

Let $(\mathcal M,\tau)$ be a finite von Neumann algebra with faithful normal tracial state. A matrix reader can take $\tau(X)=\Tr(X)/N$ on complex $N$ by $N$ matrices. Use $\|X\|_p^p=\tau|X|^p$, with $|X|=(X^*X)^{1/2}$. All operators here are bounded. The arguments use the spectral theorem, polar decomposition and the trace identity $\tau(ST)=\tau(TS)$.

\section{Two trace estimates}

For clarity we supply the trace estimates in exactly the form needed. For $r$ bounded operators we have
\begin{equation}\label{eq:holdertr}
 |\tau(X_1\cdots X_r)|\le\prod_{j=1}^r\|X_j\|_r .
\end{equation}
Indeed, first write $X_j=U_j P_j$ with contractions $U_j$ and positive invertible $P_j$ normalized by $\tau(P_j^r)=1$. For complex numbers $z_j$ with $\Re z_j\ge0$ and $\sum_j\Re z_j=r$, consider
\[
 \tau(U_1P_1^{z_1}\cdots U_rP_r^{z_r}).
\]
It has absolute value at most one if only one real part is positive. The imaginary powers are unitary and we may cycle the one factor $P_j^r$ to the front. The functional $\tau(P_j^r\,\cdot)$ is positive of norm one, so the assertion follows. Induct on the number of positive real parts. Pick two and vary their arguments by $w$ and $-w$, leaving the others fixed. In the strip where both real parts stay nonnegative the trace is bounded and analytic, with bound one on both boundary lines by induction. The strip bound follows by applying the maximum modulus principle on rectangles after multiplying by $\exp(\delta w^2)$ and then letting $\delta\downarrow0$. At $z_j=1$ for all $j$ this proves the estimate. Undo normalization and apply the result to polar factors with $P_j=|X_j|+\epsilon I$. Norm continuity as $\epsilon\downarrow0$ proves \eqref{eq:holdertr}.

Second, if $P,Q$ are positive, $m\ge2$ is an integer, and
\[
 \tau(P^m)=\tau(Q^m)=\tau(P^{m-1}Q)=1 ,
\]
then $P=Q$. On the Hilbert space completion of $\mathcal M$ for the trace inner product, left multiplication by $P$ and right multiplication by $Q$ are commuting bounded positive operators. Take their joint spectral measure at the vector $1$. Its moments are $\tau(P^jQ^k)$ in bidegree $(j,k)$. The nonnegative function
\[
 (m-1)x^m/m+y^m/m-x^{m-1}y
\]
has zero integral, and vanishes only at $x=y$ by scalar Young's inequality. Thus the integral of $(x-y)^2$ is zero. This is $\tau((P-Q)^2)$, which forces equality by faithfulness.

\section{Symmetric real random coefficients}

\begin{theorem}\label{thm:realtrace}
Let $p=2m\ge4$ be even. For independent symmetric real variables $\xi_i$ with positive finite $p$th absolute moments,
\[
 \E\tau\Big|\sum_i\xi_i A_i\Big|^p
  \le \E\Big|\sum_i \xi_i\|A_i\|_p\Big|^p .
\]
For self-adjoint $A_i$ equality holds precisely when the nonzero normalized $B_i=A_i/\|A_i\|_p$ commute pairwise and have a common square. For general operators use the dilations of Theorem~\ref{thm:trace}.
\end{theorem}
\begin{proof}
For self-adjoint operators expand the $2m$th power in words. A term survives averaging precisely when every index occurs an even number of times. Its coefficient expectation is then strictly positive. Take the real part of each trace and apply \eqref{eq:holdertr}. The scalar expansion is exactly the sum of the termwise bounds. Thus after zero terms are discarded equality forces each retained normalized word to have real trace one.

For any two normalized operators $B,C$ use the retained word $B^{2m-2}C^2$. The trace test above gives $B^2=C^2=P$. This $P$ commutes with both operators. The word $B^{2m-4}BCBC$ yields $\Re\tau(P^{m-2}BCBC)=1$. Direct expansion gives
\[
 \tau(P^{m-2}[B,C]^*[B,C])
    =2\tau(P^m)-2\Re\tau(P^{m-2}BCBC)=0,
\]
where $[B,C]=BC-CB$. Thus $P^{(m-2)/2}[B,C]=0$. If $m>2$, both $B,C$ annihilate the kernel of $P$ and are supported on its support projection. On that support the positive power of $P$ has trivial kernel. Hence the commutator vanishes, just as for $m=2$. Conversely pairwise commutation and a common square turn each surviving word into $P^m$. Real-linearity of the dilation proves the last assertion.
\end{proof}

For $m=2$ write $w_i=\|A_i\|_4^2\E\xi_i^2$. In the self-adjoint case the difference between the scalar and operator sides is exactly
\[
 \sum_{i<j}w_i w_j
  \left[3\tau((B_i^2-B_j^2)^2)+\tau([B_i,B_j]^*[B_i,B_j])\right].
\]
Indeed the mixed words for a pair have total trace $4\tau(B_i^2B_j^2)+2\tau(B_iB_jB_iB_j)$ against the scalar value six. The other terms cancel. The two defects detected by the planar measure therefore reappear without any bound on the span.

\section{Complex phases and balanced words}

Let $\zeta_i$ be independent uniform complex phases. For $m\ge2$ set $c_i=\|A_i\|_{2m}$ and $B_i=A_i/c_i$ after deletion of zero entries. Define
\[
 D_{2m}=\E\Big|\sum_i c_i\zeta_i\Big|^{2m}
          -\E\tau\Big|\sum_i\zeta_i A_i\Big|^{2m}.
\]
The quantities $c_i$ and $B_i$ may depend on the exponent. In formulas with an exponent zero we use $A^0=1$ even for an empty family of total mass $A=0$.

\begin{theorem}\label{thm:phase}
One has $D_{2m}\ge0$. At $m=2$ equality is equivalent to the existence of common initial and final products
\begin{equation}\label{eq:common}
 B_i^*B_i=P,\qquad B_iB_i^*=Q .
\end{equation}
For $m\ge3$, in addition to \eqref{eq:common}, the relative polar factors $U_r^*U_i$ must commute pairwise, where $B_i=U_i P^{1/2}$ and $r$ is any one reference index. These conditions are sufficient as well. An empty family gives equality.
\end{theorem}
\begin{proof}
For $Z=\sum_i\zeta_i A_i$ expand $\tau((Z^*Z)^m)$. A word is retained exactly when the multisets in starred and unstarred positions coincide. Call these words balanced. Each phase expectation is then one. The bound follows from \eqref{eq:holdertr}. Equality requires real trace one in every balanced normalized word. In particular $(B_i^*B_i)^{m-1} B_j^*B_j$ gives common initial products. Expanding $\tau((ZZ^*)^m)$, which has the same trace, gives common final products.

Let $e,f$ be the support projections of $P,Q$. All polar factors have initial projection $e$ and final projection $f$. Fix $r$ and let $V_i=U_r^*U_i$ in the corner $e\mathcal M e$ with identity $e$. These are unitary there, and $V_r=e$. The relation $U_i P U_i^*=Q$ gives $V_i P V_i^*=P$, so each $V_i$ commutes with $P$. Write $B_i=U_r V_i P^{1/2}$. Each normalized word now has trace $\rho(W)$ where $W$ is the corresponding word in $V_i^*,V_j$ and
\[
 \rho(T)=\tau(P^m T).
\]
This is a tracial state on the algebra generated by the $V_i$, faithful since $P$ has support $e$. For a unitary word $W$,
\begin{equation}\label{eq:distance}
 1-\Re\rho(W)=\tfrac12\rho((W-e)^*(W-e)).
\end{equation}
At $m=2$ each balanced word reduces by cancellation to $e$. At $m\ge3$ take the word
\[
 V_i^* V_j V_r^* V_i V_j^* V_r
\]
and append $m-3$ copies of $V_r^* V_r$. It is balanced, so equality forces $V_i^*V_j V_i V_j^*=e$. This means $V_i,V_j$ commute. Conversely, for commuting relative factors, balance reduces every word to $e$.
\end{proof}

If $m=2$, with $P_i=B_i^*B_i$ and $Q_i=B_i B_i^*$ we have the exact formula
\[
 D_4=\sum_{i<j}c_i^2 c_j^2
   \big[\tau((P_i-P_j)^2)+\tau((Q_i-Q_j)^2)\big].
\]
The four mixed balanced words have total trace $2\tau(P_iP_j)+2\tau(Q_iQ_j)$ while the scalar contribution is four. In contrast with real coefficients, no commutator appears.

\section{A quantitative obstruction from triples}

Assume \eqref{eq:common} at the exponent $2m$, $m\ge3$. Write $\|T\|_\rho^2=\rho(T^*T)$ and for distinct indices put
\[
 K_{ijk}=\|[U_i^*U_j,U_i^*U_k]\|_\rho^2 .
\]
The state is the same for any reference, since $P$ is fixed. Define the weighted triple sum and the total squared mass by
\[
 T_3=\sum_{i<j<k} c_i^2c_j^2c_k^2 K_{ijk},
 \qquad A=\sum_i c_i^2 .
\]
\begin{theorem}\label{thm:triples}
At $m=3$ one has $D_6=3T_3$. For every $m\ge3$,
\[
 3 A^{m-3}T_3\le D_{2m}
 \le C_m A^{m-3} T_3 ,
\]
where one can take $C_m=\tfrac12\binom{2m}{2}^2 m!\,m(m-1)(m-2)$. These estimates use the normalization and state for the exponent under consideration.
\end{theorem}
\begin{proof}
For a fixed triple use the relative unitaries at any reference. Among the $36$ balanced words with these three labels each appearing once in each parity, any adjacent matching labels cancel cyclically and leave a balanced word of length four. Otherwise, once the order of the three starred labels is chosen, each unstarred slot must use the one label absent from its two neighbors. There are exactly six such words. Up to cyclic rotation and reversal with adjunction, they have the form
\[
 V_i^* V_j V_k^* V_i V_j^* V_k .
\]
These transformations preserve the real trace. Taking reference $i$ gives $V_j V_k^* V_j^* V_k$. Its squared distance from the identity equals $\|[V_j,V_k]\|_\rho^2$ by left and right multiplication by unitaries. This also proves that $K_{ijk}$ is symmetric in its three indices. By \eqref{eq:distance} the total loss on these six words is $3K_{ijk}$. A word on at most two labels gives zero loss by using one of them as reference. This proves the exact formula.

For larger $m$ append any ordered list of $m-3$ matching pairs $V_l^*V_l$ to each of the six exceptional words. These are distinct balanced words and their trace is unchanged. Summing the weights of the appended pairs gives $A^{m-3}$, proving the lower bound.

For the upper bound, take any balanced word and choose a reference label from its support $I$. Reorder its factors to cancel opposite powers by at most $\binom{2m}{2}$ adjacent interchanges. For two switched factors the norm of the change is the norm of their commutator, since all exterior factors are unitary. Inverting one or both factors leaves this norm unchanged by multiplication by unitaries. A switch therefore costs at most
\[
 \left(\sum_{i<j<k\text{ in }I}K_{ijk}\right)^{1/2},
\]
since the reference is in $I$ and switches involving the reference itself cost zero. Use the triangle inequality and \eqref{eq:distance}. For a fixed triple, the total weight of balanced words containing it is at most
\[
 m!\sum_{|l|=m}\binom ml l_i l_j l_k\prod_s c_s^{2l_s}
 =m!\,m(m-1)(m-2)c_i^2 c_j^2 c_k^2 A^{m-3}.
\]
Indeed the original weight uses the square of the multinomial coefficient, one copy of which is at most $m!$. The displayed identity counts three marked positions. Summing the upper bounds proves the claim.
\end{proof}

\chapter{Clifford systems and frame geometry}\label{ch:cliff}

We now identify the triple obstruction geometrically. A Clifford system is a real-linear map $v\mapsto\Gamma(v)$ from $\R^d$ into self-adjoint complex $N$ by $N$ matrices satisfying
\begin{equation}\label{eq:Cl}
 \Gamma(v)\Gamma(w)+\Gamma(w)\Gamma(v)
   =2\langle v,w\rangle I .
\end{equation}
We use normalized matrix trace. In particular $\Gamma(v)^2=|v|^2 I$, so every positive Schatten moment reads off the same Euclidean length. Examples exist in every dimension. Starting with the matrix $[1]$, replace each generator $A$ by $\left(\begin{smallmatrix}0&A\\ A&0\end{smallmatrix}\right)$ and append $\left(\begin{smallmatrix}I&0\\0&-I\end{smallmatrix}\right)$. The old anticommutators are preserved blockwise and the appended generator anticommutes with all the others. Iteration and real linear extension give \eqref{eq:Cl}.

For independent uniform complex phases $\zeta_i$ and real vectors $v_i$, let
\[
 \mathcal D_p(v)=\E\Big|\sum_i\zeta_i |v_i|\Big|^p-
                    \E\tau\Big|\sum_i\zeta_i\Gamma(v_i)\Big|^p .
\]
Write $G=(\langle v_i,v_j\rangle)_{ij}$ and
\[
 V_3(v)=\sum_{\substack{J\subseteq\{1,\ldots,n\}\\ |J|=3}}\det G_{J,J}.
\]
The principal minors here are the squared three-dimensional volumes of parallelepipeds. They are nonnegative by Gram--Schmidt, including zero for a dependent triple.

\section{From commutators to volumes}

\begin{theorem}\label{thm:Cl}
For every family $\mathcal D_4=0$, $\mathcal D_6=12V_3$. More generally, for $m\ge3$,
\[
 12 A^{m-3}V_3\le\mathcal D_{2m}
 \le4C_m A^{m-3}V_3,\qquad A=\sum_i |v_i|^2 ,
\]
with $C_m$ as in Theorem~\ref{thm:triples}. In this range the gap vanishes exactly when the real span has dimension at most two.
\end{theorem}
\begin{proof}
Omit zero vectors and let $u_i=v_i/|v_i|$. The normalized factors $U_i=\Gamma(u_i)$ are self-adjoint unitaries, so \eqref{eq:common} holds with $P=Q=I$ and $\rho=\tau$. In particular the fourth moment gives equality. To compute $K_{ijk}$ take $u=u_i$ and write $u_j=\alpha u+x$, $u_k=\beta u+y$ with $x,y\perp u$. After scalar terms disappear from the commutator, anticommutation yields
\[
 [U_i^*U_j,U_i^*U_k]
  =[\Gamma(u)\Gamma(x),\Gamma(u)\Gamma(y)]
  =-[\Gamma(x),\Gamma(y)].
\]
Removing from $y$ its component parallel to $x$ leaves the commutator unchanged. For perpendicular vectors it equals twice their Clifford product. Hence its squared norm in normalized trace is
\[
 4(|x|^2|y|^2-\langle x,y\rangle^2)
 =4\det(\langle u_s,u_t\rangle)_{s,t\in\{i,j,k\}} .
\]
The formula holds also for $x=0$. Multiplying by $|v_i|^2|v_j|^2|v_k|^2$ recovers the unnormalized Gram minor with factor four. The result follows from Theorem~\ref{thm:triples}. All minors vanish if and only if no triple is independent.
\end{proof}

The argument via balanced words identifies the same geometric quantity as a measure of failure of the higher even-moment equalities.

\section{A separate all-power calculation in a plane}

Extend $\Gamma$ complex linearly and write
\[
 z=\sum_i\zeta_i v_i=x+iy,\quad
 a=|x|^2+|y|^2,\quad b=z\cdot z ,
\]
with the dot product in $b$ complex bilinear. Then
\[
 \Gamma(z)^*\Gamma(z)=aI+H,\qquad
 H=i[\Gamma(x),\Gamma(y)] .
\]
The Hermitian matrix $H$ has trace zero. By the same perpendicular decomposition as above,
\[
 H^2=4(|x|^2|y|^2-\langle x,y\rangle^2)I
     =(a^2-|b|^2)I .
\]
Its two eigenvalues, if distinct, have equal multiplicities by the trace. Thus for every $p>0$, with $h=\sqrt{a^2-|b|^2}$,
\[
 \tau|\Gamma(z)|^p=\tfrac12\big[(a+h)^{p/2}+(a-h)^{p/2}\big] .
\]
At power six this is $4a^3-3a|b|^2$. If all vectors lie in a plane, use two real orthonormal coordinates in that plane, padding by zero for a line. The two numbers $a\pm h$ are the squared moduli $|z_1\pm i z_2|^2$ in some order. The coefficient of $\zeta_j$ in either complex scalar sum has modulus $|v_j|$. Circle invariance now gives
\[
 \mathcal D_p(v)=0\qquad\text{for every }p>0
\]
on every planar family. This equality differs from the Hilbert-valued phase equality of Corollary~\ref{cor:hilbert}. Here the complex extension of the Clifford map is measured by a Schatten moment, and its singular values can be different.

For a numerical example take three orthogonal real unit vectors. The scalar sixth moment for three phases is $3+6\cdot9+36=93$ by the squared multinomial coefficients. The triple volume is one, so the operator sixth moment is $81$. In contrast any three planar unit vectors give operator sixth moment $93$.

\section{Optimization among unit vectors}

Let $r=\min(d,n)\ge3$. For $n$ unit vectors in $\R^d$,
\begin{equation}\label{eq:frame}
 \mathcal D_6(v)\le12\binom r3(n/r)^3 .
\end{equation}
Equality is attained exactly by unit-norm tight frames on spaces of dimension $r$. Here tight means that the operator $\sum_i v_i v_i^{\mathsf T}$ on the span is a scalar multiple of its identity.

To prove this let $\lambda_1,\ldots,\lambda_r$ be the nonzero Gram eigenvalues padded by zeros. Their sum is $n$. By expanding $\det(I+tG)$ first in columns and then in eigenvalues, $V_3$ is the third elementary symmetric polynomial of the $\lambda_i$. It attains a maximum on the closed simplex, and the maximum is positive by the equal vector. At a maximizing vector at least three coordinates are positive. Holding the sum of any two coordinates fixed, the terms depending on their product are that product times the sum of all the other coordinates. This last sum is positive. Averaging any two unequal coordinates strictly improves the objective. Thus all entries must equal $n/r$. This gives \eqref{eq:frame}. The nonzero spectra of the Gram and frame operators agree by singular value decomposition, proving the equality statement.

For existence take $r$ orthonormal rows from the real Fourier system on $n$ points. For $r=n$ use the identity matrix. For $r<n$ use $\lfloor r/2\rfloor$ pairs
\[
 \sqrt{2/n}\cos(2\pi jk/n),\qquad
 \sqrt{2/n}\sin(2\pi jk/n),\qquad k=0,\ldots,n-1 ,
\]
at frequencies $1\le j\le\lfloor r/2\rfloor$, with the constant row $1/\sqrt n$ when $r$ is odd. Orthonormality follows by summing the finite geometric series of the complex exponentials. Each pair contributes $2/n$ to every squared column length. Scaling by $\sqrt{n/r}$ yields unit columns with frame operator $(n/r)I$.

There is also an exact formula for the distance to the maximum in terms of the eigenvalue deviations $u_i=\lambda_i-n/r$. If $\mu=n/r$, expansion and $\sum_i u_i=0$ give
\begin{equation}\label{eq:framedistance}
 \binom r3\mu^3-V_3
 =\frac{r-2}{2}\mu\sum_i u_i^2-\frac13\sum_i u_i^3 .
\end{equation}
Indeed $\sum_{i<j}u_i u_j=-\tfrac12\sum_i u_i^2$ and $\sum_{i<j<k}u_i u_j u_k=\tfrac13\sum_i u_i^3$ by expanding the cube of the sum. If $|u_i|\le\theta\mu$ throughout, the right side in \eqref{eq:framedistance} differs from its quadratic term by at most $(\theta/3)\mu\sum_i u_i^2$. Thus near a tight frame the deficit from optimality measures the squared Hilbert--Schmidt deviation of the frame operator from a scalar on the span, provided the rank is $r$.

\section{Variable observables}

Let $f_i:\Omega\to\R^d$ be measurable and $\int |f_i|^{2m}<\infty$. Put $x_i(t)=|f_i(t)|^{2m}$ and $M_i=\int x_i$. The total deficit for the matrix functions $\Gamma(f_i)$ splits exactly as
\begin{align*}
 &\Phi_{2m,2}(M)-\E\int\tau\Big|\sum_i\zeta_i\Gamma(f_i(t))\Big|^{2m}\,d\mu(t)\\
 &\quad=\Phi_{2m,2}(M)-\int\Phi_{2m,2}(x(t))\,d\mu(t)
        +\int\mathcal D_{2m}(f(t))\,d\mu(t).
\end{align*}
The first difference on the right is nonnegative by the scalar comparison. The local loss is nonnegative by Theorem~\ref{thm:Cl}. The quantities are integrable, for example by the bound $(\sum_i |f_i|)^{2m}\le n^{2m-1}\sum_i|f_i|^{2m}$. For $m\ge3$ equality holds exactly when the profiles $x_i/M_i$ agree almost everywhere for all $M_i>0$ and the pointwise span has real dimension at most two almost everywhere. Moreover \eqref{eq:explicitgap} and Theorem~\ref{thm:Cl} estimate the two terms separately. The two sources of loss can occur independently. Constant orthogonal unit vectors in three dimensions on a probability space lose only the local volume term. Functions on a fixed line with disjoint nonempty supports lose only the profile term.

\section{Distance to the planar equality locus}\label{sec:plane}
The volume identity has an inverse consequence for arbitrary lengths of the vectors. Let $A=\sum_i|v_i|^2>0$, and let $\lambda_1\ge\lambda_2\ge\cdots\ge0$ be the eigenvalues of the frame operator, padded by zeros. Put
\[
 \delta_2=\frac1A\min_{\dim E\le2}\sum_i\operatorname{dist}(v_i,E)^2,
 \qquad \delta_1=1-\lambda_1/A .
\]
The minimum is attained on the span of the first two eigenvectors: a rank-two orthogonal projection has diagonal entries in $[0,1]$ summing to two in an eigenbasis, so its captured trace is at most $\lambda_1+\lambda_2$. In dimension one take the whole space. Thus $\delta_2=1-(\lambda_1+\lambda_2)/A$.

\begin{proposition}\label{pr:plane}
For arbitrary real vectors and $m\ge3$,
\[
 \frac{\delta_1\delta_2}{6}\le \frac{V_3}{A^3}
       \le \delta_1\delta_2,
 \qquad
 2\delta_1\delta_2\le \frac{\mathcal D_{2m}}{A^m}
       \le 4 C_m\delta_1\delta_2 .
\]
In particular some single plane of dimension at most two has relative squared approximation error at most $(\mathcal D_{2m}/(2A^m))^{1/2}$.
\end{proposition}
\begin{proof}
Sample three eigenvalue indices independently with probabilities $p_j=\lambda_j/A$. The probability of three distinct indices equals $6V_3/A^3$. The chance of missing the first draw on the second is at least $1-p_1$. Conditional on two distinct draws the chance of missing both is at least $1-p_1-p_2$. This proves the lower bound. For the other direction sum the products $p_i p_j p_k$ for $i<j<k$. The inner sum over $k>j$ is at most $\delta_2$. Also
\[
 \sum_{i<j}p_ip_j=\tfrac12(1-\sum p_i^2)\le\delta_1 .
\]
Together these estimates give the upper bound. Apply Theorem~\ref{thm:Cl} and use $\delta_1\ge\delta_2$ for the final assertion.
\end{proof}

The square root cannot be improved uniformly. Take three orthogonal vectors with squared lengths $1-2t,t,t$ for $0<t<1/3$. Then $\delta_2=t$ while $V_3=(1-2t)t^2$. If instead $\delta_1$ is bounded below, the relative squared residual and the normalized moment loss are comparable linearly. The distinction comes from proximity to the rank-one part of the equality locus.

For the variable observables above, the minimizing plane can be chosen measurably. Indeed, each ordered eigenvalue is continuous as a function of the matrix. The projection onto a distinct eigenvalue is a polynomial in the operator with coefficients obtained by interpolation on the distinct eigenvalues, a measurable construction on each multiplicity stratum. Project the standard basis successively and use Gram--Schmidt, taking the first nonzero residual each time. This selects a measurable orthonormal basis in each eigenspace. With $A(t)=\sum_i|f_i(t)|^2$ and $\delta_2=0$ on $\{A=0\}$ the integral of $A(t)^m\delta_2(t)^2$ is bounded by half the total deficit in the preceding section. This assertion permits different planes at different points. A fixed common plane cannot be deduced, as two disjoint regions can carry different exact planar extremizers with identical length profiles.

\section{Global stability at the tight-frame maximum}

For $n$ unit vectors return to $r=\min(d,n)\ge3$, $\mu=n/r$. Write $F$ for the matrix of columns $v_i$, viewed in an $r$-dimensional space containing their span. Put
\[
 E_F=\|FF^{\mathsf T}-\mu I_r\|_{\rm HS}^2,\qquad
 D_{\max}=12\binom r3\mu^3-\mathcal D_6(v).
\]
The quantity $E_F$ is the excess of the frame potential $\sum_{ij}|\langle v_i,v_j\rangle|^2$ over $n^2/r$. Its minimizers were studied by Benedetto and Fickus \cite{BF}, see also \cite{MNSV}. The following inequality compares it globally with the sixth-moment loss from the maximum.

\begin{theorem}\label{th:globalframe}
One has
\[
 2(r-2)\mu E_F\le D_{\max}\le (6r-8)\mu E_F.
\]
The coefficient on the left is sharp, already on a collinear family.
\end{theorem}
\begin{proof}
The upper bound follows from \eqref{eq:framedistance}, since every $u_i\ge-\mu$ gives $u_i^3\ge-\mu u_i^2$. For the other direction write $e_j$ for the elementary symmetric polynomial of the $r$ padded eigenvalues. The Maclaurin inequalities \cite{HLP} give
\[
 \frac{e_3}{\binom r3\mu^3}
 \le \left(\frac{e_2}{\binom r2\mu^2}\right)^{3/2}
 \le\frac{e_2}{\binom r2\mu^2}.
\]
As $2e_2=n^2-\sum_i\lambda_i^2$, we have $\binom r2\mu^2-e_2=E_F/2$. Substitution proves the claim. For a collinear family both elementary symmetric polynomials vanish, giving equality.
\end{proof}

\begin{corollary}\label{cor:frameapprox}
Suppose $\eta=\sqrt{D_{\max}/(2(r-2)\mu^3)}<1$. There is a real unit-norm tight frame $W$ of the same size in the chosen $r$-space with
\[
 \|F-W\|_{\rm HS}^2\lesssim n r\eta .
\]
For $n>r$, conditional on the complex Paulsen bound in \cite{MNS}, one can achieve $\|F-W\|_{\rm HS}^2\le3n\eta$ if complex approximating frames are permitted.
\end{corollary}
\begin{proof}
The matrix $Y=F/\sqrt\mu$ has every column of squared length $r/n$ and
$\|YY^{\mathsf T}-I\|_{\rm op}\le\sqrt{E_F}/\mu\le\eta$.
Apply Hamilton and Moitra's real Paulsen theorem \cite[Theorem 1]{HM} to obtain an equal-norm Parseval frame within squared Frobenius distance $O(\eta r^2)$. Multiply both frame matrices by $\sqrt\mu$. In the complex case the input is still real, regarded in $\C^r$, and the bound in \cite{MNS} for squared distance is $3\eta r$ before rescaling. At $\eta=0$ take the frame itself.
\end{proof}

The complex estimate uses the December 2026 preprint as a separate input. The resulting frame need not be real and is not being substituted into the real Clifford identity. The global comparison of Theorem~\ref{th:globalframe} and the planar approximation of Proposition~\ref{pr:plane} are independent of either Paulsen bound.

\chapter{Mixed derivatives and the exact two-step range}\label{ch:marked}

In this and the following chapters we compute more of the information contained in a directional second derivative. Throughout, $x$ is positive, $p\ne0,2$, and $h$ is nonradial. Write
\[
 \mathcal R=\frac{\partial_h^2\Phi_{p,d}(x)}
                  {\partial_h^2\Psi_p(x)},\qquad
 \pi_i=\frac{a_i^2}A,\quad
 \lambda_{ij}=\frac{\omega_{ij}^2}{Q}\quad (i<j).
\]
Thus $\lambda$ is a probability on unordered pairs. We will use
\begin{equation}\label{eq:threeweights}
 \begin{gathered} M=\max_i\pi_i,\quad H=\sum_i\pi_i^2,\quad
 T_b=\sum_i\pi_i\frac{(b_\perp)_i^2}{|b_\perp|^2},\\
 L=\sum_{i<j}\lambda_{ij}(\pi_i+\pi_j)=H+T_b .\end{gathered}
\end{equation}
In particular $M^2\le H\le M$, $L=\Lambda/(AQ)\le1$ and $T_b\le M$. Scaling all amplitudes to give $A=1$ does not change the ratio if the direction is rescaled with the base point. In Chapters~18--20 we use $q=p-4$.

\section{Marking two steps}

Let $V_i$ be uniform on the solid unit ball of $\R^d$. All steps appearing together are independent. For $i<j$ define
\[
 W_{ij}=\sum_{k\ne i,j}\sqrt{\pi_k}U_k+
                    \sqrt{\pi_i}V_i+\sqrt{\pi_j}V_j.
\]
At $d=1$ these are just the mixed sums of Chapter~\ref{sec:sign} after normalization. For $d\ge2$ the solid balls play the same role as the two intervals in a scalar mixed difference. The ball law also equals the projection of a uniform sphere direction in $\R^{d+2}$ onto the first $d$ coordinates, as follows from the beta density for the squared projection length.

\begin{theorem}[Two solid balls]\label{th:balls}
For $d\ge1$ and $p>\max(2,4-d)$,
\begin{equation}\label{eq:balls}
 \mathcal R=\frac{(p+d-2)(p+d-4)}{d^2}
                 \sum_{i<j}\lambda_{ij}\E|W_{ij}|^q .
\end{equation}
When $q=0$ the integrand means one. More generally, if all the $W_{ij}$ have sufficiently smooth compactly supported densities $f_{ij}$ locally in the amplitudes, with their derivatives through order four continuous jointly with the amplitudes, then for $p>0$, $p\ne2$,
\begin{equation}\label{eq:weakballs}
 \mathcal R=\frac{\sum_{i<j}\lambda_{ij}
        \int_{\R^d}|w|^p\Delta^2 f_{ij}(w)\,dw}
        {p(p-2)d^2}.
\end{equation}
In this latter assertion assume also a continuous density of the unmarked sum locally in the amplitudes. Both density requirements hold for all sufficiently diffuse lists when $d\ge2$.
\end{theorem}
\begin{proof}
For smooth $u$ the divergence theorem on the solid ball gives
\[
 \frac{d}{da}\E u(y+aU)=\frac{a}{d}\E\Delta u(y+aV).
\]
Indeed the integral of the outward normal derivative is the flux of $\nabla u$ and the volume-to-area ratio is $a/d$. For $d=1$ this is the fundamental theorem of calculus. Differentiating in two distinct amplitudes gives
\begin{equation}\label{eq:flux}
 \partial_{a_i}\partial_{a_j}\E u(S)
 =\frac{a_i a_j}{d^2}\E\Delta^2 u(\sqrt A\,W_{ij}).
\end{equation}
This use of ball averages is related to the spherical mean argument of Chapter~\ref{sec:gauss} and the bisubharmonic comparisons in \cite{BC}.

For $u(w)=|w|^p$, on the punctured space,
\[
 \Delta^2 u=p(p+d-2)(p-2)(p+d-4)|w|^{p-4}.
\]
For $p>4-d$ integration by parts on punctured balls has vanishing inner boundary terms, each $O(\rho^{p+d-4})$ or smaller at radius $\rho$. Thus the expression holds distributionally. One marked ball already gives a locally uniform density bound at fixed positive amplitudes. Mollify $u$, use local $L^1$ convergence of its bilaplacian, and pass to the limit in \eqref{eq:flux}. The variables have bounded support locally. For $p>2$ the ordinary second derivatives on the left converge by local $C^2$ convergence.

For the formula with densities, move all four derivatives to the density instead. To justify the full Hessian even at $p<2$, apply the same procedure with one ball for the first derivative. The required two density derivatives for the singly marked sum hold in the diffuse setting below. Alternatively, on any compact box of positive amplitudes the mixed derivatives converge uniformly by the assumed density regularity. In the sense of distributions, Euler's identity for the limiting homogeneous function gives the pure second derivatives from the mixed ones in power coordinates. Indeed $\sum_j x_j\partial_{ij}\Phi=0$. These continuous second derivatives in distributions are classical, by local mollification and integration along coordinate lines. This argument needs only uniform convergence of the function and the mixed derivatives, and therefore proves the formula with densities.

For clarity, if $F$ is homogeneous of degree one with Hessian $K$, then $Kx=0$ implies
\[
 h^{\mathsf T}Kh=-\sum_{i<j}K_{ij}x_i x_j
                 (h_i/x_i-h_j/x_j)^2 .
\]
In \eqref{eq:flux} change variables using $da_i/dx_i=a_i^{1-p}/p$. For the reference function,
\[
 \partial_{ij}\Psi_p=\frac{p-2}{p} A^{(p-4)/2}a_i^{2-p}a_j^{2-p}
 \qquad(i\ne j).
\]
The reference summands in the preceding Hessian identity are thus a common factor times $\omega_{ij}^2$. Taking their normalized weighted average of the mixed-derivative ratios gives \eqref{eq:balls} and \eqref{eq:weakballs}. The scale factor in the latter follows from $w\mapsto\sqrt A\,w$.
\end{proof}

The two representations have distinct advantages. The individual mixed derivatives in \eqref{eq:balls} have a common sign. Formula \eqref{eq:weakballs} remains useful when a formal negative moment of order $q$ would diverge. At $p=4-d$ a boundary contribution may replace the pointwise bilaplacian. Substituting zero for the factor $p+d-4$ in \eqref{eq:balls} at that endpoint would be erroneous.

\section{Optimal constants with two steps}

For $d\ge2$ the angular change of measure is particularly simple when $n=2$. Define
\[
 \begin{gathered}\beta=(p-4)/2,\qquad B_{p,d}=\frac{p+d-2}{d},\\
 K_{p,d}=2^\beta
 \frac{\Gamma(d+1)\Gamma((d+1)/2+\beta)}
 {\Gamma((d+1)/2)\Gamma(d+1+\beta)} .\end{gathered}
\]
\begin{theorem}\label{th:twobest}
Suppose $d\ge2$, $p>3-d$ and $p\ne0,2$. For laws on two coordinates with positive reference deficit the optimal lower and upper factors for $\J_\Phi/\J_\Psi$ are respectively
\[
 B_{p,d}\min(1,K_{p,d}),\qquad
 B_{p,d}\max(1,K_{p,d}).
\]
The factors coincide at $p=4,6$. For other exponents neither extremum is attained by a law with positive reference deficit. The constants apply to the same classes of laws as in Theorem~\ref{thm:main}.
\end{theorem}
\begin{proof}
Put $c=2a_1a_2/A$. With $v=U_1\cdot U_2$ we have $s=A(1+cv)$ and $Z=Q(1-v^2)$. Tilting the law of $v$ by $1-v^2$ changes its dimension parameter from $d$ to $d+2$. More precisely its total mass is $(d-1)/d$, and after normalization its density is proportional to $(1-v^2)^{(d-1)/2}$. Write $V$ for the resulting scalar. Formula \eqref{eq:unreg} yields
\[
 \mathcal R=B_{p,d}\E(1+cV)^\beta.
\]
Pair $V$ with $-V$. For $0<v<1$ and $0<c<1$ the derivative of the symmetrized integrand is
\[
 \frac{\beta v}2
 \big((1+cv)^{\beta-1}-(1-cv)^{\beta-1}\big).
\]
Its sign is that of $\beta(\beta-1)$. At $c=0$ the average is one. At $c=1$ use $(1+V)/2$ with the beta law of parameters $((d+1)/2,(d+1)/2)$. The expectation is finite precisely when $\beta>-(d+1)/2$ and equals $K_{p,d}$. Convergence to that endpoint follows by domination, splitting at $V=0$.

Integrate the two curvature bounds along the segments from the mean. For any nonradial such segment, equal amplitudes occur at most once in the interior, and both coordinates are positive there. Thus for $\beta\ne0,1$ both inequalities become strict after integration. The supporting face argument discards identically zero coordinates. For sharpness at $c=1$ use equal amplitudes and shrinking symmetric two-point laws in a nonradial direction. For the other end perform the same limit at two positive amplitudes and then let their ratio tend to zero.
\end{proof}

For example, in the interval $4<p<6$ the smaller factor is the one at equal amplitudes. Consequently the sharp universal lower factor of Theorem~\ref{thm:bestlow} cannot be continued unchanged into that interval, even with two steps. For $p>6$ the sharp two-step upper factor is strictly below the limiting Gaussian factor by Theorem~\ref{thm:stability}.

\section{The corresponding calculation on the line}

\begin{proposition}\label{pr:twosigns}
For $d=1$, two signs and $p>3$, set $s_0=(p-2)/2$. The two sharp deficit constants are the smaller and the larger of
\[
 p-1,\qquad \frac{p-1}{s_0}\,2^{s_0-1}.
\]
At $p=4,6$ these coincide.
\end{proposition}
\begin{proof}
The mixed difference in Chapter~\ref{sec:sign} gives, with the same $c$,
\[
 \mathcal R=(p-1)\frac{(1+c)^{s_0}-(1-c)^{s_0}}{2 c s_0}
           =(p-1)\int_{-1}^1(1+ct)^{s_0-1}\frac{dt}2 .
\]
Pairing $t$ and $-t$ as above proves monotonicity. The endpoint values give the stated factors. The integration and sharpness arguments are identical to those for Theorem~\ref{th:twobest}.
\end{proof}

These calculations refine the two-function comparison of \cite{Hanner} in the ranges indicated. They measure the loss relative to the particular reference deficit $\J_\Psi$. A bound on one individual moment alone cannot give these sharp ratios, since both deficits go to zero in the limiting tests.

\chapter{The first correction to Gaussian curvature}\label{ch:correction}

Here we separate two quantities whose sum was enough in the stability theorem. One measures the concentration of the amplitudes. The other measures the part of the test direction carried by those amplitudes. They have different coefficients except at the sixth power.

\begin{theorem}[Uniform expansion]\label{th:expansion}
Take either $d\ge2$, $p>0$, $p\ne2$, or $d=1$, $p\ge6$. Use \eqref{eq:threeweights} and $q=p-4$. As $M\to0$, uniformly in the length, the positive amplitudes and the nonradial direction,
\begin{equation}\label{eq:expand}
 1-\frac{\mathcal R}{\g}
   =\frac{p-4}{d+2}\left(\frac{p-2}{4}H+T_b\right)+o(L).
\end{equation}
For $d\ge2$ the remainder is $O_{p,d}(ML)$. For $d=1$, $p>6$, it is $O_p(ML+H^{(p-4)/2})$. At $p=6$ the formula is exact.
\end{theorem}

In particular, for every fixed $p>2$, $p\ne4$ and $d\ge2$, the sign of $\g-\mathcal R$ agrees with the sign of $p-4$ on sufficiently diffuse lists. This statement does not require condition \eqref{eq:D}. For $0<p<2$ the two terms inside the parentheses have opposite signs. We give actual examples of the change of sign at the end of the chapter.

The proof is a fourth-cumulant calculation of the kind underlying Edgeworth expansions \cite{BR,Petrov}. There are two reasons to work with the pair formula. One avoids differentiating an unspecified remainder in a scalar moment expansion. Also a distinguished pair can have mass much larger than $H$, so a uniform relative error has to keep that mass until the very end.

\section{The expansion with a fixed pair}

Put $P=\pi_i+\pi_j$ for the chosen pair and normalize $A=1$. The characteristic function of $W_{ij}$ is the product of characteristic functions at frequencies $\sqrt{\pi_k}\xi$. Use the convention $\widehat f(\xi)=\int e^{i\xi\cdot x} f(x)\,dx$ and put $r=|\xi|$. For covariance $I_d/d$ denote the Gaussian density by $g_d$ and its transform by $G_d(\xi)=e^{-r^2/(2d)}$. Define the signed density
\begin{equation}\label{eq:approximate}
 k_{ij}=g_d-\frac{P}{d(d+2)}\Delta g_d
                  -\frac{H}{4d^2(d+2)}\Delta^2 g_d .
\end{equation}
It integrates to one. Its transform is $G_d$ times
$1+Pr^2/(d(d+2))-Hr^4/(4d^2(d+2))$.

\begin{lemma}\label{lem:lowfreq}
Write $D_{ij}=\widehat{\mathcal L(W_{ij})}-\widehat k_{ij}$, where $\mathcal L$ denotes law. For any fixed integer $l\ge0$ there exist $c,C>0$ and $m_l$ depending only on $d,l$ such that, for $M$ small, $r\le M^{-1/12}$ and $|\alpha|\le l$,
\[
 |\partial^\alpha D_{ij}(\xi)|
 \le C M(P+H)(1+r)^{m_l} e^{-c r^2}.
\]
The statement includes $d=1$.
\end{lemma}
\begin{proof}
The scalar second and fourth moments of a sphere step in a unit direction are $1/d$ and $3/(d(d+2))$. They follow from the even-moment calculation in Proposition~\ref{prop:occupation}. For a ball step replace $d$ by $d+2$. Thus the real logarithm of the sphere characteristic function near zero has expansion
\[
 -r^2/(2d)-r^4/(4d^2(d+2))+O_d(r^6).
\]
The logarithm for a ball starts with $-r^2/(2(d+2))$. The functions are analytic near zero since the steps have bounded support and the transforms equal one at zero. Summing the scaled series yields
\[
 -r^2/(2d)+u(\xi)+E(\xi),\qquad
 u=\frac{Pr^2}{d(d+2)}-\frac{Hr^4}{4d^2(d+2)},
\]
with
\[
 |\partial^\alpha E|\le C_{d,l}
 \big(MP(1+r)^4+MH(1+r)^6\big).
\]
Indeed the two changed quartic coefficients cost at most a constant times $\pi_i^2+\pi_j^2\le MP$, and $\sum_k\pi_k^3\le MH$. In differentiating the remainders, a term of order $j$ at zero after scaling by $\sqrt{\pi_k}$ costs at most $C\pi_k^{j/2}(1+r)^j$ for any of the fixed derivatives, by Taylor's formula up to order $j$ and bounded higher derivatives on a fixed ball.

In the indicated frequency range $u,E$ are bounded uniformly as $M\to0$. Use $e^{u+E}-1-u=E+(u+E)^2\int_0^1(1-t)e^{t(u+E)}\,dt$. Products of two derivatives of $u$ cost at most a polynomial in $1+r$ times $C(P+H)^2\le3CM(P+H)$. The same estimate applies to the term with $E$ and to the differentiated integral after multiplication by the square. Multiply by $G_d$ and differentiate to conclude.
\end{proof}

\section{Continuous directions and all positive powers}

\begin{lemma}\label{lem:weightedfourier}
For $d\ge2$, any fixed nonnegative integers $b,l$, and all sufficiently small $M$ depending on $d,b,l$, the densities satisfy
\[
 \sup_w (1+|w|)^l
   \max_{|\alpha|\le b}|\partial^\alpha(f_{ij}-k_{ij})(w)|
 \le C_{d,b,l} M(P+H).
\]
\end{lemma}
\begin{proof}
We justify the large-frequency estimate, including its derivatives. For an arbitrarily large but fixed integer $K$ divide the unmarked steps into $K$ disjoint groups, each with squared mass at least $1/(2K)$. Greedy filling works for $M<1/(4K+4)$ since each finished group overshoots by at most $M$ and the two marked steps use at most $2M$. Put spare steps and the marked steps in one extra group. By the characteristic-function estimate of Lemma~\ref{lem:small} every full group has transform bounded by
\[
 (1+\kappa_d r^2/(2K))^{-1/4}.
\]
Derivatives through order $l$ of any group transform are bounded uniformly by its absolute moments, using the exponential estimate for the sphere sums and boundedness of the marked steps. In a derivative of the product at most $l$ groups are differentiated. There are only boundedly many terms for fixed $K,l$. Consequently the derivatives are bounded by a constant times $(1+r)^{-(K-l)/2}$. The same bound holds for $\widehat k_{ij}$. This reasoning also gives continuous densities, with any prescribed finite number of derivatives, for the sums with zero or one marked step. The bounds persist locally in the positive amplitudes and ensure joint continuity by Fourier inversion.

Increase $K$ until the integrals of all these bounds over $r>M^{-1/12}$, multiplied by $(1+r)^b$, are $O(M^4)$. Since $H\ge M^2$, this is $O(M(P+H))$. On the complementary ball use Lemma~\ref{lem:lowfreq}. Thus the $L^1$ norm of every derivative of order at most $l$ of $\xi^\alpha D_{ij}$ for $|\alpha|\le b$ has the desired bound. Fourier inversion and integration by parts in frequency prove the assertion.
\end{proof}

To integrate against powers, for every $s>-d$ and integer $j\ge0$ the elementary heat identity is
\begin{equation}\label{eq:heatfactor}
 \int |w|^s\Delta^j g_d(w)\,dw
 =d^j\gamma_{s,d}\prod_{k=0}^{j-1}(s-2k).
\end{equation}
In fact the Gaussian of covariance $t I_d/d$ has derivative in $t$ equal to $1/(2d)$ times its Laplacian. Differentiate its moment $t^{s/2}\gamma_{s,d}$ at $t=1$. Differentiation falls entirely on a smooth density with Gaussian decay. This proves the formula even when formal differentiation of the power at zero would require a distribution.

Take $b=4$, $l>d+p$ in Lemma~\ref{lem:weightedfourier}. Replace $f_{ij}$ by $k_{ij}$ in \eqref{eq:weakballs} with error $O_{p,d}(M(P+H))$ for this pair. Apply \eqref{eq:heatfactor} for $j=2,3,4$. Relative to $\g$ the result is
\begin{equation}\label{eq:markedexp}
 1-\frac{q}{d+2}P-\frac{q(q-2)}{4(d+2)}H
      +O_{p,d}(M(P+H)).
\end{equation}
Averaging in $\lambda$ sends $P$ to $L=H+T_b$. This proves Theorem~\ref{th:expansion} for continuous directions. In particular, the sign conclusion for diffuse lists uses the coefficient $(p-2)/4$ after averaging. An individual marked-pair estimate need not have the final sign.

\section{The lattice case}

For signs, the product of cosines can return close to one far from the origin. We will only need its integrals against the Fourier weight for a positive power $q>2$. The next observation will bound everything past the expansion region without any assumption on the arithmetic of the amplitudes.

\begin{lemma}\label{lem:cut}
For $d=1$, $M$ sufficiently small and $M^{-1/12}\le |t|\le (8H)^{-1/2}$,
\[
 |\E e^{itW_{ij}}|\le e^{-c t^2}
\]
with an absolute constant $c>0$.
\end{lemma}
\begin{proof}
The mass of indices with $\pi_k>8H$ is at most $1/8$ by summing $\pi_k^2/(8H)$. Excluding these and the two marks leaves mass at least $1/2$. For every remaining index $|\sqrt{\pi_k}t|\le1$. Multiply the bounds $|\cos u|\le e^{-u^2/2}$ for $|u|\le1$ and use the bound one elsewhere.
\end{proof}

Let $\eta$ be the finite signed measure given by the law of $W_{ij}$ minus $k_{ij}(x)\,dx$, now in dimension one. It has finite moments of every order. For any fixed integer $k$ with $2k>q$,
\begin{equation}\label{eq:coskernel}
 c_{k,q}|x|^q=\int_0^\infty (1-\cos(tx))^k\frac{dt}{t^{1+q}},
 \qquad
 c_{k,q}=\int_0^\infty (1-\cos t)^k\frac{dt}{t^{1+q}}.
\end{equation}
This follows by substitution, with a finite positive constant by the choices of exponents. Such integrals for absolute moments are classical, see \cite{Pinelis}. Fubini against $|\eta|$ follows from the same identity.

Expand $(1-\cos v)^k=\sum_{j=0}^k c_j\cos(jv)$. Since the left side vanishes to order $2k$ at zero, $\sum_j c_j j^{2l}=0$ for $0\le l<k$, interpreting the zeroth powers as one. The integrated expression is $\sum_j c_j D_{ij}(jt)$, since the measures are symmetric. For $0<t<1$ use Taylor's theorem through order $2k-1$ on $[-k,k]$ and Lemma~\ref{lem:lowfreq}. All Taylor terms cancel, leaving a bound $C M(P+H)t^{2k}$. On $1\le t\le M^{-1/12}/k$ the same lemma bounds the integral by $C M(P+H)$, using $D_{ij}(0)=0$. Up to $(8H)^{-1/2}/k$ the remaining integral is smaller than any fixed power of $M$, by Lemma~\ref{lem:cut} and the low-frequency estimate when $jt$ is still small. Beyond that point use the uniform bound on both transforms. The tail is $O_q(H^{q/2})$. Thus
\[
 \left|\int |x|^q\,d\eta(x)\right|
 \lesssim_q M(P+H)+H^{q/2}.
\]
For fixed $q>2$, $H^{q/2}=o(H)$ uniformly. Use \eqref{eq:heatfactor} on \eqref{eq:approximate} with $s=q$, $d=1$. Since $\gamma_{p,1}=(p-1)(p-3)\gamma_{q,1}$, \eqref{eq:balls} now gives \eqref{eq:markedexp} with the additional error $O_p(H^{q/2})$. The same weighted average proves the expansion for $p>6$. At $p=6$ the exact collision formula gives $1-\mathcal R/\g=2L/(d+2)$ in every dimension, as does \eqref{eq:six} for $d\ge2$.

\section{What happens below two?}

\begin{corollary}\label{cor:both}
For $d\ge2$ and each $0<p<2$ there are arbitrarily diffuse lists giving $\mathcal R>\g$ and others giving $\mathcal R<\g$. The same two possibilities occur for ratios of deficits of positive two-point laws.
\end{corollary}
\begin{proof}
At equal masses $H=T_b=1/n$, so the expression in parentheses in \eqref{eq:expand} is $(p+2)/(4n)>0$. For a second sequence take $\pi_1=n^{-3}$ and all other masses equal. Normalize $A=1$ and take $b$ proportional to the projection of $e_1$ onto $a^\perp$. Then
\[
 T_b=\pi_1(1-\pi_1)+
      \frac{\pi_1}{1-\pi_1}\sum_{j>1}\pi_j^2=O(n^{-3}),
 \qquad H\sim1/n .
\]
The leading term now has the opposite sign. Both lists have $M\to0$. The densities in the proof give a classical Hessian for sufficiently large $n$, even at exponents for which a two-step cancellation can cause divergence. Shrinking symmetric two-point tests at each base point preserve the strict signs.
\end{proof}

The calculation explains why a scalar normal approximation at the level of the moment cannot decide the direction of the Gaussian comparison for these exponents. Lists with nearly the same fourth mass have different answers depending on where the perturbation is supported.

\chapter{Sharp bounds for signs and finite lengths}\label{ch:length}

\section{All real powers at least six}

The marked-pair formula permits a sharp extension of the even-power sign result of Chapter~\ref{ch:collisions}. The pair of intervals gives a definite variance loss. Even when that loss is very small for a particular pair, averaging over the pairs supplies the fourth mass of the entire list.

\begin{theorem}\label{th:realsharp}
Let $d=1$ and $p\ge6$ be real. At a positive point and in a nonradial direction,
\begin{equation}\label{eq:signsharp}
 \frac23 L\ \le\ 1-\frac{\mathcal R}{\gamma_{p,1}}
             \ \le\ C_p L .
\end{equation}
There is equality on the left at $p=6$. For an integrable nonnegative random vector with positive reference deficit use the probability $\nu$ from Theorem~\ref{thm:stability}. Then
\[
 \frac23\E_\nu L\le
 1-\frac{\J_{\Phi_{p,1}}}{\gamma_{p,1}\J_{\Psi_p}}
 \le C_p\E_\nu L.
\]
In particular $\gamma_{p,1}$ is the sharp upper comparison factor independently of length, and the comparison is strict for every positive reference deficit. A sequence approaches that factor precisely when $M\to0$ in the associated $\nu$-probabilities.
\end{theorem}
\begin{proof}
Fix a pair $i,j$, and put $q=p-4\ge2$. Write the two uniform variables on $[-1,1]$ as independent signs times independent uniform radii $R_i,R_j$ on $[0,1]$. Given the radii the sum is a sign sum with squared coefficient mass
\[
 V=1-\pi_i(1-R_i^2)-\pi_j(1-R_j^2).
\]
The sharp upper Khintchine inequality \cite{Haagerup} gives
\[
 \frac{\E |W_{ij}|^q}{\gamma_{q,1}}
       \le\E V^{q/2}\le\E V=1-\tfrac23(\pi_i+\pi_j).
\]
At $q=2$ both inequalities are equalities. With the gamma recurrence, \eqref{eq:balls} gives the lower bound for the gap. For $M$ sufficiently small the converse follows from Theorem~\ref{th:expansion}, since $H\le L$. For $M\ge\delta_p>0$ use $L\ge\delta_p^2$ and $\mathcal R\ge0$ by the same pair formula. This proves the pointwise result without any assumption on arithmetic relations among the amplitudes.

Integrate along the segments from the mean as in Chapter~\ref{sec:gauss}. The measure uses only the reference curvature, so its definition works in dimension one without change. Radial directions have zero mass and identically zero coordinates may be discarded. The inequalities $M^2\le L\le2M$ give the convergence criterion. For sharpness take equal amplitudes and shrink two-point tests in a nonradial direction, then let the length tend to infinity.
\end{proof}

In combination with Theorem~\ref{thm:bestlow}, for any real $p\ge6$ the optimal length-independent interval of factors for signs is therefore $[p-1,\gamma_{p,1}]$. The difficult scalar input at $6<p<7$ is the sharp upper inequality for $2<q<3$, for which see also \cite{Mord}. A strict deficit for an individual unmarked sign sum would not by itself give \eqref{eq:signsharp}.

\section{How small can the directional concentration be?}

\begin{lemma}\label{lem:Lmin}
For $n\ge2$ the infimum of $L$ over positive amplitudes and nonradial directions is $1/(n-1)$. It is attained for $n=2$ and is strict pointwise for $n>2$.
\end{lemma}
\begin{proof}
For $n=2$ the only pair has mass sum one. For $n\ge3$ let $t=\min_i\pi_i$. Then $T_b\ge t$. Cauchy--Schwarz on the other $n-1$ masses gives
\[
 L\ge t^2+\frac{(1-t)^2}{n-1}+t
   =\frac1{n-1}+\frac{n-3}{n-1}t+\frac{n}{n-1}t^2.
\]
This is strict for $t>0$. For the limiting test take $\pi_1=t$ and the other masses $(1-t)/(n-1)$. Project $e_1$ onto $a^\perp$ and normalize, so the squared first component of the direction is $1-t$. The remaining components have squared norm $t$. This gives $T_b=t(1-t)+t(1-t)/(n-1)\to0$ and $H\to1/(n-1)$.
\end{proof}

The lower bound can also be applied on a face with fewer than $n$ active coordinates. For a given law, dropping identically zero coordinates first can strictly improve the resulting estimate.

\begin{theorem}[Exact sixth-power constant]\label{th:sixfinite}
Fix $n\ge2$ and $d\ge1$. The sharp interval of factors in the comparison $\J_{\Phi_{6,d}}/\J_{\Psi_6}$ over laws of length at most $n$ with positive denominator is
\begin{equation}\label{eq:sixfinite}
 \left[1+\frac4d,\ 
 \gamma_{6,d}\left(1-\frac{2}{(d+2)(n-1)}\right)\right].
\end{equation}
The upper endpoint is not attained when $n>2$. The lower endpoint is attained precisely when the minimal coordinate face containing the law has two active coordinates.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:collision} and Lemma~\ref{lem:Lmin} give the upper bound pointwise. The lower follows from $L\le1$ and $\gamma_{6,d}=(1+2/d)(1+4/d)$. If at least three masses are positive, every pair has sum less than one, so $L<1$. On the relative interior of a two-coordinate face $L=1$. Integrating the strict inequalities against $\nu$ proves the equality assertions, including laws with some boundary values. The limiting tests in the lemma, followed at each fixed point by an arbitrarily small two-point perturbation, show sharpness.
\end{proof}

For $d=1$ the upper endpoint is $15-10/(n-1)$, and the lower is five. At $n=3$ the sharp upper factor ten is approached with masses tending to $(0,1/2,1/2)$ and a transverse perturbation on the disappearing coordinate. Testing equal masses alone would give $15(1-4/9)=25/3$.

\section{The eighth power at every length}

At degree eight the directional statistic $L$ alone no longer determines the ratio. A second optimization is needed. There is a change between two and three coordinates. In length two equal amplitudes maximize the curvature ratio. At every larger length a vanishing amplitude and equal remaining masses give the sharp upper limit.

\begin{theorem}[Exact eighth-power constant]\label{th:eightfinite}
For $d\ge1$, $n\ge3$, put $k=n-1$. The optimal upper factor for $\J_{\Phi_{8,d}}/\J_{\Psi_8}$ on laws of length at most $n$ with positive reference deficit is
\begin{equation}\label{eq:eightfinite}
 \gamma_{8,d}\left[1-\frac{2}{d+2}
 \left(\frac3k-\frac{8}{(d+4)k^2}\right)\right].
\end{equation}
It is never attained. For $n=2$ the optimal upper factor is
$(1+6/d)(1+1/(d+2))$.
\end{theorem}

\begin{proof}
The two-coordinate value follows from the two-step formulas of Chapter~\ref{ch:marked}, or directly by tilting and using the second moment $1/(d+2)$. For the rest of this eighth-power calculation put
\[
 c=\frac{2}{d+2},\qquad B=\frac8{d+4},\qquad
 F=\frac{1-\mathcal R/\gamma_{8,d}}{c}.
\]
Normalize $A=1$, and let $v=b_\perp/|b_\perp|$, so
$\lambda_{ij}=(\sqrt{\pi_i}v_j-\sqrt{\pi_j}v_i)^2$.
Write $P=\pi_i+\pi_j$, $U=\pi_i^2+\pi_j^2$ when referring to a particular pair. Expectations with subscript $\lambda$ refer to the pair weights.

\paragraph{A polynomial in the masses.}
For a sum of independent centered rotationally invariant steps with second moments $s_i$, the fourth moment divided by $\gamma_{4,d}$ is
\[
 \left(\sum_i s_i\right)^2+
 \sum_i\left(\frac{\E|X_i|^4}{\gamma_{4,d}}-s_i^2\right).
\]
This follows by expanding the square of the squared norm and using $\E\langle X_i,X_j\rangle^2=s_i s_j/d$ for distinct indices. The unit ball has radial moments $d/(d+2)$ and $d/(d+4)$ of orders two and four. Hence
\begin{align*}
 \frac{\E|W_{ij}|^4}{\gamma_{4,d}}
 &=(1-cP)^2-c(H-U)
    -\frac{2}{d+4}\left(\frac d{d+2}\right)^2 U.
\end{align*}
Use \eqref{eq:balls} and the Gaussian recurrence. Collecting the squares gives
\begin{equation}\label{eq:eightpair}
 F=H+\E_\lambda[2P-BU-2c\pi_i\pi_j].
\end{equation}
This also shows that at two coordinates the minimum of $F$ is $3-B-(1-B+c)/2$, since $1-B+c=d^2/((d+2)(d+4))>0$. This exceeds $3/2-B/4$ by $1-B/4-c/2>0$.

For three or more coordinates we will prove
\begin{equation}\label{eq:targeteight}
 F>3/k-B/k^2
\end{equation}
at every positive list. It suffices to prove this for the two parameter pairs
\[
 (c,B)=(0,0),\qquad (c,B)=(2/3,8/5).
\]
Indeed the difference in \eqref{eq:targeteight} is affine in the parameters and decreases in $c$ at fixed $B$. Since $0<B\le8/5$ and $c/B=(d+4)/(4(d+2))\le5/12$, the line segment between the displayed pairs gives a lower bound. The first endpoint refers to the polynomial \eqref{eq:eightpair}.

\paragraph{Four or more coordinates.}
Write $T=T_b$, $H_3=\sum\pi_i^3$, $T_2=\sum\pi_i^2v_i^2$ and $C=\sum\pi_i^{3/2}v_i$. Summing the weights on edges incident to $i$ gives $\pi_i+v_i^2$ by orthogonality. Expanding the product term gives $\E_\lambda\pi_i\pi_j=HT-C^2$. Thus
\[
 F=3H+2T-B(H_3+T_2)-2c(HT-C^2).
\]
At the zero endpoint use $t=\min\pi_i>0$. The bound
\[
 3H+2T\ge 3t^2+3(1-t)^2/k+2t>3/k
\]
holds because $k\ge3$.

Take now $c=2/3$, $B=8/5$. If $M\ge4/5$, use the fourth-moment formula above and discard the nonpositive corrections to $(1-cP)^2$. Thus
\[
 F\ge \E_\lambda(2P-cP^2)\ge(2-c)L
 \ge \tfrac43 M^2\ge \tfrac{64}{75}>\tfrac{37}{45}.
\]
The last fraction is the largest target for $k\ge3$.

For $M<4/5$ drop $2cC^2$ and average with probabilities $v_i^2$. The quantity to bound from below for each $x=\pi_i$ is
\[
 (3-4x/3)H-\tfrac85 H_3+2x-\tfrac85x^2 .
\]
With $x$ fixed, this is minimized by making the remaining $k$ entries equal. Indeed averaging two of them, $a,b$, decreases the expression by
\[
 \frac{(a-b)^2}{4}\left[2(3-4x/3)-\tfrac{24}{5}(a+b)\right],
\]
which is positive for unequal entries since $a+b\le1-x$. A minimum exists on the closed simplex, so no unequal pair can occur there.

Put $z=1/k\le1/3$. Substitute $H=x^2+(1-x)^2 z$ and $H_3=x^3+(1-x)^3z^2$. After subtraction of $3z-8z^2/5$ and division by $x>0$, the resulting polynomial is quadratic in $x$, with leading coefficient
$8z^2/5-4z/3-44/15<0$. Its values at $0$ and $4/5$ are
\[
 2-\tfrac{22}3 z+\tfrac{24}5 z^2,\qquad
 \tfrac{2}{375}(372z^2-685z+233).
\]
Both decrease on $[0,1/3]$, ending at $4/45$ and $92/375$. Concavity proves strict positivity throughout.

\paragraph{Three coordinates.}
Here the direction cannot be discarded. Order the masses as $a\ge b\ge g>0$. Allow a common rescaling and write $s=a+b+g$. For two of these masses define
\begin{align*}
 E(i,j)={}&a^2+b^2+g^2+2(i+j)s\\
 &-B(i^2+j^2)-2cij-(3/2-B/4)s^2.
\end{align*}
Put $e=E(a,b)$, $f=E(a,g)$, $h=E(b,g)$. For the unit normalization the left side of \eqref{eq:targeteight} minus its right side is the sum of the three values $E(i,j)$ against $\lambda$. Since $\lambda_{ij}=\pi_i\pi_j(v_i/\sqrt{\pi_i}-v_j/\sqrt{\pi_j})^2$, the desired strict inequality follows if the form
\[
 ab e(X-Y)^2+ag f(X-Z)^2+bg h(Y-Z)^2
\]
is positive modulo constants. The variables $v_i/\sqrt{\pi_i}$ cannot be constant, since $v$ is a unit vector perpendicular to the amplitude vector.

Set $Z=0$ by translation. The determinant of the resulting two-variable form is $abg$ times
\[
 D=aef+beh+gfh.
\]
For completeness the next table verifies $D>0$ by direct multiplication. Substitute $a=u+v+w$, $b=v+w$, $g=w$. In row $i$ read the coefficients of $u^iv^jw^{5-i-j}$ in order $j=0,\ldots,5-i$. The middle column is $4D$ at the zero endpoint and the last is $900D$ at the other endpoint.
\begin{center}\small
\begin{tabular}{@{}cll@{}}
\toprule
$i$ & $4D$ & $900D$\\
\midrule
0 & $27,90,120,48,0,0$ & $867,2890,4024,2432,512,0$\\
1 & $45,120,72,0,0$ & $1445,4024,3648,1024,0$\\
2 & $30,108,120,48$ & $1134,3156,2472,576$\\
3 & $42,120,72$ & $970,1960,864$\\
4 & $39,42$ & $495,450$\\
5 & $9$ & $81$\\
\bottomrule
\end{tabular}
\end{center}
A short independent check of the table is to set $w=1$ and evaluate both sides at $u,v\in\{0,1,\ldots,5\}$. Each side has degree at most five in each variable. Interpolating in one variable and then the other proves the polynomial identity, and homogeneity restores $w$.

All coefficients are nonnegative and the coefficient of $w^5$ is positive. At equal masses all edge values are positive at both endpoints. The ordered positive cone is connected, and the determinant never vanishes there, so both eigenvalues stay positive. This proves \eqref{eq:targeteight} also at length three.

\paragraph{Limits and laws.}
The target $3/k-B/k^2$ decreases for $k\ge2$. Together with the two-coordinate calculation this handles all smaller faces. Integrate against the reference curvature as before to obtain strictness for laws. In the limiting test of Lemma~\ref{lem:Lmin}, only pairs containing the vanishing mass have positive weight. On them $P\to1/k$, $U\to1/k^2$ and $\pi_i\pi_j\to0$, while $H\to1/k$. Thus \eqref{eq:eightpair} tends to the claimed target. Shrinking two-point tests prove optimality.
\end{proof}

For signs of length three the sharp upper factor at the eighth power is $28$. For length two it is $28/3$. The formula at $k=1$ in \eqref{eq:eightfinite} would instead give seven, the lower factor. This illustrates the change of extremizing configurations.

\section{The first-order optimal constant at other exponents}

Suppose either $d=1$, $p\ge6$, or $d\ge2$, $p>2$, $p\ne4$ with \eqref{eq:D}. Let $e_n$ denote the infimum over laws of length at most $n$ and positive reference deficit of
\[
 \sgn(p-4)\left(1-\frac{\J_\Phi}{\g\J_\Psi}\right).
\]
Thus $\g(1-e_n)$ is the optimal upper factor above four, and $\g(1+e_n)$ is the optimal lower factor below four.

\begin{theorem}\label{th:leading}
For the indicated exponents and dimensions,
\begin{equation}\label{eq:leading}
 \lim_{n\to\infty} n e_n=\frac{|p-4|(p-2)}{4(d+2)} .
\end{equation}
For directional tests of length $n$ the scaled signed gap tends to this limit if and only if
\begin{equation}\label{eq:asymptoticeq}
 n\sum_{i=1}^n(\pi_i-1/n)^2\longrightarrow0,
 \qquad n T_b\longrightarrow0 .
\end{equation}
\end{theorem}
\begin{proof}
The infimum over laws equals the infimum over nonradial directional tests of lengths at most $n$. One inequality follows by integration against the reference curvature and the other by shrinking equal-probability two-point laws. A test on a lower-dimensional face is admissible by appending zeros.

For an upper bound choose one mass $n^{-3}$ and spread the rest equally as in Corollary~\ref{cor:both}. Then $nH\to1$ and $nT_b\to0$. Expansion \eqref{eq:expand} gives the required upper limit. For a lower bound take directional tests within $n^{-2}$ of the infimum. Theorem~\ref{thm:stability} or Theorem~\ref{th:realsharp} gives $L=O(1/n)$, so $M=O(n^{-1/2})$. The error in \eqref{eq:expand} is $o(1/n)$ and the leading contribution is bounded below using $H\ge1/n$ and $T_b\ge0$. This proves \eqref{eq:leading}. For any sequence realizing this limit the same reasoning forces $nH\to1$ and $nT_b\to0$ because both coefficients in the signed expansion are positive. Conversely these conditions give the limit by the expansion. The identity $\sum_i(\pi_i-1/n)^2=H-1/n$ concludes the proof.
\end{proof}

Equal masses satisfy the first condition of \eqref{eq:asymptoticeq} exactly and fail the second for every direction. Indeed the ratio of the leading equal-mass gap to the optimal leading gap is $(p+2)/(p-2)$. The fixed-length problem thus distinguishes between a uniform list and one with a single very small coordinate even when both have nearly minimal fourth mass.

\section{A criterion for entire laws}

Pointwise optimization does not automatically characterize nearly optimal random laws, since a small set of segments may carry a large part of the curvature. The same optimality criterion can be expressed through expectations under the curvature measure.

\begin{corollary}\label{cor:lawleading}
For a sequence of laws of length at most $n$ as $n\to\infty$, with positive reference deficits and parameters as in Theorem~\ref{th:leading}, the signed relative gap multiplied by $n$ converges to the limit in \eqref{eq:leading} exactly when
\[
 \E_\nu(nH-1)\to0,\qquad \E_\nu nT_b\to0.
\]
Identically absent coordinates are counted with mass zero.
\end{corollary}
\begin{proof}
Write $D_*=\sgn(p-4)(1-\mathcal R/\g)$,
$c=|p-4|(p-2)/(4(d+2))$ and $c'=|p-4|/(d+2)$. Pointwise $D_*\asymp L$, and its expectation is the global signed gap. Suppose first that $n\E_\nu D_*\to c$. Then $\E_\nu nL$ stays bounded. On $\{M\le\delta\}$ we have
\[
 |D_*-cH-c'T_b|\le\eta(\delta)L,\qquad
 \eta(\delta)\longrightarrow0 .
\]
On $\{M>\delta\}$ use $D_*\ge c_0 L$ for a fixed $c_0>0$. The probability of this second event is $O(1/(n\delta^2))$. Subtract $c$ from $n\E_\nu D_*$ and use $nH\ge1$ on the first event. It follows that the upper limit of
\[
 \E_\nu\!\left[(c(nH-1)+c'nT_b)\one_{\{M\le\delta\}}\right]
   +c_0\E_\nu[nL\one_{\{M>\delta\}}]
\]
is at most a constant times $\eta(\delta)$. On the second event both desired nonnegative quantities are at most $nL$. Send $\delta$ to zero to obtain necessity.

Conversely the two conditions imply $\E_\nu nL\to1$. For fixed $\delta$ the second event has probability tending to zero as above, and
\[
 \E_\nu[nL\one_{\{M>\delta\}}]
 \le\E_\nu(nH-1)+\E_\nu nT_b+\nu(M>\delta)\to0 .
\]
The expansion on the first event and the uniform upper bound on the second prove sufficiency after $\delta\downarrow0$.
\end{proof}

\appendix
\renewcommand{\chaptermark}[1]{\markboth{Appendix \thechapter}{}}
\chapter{Replaying the exact calculations}\label{app:computations}
Here are separate Python 3 programs for the certificates in Chapters~7 and~10. Both use only standard library modules. The programs are included literally in the standalone source. All comparisons involve integers or rational numbers. Run with assertions enabled.

\section{Exponent certificate}

The first program verifies the two power comparisons, the large-amplitude bound and the three completed-square estimates in Section~\ref{sec:signthreshold}. The output is the list of floors in the table, one entry per line.
{\small\linespread{1.02}\selectfont
\begin{verbatim}
from fractions import Fraction as F
q,k=F(14,25),F(607097,1000000)
a,G=F(39,50),F(10001,10000)
assert 2**18*k**25 < 1
assert 2**11*(G/(1+q))**25 < a**14
assert G>k*(1+q)
assert q*(1-k)>(G-k*(1+q))/a**2
s=a*a
U=s*s+(1-s)**2
V=s**3+(1-s)**3
v,c=F(21,100),F(47,50)*q/2*(1-q/2)
j=k*q*(2-q)/3
for t in (F(0),V/s,U):
    l=min(s*t,V)
    b0=k*(1+q)-1+c*(4*v*(1-t)
                    -v*v*(12-28*t+16*l))
    b1=q*(1-k)+j+c*(-16*v+v*v*(76-60*t))
    b2=-j+c*(32*v-304*v*v)
    b3=272*c*v*v
    b4=80*c*v*v
    b=b1-b2*b2/(4*b3)
    low=b0-min(0,b)**2/(4*b4)
    assert low > F(1,2000)
    print(int(low*1000000))
\end{verbatim}
}

\section{Sparse integer arithmetic for the four-sign proof}

The arrays in Lemma~\ref{lem:cert4} can omit zero entries. The program uses one dictionary per polynomial and removes zero coefficients after addition or multiplication. Indexing starts at zero in this code, so the row and column removed from the matrix have index zero. The outputs are the three support sizes for each of the three regions. The positivity assertion checks all retained coefficients. Every omitted coefficient is zero by the arithmetic of the dictionary operations.
{\small\linespread{1.02}\selectfont
\begin{verbatim}
from itertools import product
from collections import defaultdict

def add(*terms):
    d=defaultdict(int)
    for f in terms:
        for a,x in f.items():
            d[a]+=x
    return {a:x for a,x in d.items() if x}

def scale(f,x):
    return {a:x*c for a,c in f.items() if x*c}

def mul(f,g):
    d=defaultdict(int)
    for (a,b,c,e,h),x in f.items():
        for (i,j,k,l,m),y in g.items():
            d[a+i,b+j,c+k,e+l,h+m]+=x*y
    return {a:x for a,x in d.items() if x}

def times(*args):
    if not args: return {(0,)*5:1}
    return mul(args[0],times(*args[1:]))

unit=[tuple(int(i==j) for i in range(5))
      for j in range(5)]
def lin(s):
    return {u:int(x) for u,x in zip(unit,s)
            if x!='0'}

def proof(row,neg):
    a=list(map(lin,row.split()))
    sig=[(1,)+e for e in product((1,-1),repeat=3)]
    D=[]
    for k,s in enumerate(sig):
        t=-1 if k in neg else 1
        f=add(lin('00001'),*(scale(x,t*y)
                 for x,y in zip(a,s)))
        assert min(f.values())>0
        D.append(f)
    P=[times(*(D[:i]+D[i+1:])) for i in range(8)]
    M=[[{} for _ in a] for _ in a]
    for i in range(4):
        for j in range(i):
            f=add(*(scale(h,-s[i]*s[j])
                    for s,h in zip(sig,P)))
            w=times(a[i],a[j],f)
            M[i][j]=M[j][i]=scale(w,-1)
            for k in (i,j):
                M[k][k]=add(M[k][k],w)
    x,y,z=[M[i][i] for i in (1,2,3)]
    r,s,t=M[1][2],M[1][3],M[2][3]
    p=add(mul(x,y),scale(mul(r,r),-1))
    q=add(mul(z,p),scale(times(r,s,t),2),
        scale(add(times(x,t,t),times(y,s,s)),-1))
    for d,f in enumerate((x,p,q),1):
        assert min(f.values())>0
        assert all(sum(i)==9*d for i in f)
    print(len(x),len(p),len(q))

proof('2111 1111 1110 0010',{6,7})
proof('4121 2111 2110 2100',{7})
proof('3421 1211 1210 1200',{7})
\end{verbatim}
}

\paragraph{Scope of verification.}
The first calculation verifies rational inequalities at the endpoints of two affine pieces after the analytic reductions in Chapter~\ref{sec:sign}. The second calculation establishes positive leading determinants on the interiors of three parameter regions. The passage from these statements to the probability inequalities uses the analytic arguments in the corresponding chapters. Neither program tests arbitrary input functions or infers a theorem by sampling.

\end{document}